\documentclass[11pt]{article}
\usepackage{amssymb,amsmath,amsthm,color}
\usepackage{longtable,array}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[sort]{natbib}
\definecolor{webblue}{rgb}{0, 0, 0.5}
\usepackage[colorlinks=true,linkcolor=webblue,urlcolor=webblue,
citecolor=webblue,pdfauthor={John F. Rudge}]{hyperref}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\%=12 \catcode`\&=12 \doi@link}
\newcommand*{\doi@link}[1]{\href{https://doi.org/#1}{doi:~\nolinkurl{#1}}\endgroup}
\makeatother

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedthm}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \expandafter\def\csname #1autorefname\endcsname{#2}}
\sharedthm{lemma}{Lemma}
\sharedthm{proposition}{Proposition}
\sharedthm{corollary}{Corollary}
\theoremstyle{definition}
\sharedthm{definition}{Definition}
\theoremstyle{remark}
\sharedthm{remark}{Remark}

\numberwithin{equation}{section}

\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Ralg}{\R_{\mathrm{alg}}}
\newcommand{\Per}{\mathcal{P}}

\newcommand{\dbar}{\bar\partial}
\newcommand{\dA}{\dd A}
\newcommand{\KD}{K_D}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\logp}{\log^{+}}
\newcommand{\Jac}{\mathcal{J}}
\newcommand{\lean}[1]{\texttt{#1}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title{Polynomials with vanishing moments on the unit cube}
\author{John F. Rudge\thanks{Bullard Laboratories, Department of Earth
Sciences, University of Cambridge, UK.\\e-mail: jfr23@cam.ac.uk}}
\date{15 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $f$ be a polynomial in $n$ real variables with complex coefficients.
I show that if the integral of $f^m$ over the unit cube $[0,1]^n$
vanishes for every $m\ge1$, then $f=0$. This answers Problem~26 of
Gasull's list of open problems in low dimensional dynamical systems; the
case $n=1$ was known. The proof argues by contradiction. If a non-zero
$f$ had all these moments equal to zero, then $1/\pi$ would be a period
in the sense of Kontsevich and Zagier, and this has recently been proved
to be false. To show that $1/\pi$ would be a period, I take $f$ to be a
non-constant polynomial with algebraic coefficients and construct a
continuous semialgebraic deformation of the cube in $\C^n$, which keeps
each face of the cube in the complex coordinate hyperplanes that contain
it, and under which the values of
$f$ eventually leave every compact subset of an open sector of the plane.
Stokes' theorem for this deformation expresses the Cauchy transform of
the value distribution of $f$ on the sector as a semialgebraic integral.
A Mellin transform of this identity, together with a theorem on the
Laurent coefficients of integrals of complex powers of semialgebraic
functions, then exhibits $1/\pi$ as a period. The proof has been
formalised in the \textsc{Lean} proof assistant, using the proof that
$1/\pi$ is not a period from the \textsc{Lean} library of the OpenAI
mathematics repository.
\end{abstract}

\noindent
\textbf{Disclaimer:} This manuscript, and the accompanying \textsc{Lean}
formalisation of the proof, have been generated by AI. The validity of the
proof has been extensively machine-checked, but the proof is not fully
understood by the human author.

\section{Introduction}
\label{sec:intro}

Let $n\ge1$, let $[0,1]^n$ be the closed unit cube in $\R^n$, and let
$f\in\C[x_1,\dots,x_n]$ be a polynomial with complex coefficients. The
\emph{moments} of $f$ on the cube are the numbers
\begin{equation}
M_m(f)=\int_{[0,1]^n} f(x)^m\,\dd x,\qquad m=1,2,3,\dots
\label{eq:moments}
\end{equation}
Problem~26 of the list of open problems of \citet{Gasull2021}, which is
credited there to A.~van den Essen, asks whether the vanishing of all the
moments forces $f$ to vanish. If $f$ is real valued this is trivial, since
then $M_2(f)=0$ already gives $f=0$. The difficulty lies entirely with
complex coefficients, where there is no positivity to use.

This paper reduces the problem to a statement of transcendence. A
\emph{period}, in the sense of \citet{KontsevichZagier2001}, is a complex
number whose real and imaginary parts are absolutely convergent integrals
of rational functions with rational coefficients over domains in $\R^N$
cut out by polynomial inequalities with rational coefficients. The periods
form a ring $\Per$ which contains the algebraic numbers and $\pi$
(\autoref{sec:periods}). The main result of the paper is the following.

\begin{theorem}
\label{thm:A}
Let $n\ge1$ and let $f\in\C[x_1,\dots,x_n]$ be non-zero. If $M_m(f)=0$ for
every $m\ge1$, then $1/\pi\in\Per$.
\end{theorem}

\citet{KontsevichZagier2001} expect that $1/\pi$ is not a period: in
their Section~1.2, after Problem~3, they name the proof that $1/\pi$
does not belong to $\Per$ as a desirable goal, and in Section~2.2 they
remark that $4/\pi$ presumably does not belong to $\Per$. This has
recently been proved, in two forms: the \textsc{Lean} library of the
OpenAI mathematics repository \citep{OAIrepo} contains a formal proof,
and three preprints \citep{Stander2026,ZhangYang2026,Goel2026} deduce
the statement from a theorem on the Galois orbits of period matrices in
a preprint of OpenAI \citep{OAIMonodromy}.

\begin{theorem}[see Appendix~\ref{app:sources}]
\label{thm:oai}
The number $1/\pi$ is not a period: $1/\pi\notin\Per$.
\end{theorem}

I take \autoref{thm:oai} as given; its sources are described in
Appendix~\ref{app:sources}. Together the two theorems answer Gasull's
question.

\begin{corollary}
\label{thm:main}
Let $n\ge1$ and let $f\in\C[x_1,\dots,x_n]$. If
$M_m(f)=0$ for every $m\ge1$, then $f=0$.
\end{corollary}

\paragraph{Background.}
The question arose from the study of the Jacobian conjecture
\citep{Essen2000}, through the
conjecture of \citet{Mathieu1997} on the moments of $K$-finite functions
on a compact Lie group and its relatives
\citep{DuistermaatKallen1998,DerksenEssenZhao2017,Francoise2014}:
Mathieu showed that his conjecture, for all compact connected Lie groups,
would imply the Jacobian conjecture.
For $n=1$ the answer was known to be positive. \citet{Gasull2021} refers
to \citet{Pakovich2013}. Corollary~3.5 of that paper, in the numbering
of the arXiv version, applies with $q=1$ to a non-constant polynomial
$f$: if the integrals of the powers $f^m$ over an interval vanish for
all large $m$ then they vanish for all $m\ge0$, which is impossible for
$m=0$. For a non-zero constant no moment vanishes.
\citet{FrancoisePakovichYomdinZhao2011} discuss
the problem and its relation to positivity, and give a $p$-adic proof
which they attribute to Boyarchenko (Theorem~4.1 and Corollary~4.1 of
that paper);
it shows that a polynomial $f$ in one variable vanishes if the integral
of $f^m$ over an interval is zero for all sufficiently large $m$.
\citet[Theorem 2.1]{MugerTuset2020} gave an analytic proof for one
variable, which shows more, namely that $\limsup_m|M_m(f)|^{1/m}>0$ for
every non-zero polynomial $f$ in one variable.

In several variables the only earlier result that I know of is Corollary~4.2
of \citet{FrancoisePakovichYomdinZhao2011}. It treats polynomials $f$ which
are \emph{dominated by} $z_i^d$ for some $i$: exactly one monomial of $f$
has degree $d$ in $z_i$, that monomial has degree less than $d$ in each
of the other variables, and every other monomial has degree less than $d$
in every variable. For such $f$ the vanishing of the moments on a box for
all large $m$ gives $f=0$. The general case with $n\ge2$ was open; it is
listed as open by \citet{Gasull2021}.

\citet{MugerTuset2024} placed the question in a family of conjectures
about functions which are polynomial in variables $x\in[0,1]^l$ and
Laurent polynomial in variables $z$ on a torus $\mathbb{T}^k$, and showed
that the case $(k,l)=(2,1)$ would imply Mathieu's conjecture for
$\mathrm{SU}(2)$.
The mixed problem has since been settled in the negative:
\citet[Theorem 2.1]{Long2026} observed that the Laurent polynomial
\begin{equation}
f_L(x,z)=(1-z^{-1})(1-x+xz)
\label{eq:long}
\end{equation}
has vanishing moments on $[0,1]\times S^1$, with the normalised Haar
measure on the circle. Indeed $\int_0^1f_L(x,z)^m\,\dd x=
(z-1)^{m-1}(z^{m+1}-1)/((m+1)z^m)$, a Laurent polynomial in $z$ with no
constant term. So the analogue of \autoref{thm:main} fails as soon as one
torus variable is allowed, and Long's paper derives from this a
counterexample to Mathieu's conjecture for $\mathrm{SU}(2)$. The introduction of
\citet{Long2026} also reports that a counterexample to the Jacobian
conjecture in dimension three was announced by L.~Alp\"oge in July 2026,
from which it would follow that Mathieu's conjecture cannot hold for all
compact connected Lie groups; nothing here depends on it (see
\citealp{Gao2026} for an account of that counterexample). In any case
the route from the cube problem to Mathieu's conjecture through the
mixed problem is closed by Long's example; the cube problem
remains a natural question in its own right. Long's example is also a
guide to the proof: an argument for \autoref{thm:main} has to use some
property of the cube which the product $[0,1]\times S^1$ lacks. In the
proof below this property is arithmetic: the volume form $\dd x$ of the cube has no factor
$1/(2\pi\ii)$, whereas the Haar measure $\dd z/(2\pi\ii z)$ of the circle
does (\autoref{rem:long}).

\paragraph{Outline of the proof.}
The idea is the following. Let $f\ne0$ have vanishing moments. The moment
condition says that the Cauchy transform of the distribution of the
values of $f$ on the cube equals $1/s$ outside a disc, as if all the mass
sat at the origin. On the other hand, Stokes' theorem on a suitable
deformation of the cube represents the same Cauchy transform, on a sector
of the plane, by a semialgebraic integral, and this representation
carries a factor $\pi$ from the Cauchy--Pompeiu formula. A Mellin
transform on the sector compares the two normalisations, and a residue at
the vertex of the sector is on one side a non-zero algebraic number
divided by $\pi$, and on the other side a period. The steps are these.

\emph{Reduction} (\autoref{sec:qbar}). The moments are polynomials with
rational coefficients in the coefficients of $f$. By the Nullstellensatz,
$f$ may therefore be replaced by a polynomial with coefficients in the
field $\Qbar$ of algebraic numbers, and $f$ is not constant.

\emph{The Cauchy transform} (\autoref{sec:cauchy}). Let
$\Phi(s)=\int_{[0,1]^n}\dd x/(s-f(x))$. This function is locally
integrable in the plane; it satisfies $\dbar\Phi=\pi f_*(\dd x)$ in the
sense of distributions, where $f_*(\dd x)$ is the distribution of the
values of $f$ on the cube, which means that
$\int\Phi\,\dbar X\,\dA=-\pi\int_{[0,1]^n}X(f(x))\,\dd x$ for test
functions $X$; and the vanishing of the moments implies that
$\Phi(s)=1/s$ for large $|s|$.

\emph{The deformation} (Sections \ref{sec:kd}--\ref{sec:thimble}). I
construct an open cone $V\subset\C$ with vertex at the origin and a
continuous semialgebraic map $P\colon[0,2)\times[0,1]^n\to\C^n$ with
$P(0,x)=x$, such that each $P(t,\cdot)$ maps every face of the cube into
the intersection of complex coordinate hyperplanes $\{z_j=0\}$,
$\{z_j=1\}$ that contains it, and with the following \emph{uniform
escape} property: for every compact $K\subset V$ there is $T_K<2$ such
that
\begin{equation}
f(P(t,x))\notin K\qquad\text{for all }T_K\le t<2\text{ and all }x\in[0,1]^n .
\label{eq:intro-escape}
\end{equation}
The points $P(t,x)$ need not converge in $\C^n$ as $t\to2$, the values
$f(P(t,x))$ need not tend to $0$, and the values outside the cone need
not move at all; the vertices of the cube are fixed by $P$.

Apply Stokes' theorem to the pull-back of the form
$X(f(z))\,\dd z_1\wedge\dots\wedge\dd z_n$ by the restriction of $P$ to
$[0,T]\times[0,1]^n$, where $X$ is a
test function supported in $V$. The side faces contribute nothing,
because $\dd z_j$ vanishes on a face which stays in a hyperplane
$z_j=\mathrm{const}$; the end $t=T$ contributes nothing once $T$ is close
to $2$, by \eqref{eq:intro-escape}; and what remains is an identity
\begin{equation}
\int X(f(x))\,\dd x=\int\dbar X(F(\xi))\,g(\xi)\,\dd\xi,\qquad F=f\circ P,
\label{eq:intro-T2}
\end{equation}
where $g$ is, up to sign, the complex Jacobian determinant of the map
$(\overline{f\circ P},P)$ with respect to $(t,x)$
(\autoref{prop:stokes-P}). I call the pair
$(F,g)$ a \emph{thimble current}; the name alludes to the Lefschetz
thimbles of Picard--Lefschetz theory \citep{ArnoldGuseinZadeVarchenko1988},
which are likewise chains swept out by pushing a cycle along the level
sets of a function, but the analogy goes no further.
The construction has three parts. A finiteness theorem for a weighted
version of the asymptotic critical values of $f$ (\autoref{sec:kd}) gives
a cone such that a weighted gradient of $f$ is bounded below wherever
the value of $f$ lies in a compact part of the cone away from the
vertex; the weight
vanishes on the coordinate hyperplanes just mentioned, which is what
allows the faces to be preserved. An Euler scheme for a weighted gradient
field then moves the cube so that the values of $f$ in the cone become
smaller than a prescribed $\delta$ (\autoref{sec:push}). This is not yet
\eqref{eq:intro-escape}, which asks for escape from compact sets
arbitrarily close to the vertex; a triangulation of a compactification of
the graph of $f$ gives a second deformation, which contracts the set
where $|f|<\delta$ towards the zero set of $f$, uniformly
(\autoref{sec:contract}). Since $P$ is only continuous and semialgebraic,
Stokes' theorem for it is not classical; I prove it in
\autoref{sec:stokes}.

\emph{The sector identity} (\autoref{sec:sector}). By
\eqref{eq:intro-T2}, on the cone $V$ the function $\Phi(s)-1/s$ and the
push-forward $-\pi F_*(g\,\dd\xi)$ have the same $\dbar$, and both vanish
far from the origin. A uniqueness lemma for $\dbar$ gives
\begin{equation}
\int\varphi(s)\Bigl(\Phi(s)-\frac1s\Bigr)\dA(s)
=-\pi\int\varphi(F(\xi))\,g(\xi)\,\dd\xi
\label{eq:intro-sector}
\end{equation}
for every continuous $\varphi$ with compact support in $V$.

\emph{The Mellin transform} (\autoref{sec:mellin}). Let $S\subset V$ be a
sector of radius $1$ whose two directions are rational multiples of
$\pi$. By a limiting argument \eqref{eq:intro-sector}
holds for $\varphi(s)=|s|^{w-1}$ on $S$, provided that the real number $w$
is large enough, $w\ge w_0$, for the right-hand side to converge. The
term $1/s$ contributes $c_S/w$, where $c_S$ is a non-zero number, which
is algebraic because the directions lie in $\pi\Q$. The term $\Phi$
contributes a function $B(w)$ which is
holomorphic for $\Re w>0$ and bounded as $w\to0^+$; this needs an estimate
for $\Phi$ near the origin (\autoref{lem:bulk}). The right-hand side is
$-\pi$ times an integral $I(w)=\int \mathfrak{r}^{w}\tilde g$ of a power of a bounded
semialgebraic function $\mathfrak{r}$ against a semialgebraic density $\tilde g$.

\emph{Laurent coefficients} (\autoref{sec:z}). For $w\ge w_0$ the integral
$I(w)$ coincides with a function which is meromorphic near $w=0$, and all
the coefficients of its Laurent expansion at $0$ are periods
(\autoref{thm:z}). The proof uses rectilinearisation and integration by
parts. Now $I(w)=(c_S/w-B(w))/\pi$ for $w\ge w_0$, and the right-hand side
is analytic for $w>0$; by analytic continuation the identity persists
down to $w=0$, although the integral $I(w)$ may diverge for small $w$.
Multiplying by $w$ and letting $w\to0^+$ gives $c_S/\pi\in\Per$, and so
$1/\pi\in\Per$.

\paragraph{What is new.}
As far as I know, the reduction of the vanishing moment problem for the
cube to the statement that $1/\pi$ is not an ordinary period, by
means of a semialgebraic deformation, a sector identity and the residue
of a Mellin transform, is new, and so is the deformation $P$ for an
arbitrary polynomial with algebraic coefficients
(\autoref{thm:thimble}), which combines semialgebraicity, the
preservation of the \emph{flats}, that is, of the hyperplanes
$\{z_j=0\}$ and $\{z_j=1\}$ (\autoref{sec:notation}), and uniform
escape. Moment problems have been
related to periods of another kind before: \citet{LongLeBlanc2026}
relate the factorial moments of a polynomial, that is, the integrals of
its powers against $\e^{-(x_1+\dots+x_n)}$ over the positive orthant, to
exponential periods on simplices, and use transcendence theorems for
these to show that the factorial moments of certain explicit families
of polynomials are eventually non-zero. The setting and the method are
different. The other ingredients are variants of known
results, proved here in the form needed. The finiteness of the weighted
asymptotic critical values (\autoref{thm:kd}) is a modest extension of
the theorems on asymptotic critical values of polynomials
\citep{Rabier1997,KurdykaOrroSimon2000,JelonekKurdyka2003,Tibar2007}, in
which the weight $1+|z|$ is replaced by one that also degenerates on the
$2n$ hyperplanes containing the faces of the cube. \autoref{thm:z} is
close to the theorem of \citet{BelkaleBrosnan2003} that the Laurent
coefficients of Igusa zeta functions are periods; the comparison is made
in \autoref{sec:mellin}. Stokes' theorem for semialgebraic maps is known
in the language of semialgebraic chains and currents
\citep{Hardt1972,KontsevichSoibelman2000,HardtLambrechtsTurchinVolic2011};
the proof in
\autoref{sec:stokes} is elementary and gives the statement directly in
terms of Jacobian determinants. Besides \autoref{thm:oai} for the
corollary, the proof uses two substantial results from real algebraic
geometry: a rectilinearisation theorem for semialgebraic functions, with
charts defined over the real algebraic numbers and units which are
analytic up to the boundary, and the semialgebraic triangulation
theorem. The second is classical. The first is close to a published
theorem of \citet{CluckersMiller2013} for subanalytic functions, but I
have not found it in the literature with the arithmetic needed here, and
Appendix~\ref{app:rect} gives a complete proof.

\paragraph{The formalisation.}
A proof of \autoref{thm:main}, including \autoref{thm:oai} and the
rectilinearisation and triangulation theorems, has been formalised in
\textsc{Lean}~4 with the \textsc{Mathlib} library. Those three results
are taken from the \textsc{Lean} library of the OpenAI mathematics
repository \citep{OAIrepo}, together with the general theory of
semialgebraic sets and the fact that integrals of semialgebraic functions
are periods (\autoref{prop:sa-period}); the rest was developed for this
paper.
The formal proof follows the same route as the proof given here, and
\autoref{thm:A} appears in it as an intermediate statement. It is not a
formalisation of every statement of the paper: in a few places the paper
proves a little more than the formal development does, or argues
differently. Appendix~\ref{app:lean} describes the formalisation and lists
these places.

\paragraph{Plan of the paper.}
\autoref{sec:prelim} fixes notation and states the results taken from
elsewhere. \autoref{sec:qbar} is the reduction to algebraic coefficients.
\autoref{sec:cauchy} treats the Cauchy transform. \autoref{sec:sector}
defines thimble currents and proves the sector identity.
\autoref{sec:mellin} carries out the Mellin transform and shows that a
counterexample with a thimble current gives $1/\pi\in\Per$, assuming
\autoref{thm:z}. \autoref{sec:z} proves \autoref{thm:z}. Sections
\ref{sec:kd}--\ref{sec:thimble} construct the thimble current.
\autoref{sec:proof} proves \autoref{thm:A} and \autoref{thm:main}, collects
the dependencies, and discusses the role of the cube. Appendix~\ref{app:rect}
proves the rectilinearisation theorem, Appendix~\ref{app:sources} describes the
sources of \autoref{thm:oai}, and Appendix~\ref{app:lean} describes the
formalisation.

\section{Notation and results from elsewhere}
\label{sec:prelim}

\subsection{Notation and conventions}
\label{sec:notation}

Throughout, $n\ge1$ is the number of variables, $[0,1]^n$ is the closed
unit cube, and $f$ is a polynomial in $x=(x_1,\dots,x_n)$ with complex
coefficients, regarded when needed as a function of
$z=(z_1,\dots,z_n)\in\C^n$. I write $\partial_jf$ for $\partial f/\partial
z_j$. The set $\N$ of natural numbers contains $0$. The field of algebraic
numbers in $\C$ is $\Qbar$, and $\Ralg=\Qbar\cap\R$ is the field of real
algebraic numbers. A few auxiliary statements are made for a cube
$[0,1]^N$ with $N\ge0$; the cube $[0,1]^0$ is a point of measure $1$, and
the determinant of an empty matrix is $1$.

The plane $\C$ carries Lebesgue measure $\dA$, and $\C^k$ is identified
with $\R^{2k}$ by taking real and imaginary parts. For a function $X$ on
an open subset of $\C$, differentiable in the real sense, $\dbar
X=\tfrac12(\partial_xX+\ii\,\partial_yX)$ and $\partial
X=\tfrac12(\partial_xX-\ii\,\partial_yX)$, where $s=x+\ii y$. For an open
set $V\subseteq\C$, $C_c(V)$ is the space of continuous complex functions
with compact support in $V$, and $C_c^\infty(V)$ is the subspace of smooth
functions. Functions in these spaces are extended by zero to the whole
plane without comment; so $\varphi(s)$ makes sense, and is $0$, for
$\varphi\in C_c(V)$ and $s\notin V$. The open disc with centre $s_0$ and
radius $r$ is $\mathbb{D}(s_0,r)$. For real numbers
$\alpha<\alpha'<\alpha+\pi$ the open cone and the truncated sector with
these directions are
\begin{equation}
\cone(\alpha,\alpha')=\{r\e^{\ii\theta}: r>0,\ \alpha<\theta<\alpha'\},
\qquad
S(\alpha,\alpha')=\{r\e^{\ii\theta}: 0<r<1,\ \alpha<\theta<\alpha'\}.
\label{eq:cone}
\end{equation}
These sets do not change if the same multiple of $2\pi$ is added to
$\alpha$ and to $\alpha'$; when directions are given modulo $2\pi$,
representatives with $\alpha<\alpha'<\alpha+\pi$ are taken. The
\emph{flats} of $\C^n$ are the $2n$ complex hyperplanes
$\{z_j=0\}$ and $\{z_j=1\}$, $1\le j\le n$; each face of the cube lies in
an intersection of flats. A map $\Psi$ from a subset of $\C^n$ or of
$\R^n$ to $\C^n$ \emph{preserves the flats} if $\Psi(z)_j=z_j$ whenever
$z_j\in\{0,1\}$. Finally $\logp t=\max(\log t,0)$ for $t>0$, with
$\logp(1/0)=+\infty$, and $|v|$ is the Euclidean norm of a vector $v$.

\subsection{Semialgebraic sets and maps}
\label{sec:sa}

In this paper \emph{semialgebraic} always means semialgebraic over the
real algebraic numbers: a subset of $\R^N$ is semialgebraic if it is a
finite Boolean combination of sets $\{x:p(x)>0\}$ with $p\in\Ralg[x_1,
\dots,x_N]$. A map between subsets of real affine spaces is semialgebraic
if its graph is. I use freely the standard consequences of the
Tarski--Seidenberg theorem \citep[Propositions 2.2.4 and 5.2.2]{BochnakCosteRoy1998}:
a set defined by a first-order formula in the language of ordered fields
with parameters in $\Ralg$ is semialgebraic. In particular images,
preimages, closures and interiors of semialgebraic sets are
semialgebraic; sums, products, quotients, compositions, maxima, absolute
values and square roots of semialgebraic functions are semialgebraic; and
the distance to a semialgebraic set is a semialgebraic function. A
polynomial on $\C^n$ with coefficients in $\Qbar$ is a semialgebraic map
$\R^{2n}\to\R^2$, because the real and imaginary parts of an algebraic
number are algebraic. If $\theta\in\pi\Q$ then $\e^{\ii\theta}\in\Qbar$,
so cones and sectors \eqref{eq:cone} with directions in $\pi\Q$ are
semialgebraic. Semialgebraic sets and functions are Borel measurable.
Since every real algebraic number is definable over $\Q$ in the ordered
field $\R$, the same sets are obtained if the polynomials $p$ are
required to have rational coefficients. Indeed, each algebraic
coefficient may be replaced by a new variable, quantified existentially
and required to be the root of its minimal polynomial over $\Q$ in an
interval with rational end points which contains no other root; the
resulting formula has rational coefficients, and the elimination of
quantifiers
does not enlarge the field of coefficients \citep[Proposition 1.4.6 and
Corollary 1.4.7, with $F=\Q$]{BochnakCosteRoy1998}. I also use the
following facts.

\begin{lemma}
\label{lem:sa-facts}
Let $N\ge0$.
\begin{itemize}
\item[(i)] A semialgebraic subset of $\R^N$ with empty interior has
Lebesgue measure zero.
\item[(ii)] Let $U\subseteq\R^N$ be open and semialgebraic, and let
$h\colon U\to\R$ be semialgebraic. The set $U'$ of points at which $h$ is
differentiable is semialgebraic, and so is each partial derivative
$\partial_ih\colon U'\to\R$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Such a set has dimension less than $N$, and is therefore a finite union
of Nash submanifolds of dimension less than $N$ \citep[Section 2.8 and
Proposition 2.9.10]{BochnakCosteRoy1998}. (ii) Differentiability of
$h$ at $x$ with gradient $v$ is expressed by a first-order formula in $x$,
$v$ and the graph of $h$.
\end{proof}

\subsection{Periods}
\label{sec:periods}

\begin{definition}
\label{def:period}
A real number $r$ is a \emph{real period} if
\begin{equation}
r=\int_A\frac{p(x)}{q(x)}\,\dd x
\end{equation}
for some $N\ge0$, some semialgebraic set $A\subseteq\R^N$ and some
polynomials $p,q\in\Ralg[x_1,\dots,x_N]$ with $q\ne0$, where the integral
converges absolutely. The \emph{ring of periods} $\Per$ is the
$\Qbar$-subalgebra of $\C$ generated by the real periods.
\end{definition}

The integrand is defined almost everywhere, since the zero set of $q$ is
a null set. The number $\pi=\int_{\R}\dd x/(1+x^2)$ is a real period. The
elements of $\Per$ are sometimes called \emph{effective} periods, to
distinguish $\Per$ from the larger ring $\Per[1/(2\pi\ii)]$ which is
natural from the point of view of motives; the whole point of this paper
is the difference between the two; see \citet[Section
2.2]{KontsevichZagier2001}, where the larger ring is introduced.
\citet[Section 1.1]{KontsevichZagier2001} define
periods with rational rather than algebraic data, as in the introduction,
and remark that this makes no difference. Since the exact ring matters
here, I include the short verification.

\begin{lemma}
\label{lem:period-ring}
Let $\Per_\R$ be the set of real periods.
\begin{itemize}
\item[(i)] A real number is a real period if and only if it is the
difference of the volumes of two semialgebraic sets of finite volume.
\item[(ii)] $\Per_\R$ is an $\Ralg$-subalgebra of $\R$, and
$\Per=\Per_\R+\ii\,\Per_\R$.
\item[(iii)] $\Per$ is the ring of periods of
\citet{KontsevichZagier2001}: a complex number lies in $\Per$ if and only
if its real and imaginary parts are absolutely convergent integrals of
rational functions with rational coefficients over subsets of some
$\R^N$ which are finite unions of sets defined by finitely many strict
inequalities between polynomials with rational coefficients.
\end{itemize}
\end{lemma}

\begin{proof}
(i) If $h=p/q$ is integrable on $A$ then $\int_Ah$ is the difference of
the volumes of the semialgebraic sets $\{(x,y):x\in A,\ q(x)\ne0,\
0<y<h(x)\}$ and $\{(x,y):x\in A,\ q(x)\ne0,\ h(x)<y<0\}$. Conversely, let $A$ and $A'$ be
semialgebraic sets of finite volume. Multiplying them by open unit cubes
$(0,1)^k$, I
may assume that they lie in the same space $\R^N$. The difference of
their volumes is the integral of the polynomial $2(1-x_{N+1})$ over the
semialgebraic set $(A\times(0,1))\cup(A'\times(1,2))$, since
$\int_0^12(1-s)\,\dd s=1$ and $\int_1^22(1-s)\,\dd s=-1$.

(ii) Let $\mathcal{V}$ be the set of volumes of semialgebraic sets of
finite volume. If $A\subseteq\R^N$ and $A'\subseteq\R^{M}$ are such sets
and $c>0$ is real algebraic, then $A\times A'$, $A\times(0,c)$ and
$(A\times[0,1]^{M}\times(0,1))\cup([0,1]^N\times A'\times(1,2))$ are
semialgebraic, with volumes the product, $c$ times the volume of $A$, and
the sum. So $\mathcal{V}$ is closed under sums, products and
multiplication by positive real algebraic numbers. By (i),
$\Per_\R=\mathcal{V}-\mathcal{V}$, which is therefore an
$\Ralg$-subalgebra of $\R$. Since $\Qbar=\Ralg+\ii\,\Ralg$, the
$\Qbar$-algebra generated by $\Per_\R$ is $\Per_\R+\ii\,\Per_\R$.

(iii) \citet{KontsevichZagier2001} speak of domains ``given by
polynomial inequalities with rational coefficients''. I read this in the
usual way, as allowing finite unions, that is, semialgebraic sets over
$\Q$; with this reading the periods are the numbers whose real and
imaginary parts are differences of volumes of semialgebraic sets over
$\Q$ \citep[Definition 12.1.3 and Theorem 12.2.1]{HuberMullerStach2017},
in agreement with (i). An integral of the kind described is a real
period, so one inclusion is clear. For the other, by (i) and (ii) it is enough to show
that the volume of a semialgebraic set $A$ of finite volume is an
integral of the kind described, since the second half of the proof of
(i) shows that differences of volumes of sets of this kind are integrals
of the kind described. As noted in
\autoref{sec:sa}, $A$ is a finite Boolean combination of sets
$\{p>0\}$ with $p\in\Q[x]$. Writing this combination in disjunctive
normal form in the conditions $p>0$, $p<0$ and $p=0$, and discarding the
terms which contain a condition $p=0$ with $p\ne0$, which are null sets,
one obtains a set $A^\circ$ which is a finite union of sets defined by
finitely many strict inequalities between polynomials with rational
coefficients, and which differs from $A$ by a null set. So the volume of
$A$ is the integral of the function $1$ over $A^\circ$, a single integral
of the kind described. The domain $(A\times(0,1))\cup(A'\times(1,2))$
used in the proof of (i) is again a finite union of this kind when $A$
and $A'$ are.
\end{proof}

\begin{proposition}[integrals of semialgebraic functions are periods]
\label{prop:sa-period}
Let $h\colon\R^N\to\C$ be semialgebraic and Lebesgue integrable. Then
$\int_{\R^N}h\,\dd x\in\Per$.
\end{proposition}

\begin{proof}
The real and imaginary parts of $h$ are semialgebraic and integrable, so
I may assume that $h$ is real. Then $\int h$ is the difference of the
volumes of the semialgebraic sets $\{(x,y):0<y<h(x)\}$ and
$\{(x,y):h(x)<y<0\}$.
\end{proof}

\subsection{Rectilinearisation}
\label{sec:rect}

\begin{definition}
\label{def:monomial}
Let $N\ge0$. A function $F\colon(0,1)^N\to\R$ is \emph{monomial} if either
$F=0$ identically, or
\begin{equation}
F(y)=y^{d}\,u(y),\qquad y^d=y_1^{d_1}\cdots y_N^{d_N},
\label{eq:monomial}
\end{equation}
for some $d\in\Z^N$ and some function $u\colon[0,1]^N\to\R$ without zeros
which is the restriction of a real-analytic function on a neighbourhood
of the closed cube $[0,1]^N$. Such a function $u$ is called a
\emph{unit}.
\end{definition}

A unit has a constant sign, because it is continuous without zeros on a
connected set, and it is bounded above and below by positive constants in
absolute value. If $F$ is semialgebraic then so is $u$ on $[0,1]^N$:
on the open cube $u=y^{-d}F$, and the graph of $u$ on the closed cube is
the closure of its graph on the open cube. The product of two monomial
functions is monomial, and so is the absolute value of a monomial
function. If a monomial function $F\ne0$ is bounded on the open cube then
$d_i\ge0$ for every $i$; hence $F$ extends to a real-analytic function on
a neighbourhood of the closed cube.

\begin{theorem}[rectilinearisation]
\label{thm:rect}
Let $N\ge0$ and let $F_1,\dots,F_r\colon(0,1)^N\to\R$ be semialgebraic
functions. There are finitely many maps $\tau_k\colon(0,1)^N\to(0,1)^N$,
called \emph{charts}, with the following properties.
\begin{itemize}
\item[(i)] Each $\tau_k$ is semialgebraic, real-analytic and injective, and
its Jacobian determinant $\det\tau_k'$ has no zeros.
\item[(ii)] The images $\tau_k((0,1)^N)$ are pairwise disjoint, and their
union is dense in $(0,1)^N$.
\item[(iii)] For all $k$ and $i$, the functions $\det\tau_k'$ and
$F_i\circ\tau_k$ are monomial.
\end{itemize}
\end{theorem}

Recall that semialgebraic means semialgebraic over $\Ralg$; so the
theorem has arithmetic content, which is essential in \autoref{sec:z}.
Theorems of this kind go back to the resolution of singularities
\citep{Hironaka1964}, and in the real setting to the rectilinearisation
theorem for subanalytic sets \citep[Theorem 0.2]{BierstoneMilman1988},
to its version for subanalytic functions \citep[Theorem
2.7]{Parusinski1994}, and to the preparation theorem for subanalytic
functions \citep{LionRolin1997}. The closest
published statement that I know of is Theorem~1.5 of
\citet{CluckersMiller2013}, which gives, for finitely many globally
subanalytic functions, a finite partition of the domain and analytic
isomorphisms from sets of the form $C\times(0,1)^{N-l}$ onto the open
pieces, with $\overline C$ a compact subset of $(0,1]^l$, such that the
functions and the Jacobian determinant become monomials with rational
exponents times units; the units are positive analytic functions, up to
the boundary, of finitely many bounded monomials with rational
exponents, and the exponents may be made integers by a substitution of
powers. That theorem could be used in place of \autoref{thm:rect}
for Sections \ref{sec:kd} and \ref{sec:stokes}, and for
\autoref{lem:mass}, but not without further work: its charts are
defined on the sets $C\times(0,1)^{N-l}$ and not on cubes, and the
arguments of those sections, in particular the use of the classical
form of Stokes' theorem on closed cubes in \autoref{sec:stokes}, would
have to be
adapted to them; I have not done this. It does not suffice for \autoref{sec:z}, where the charts
and the units must be semialgebraic over $\Ralg$ so that the integrals
which arise are periods; a subanalytic change of variables need not
preserve this. \autoref{thm:rect} follows from the theorem
\lean{Rect.complete} of the library \citep{OAIrepo}, which is stated
over $\Q$ and for a smaller class of units (see the end of
Appendix~\ref{app:rect}), and which is proved there by
an induction on the dimension. Since I know of no written proof,
Appendix~\ref{app:rect} gives one; it is an account of the argument of the
formal proof. \autoref{thm:rect} has the following consequences, which I
use without further comment.

\begin{lemma}
\label{lem:rect-cov}
In the situation of \autoref{thm:rect}, the images of the charts are
open, the complement of their union in $(0,1)^N$ is a null set, and for
every measurable $h\colon(0,1)^N\to[0,\infty]$, and every integrable
$h\colon(0,1)^N\to\C$,
\begin{equation}
\int_{(0,1)^N}h(x)\,\dd x=\sum_{k}\int_{(0,1)^N}h(\tau_k(y))\,
|\det\tau_k'(y)|\,\dd y.
\label{eq:rect-cov}
\end{equation}
\end{lemma}

\begin{proof}
The images are open by the inverse function theorem. The complement of
their union is semialgebraic and closed in the open cube, with empty
interior, so it is a null set by \autoref{lem:sa-facts}(i). The formula
is the change of variables formula on each chart.
\end{proof}

To apply \autoref{thm:rect} to functions on $\R^N$ I use the map
\begin{equation}
\Theta\colon(0,1)^N\to\R^N,\qquad \Theta(y)_i=\vartheta(y_i),\qquad
\vartheta(t)=\frac{2t-1}{t(1-t)},
\label{eq:Theta}
\end{equation}
which is a semialgebraic real-analytic diffeomorphism, with Jacobian
determinant $J_\Theta(y)=\prod_i\vartheta'(y_i)>0$.

\subsection{Triangulation}
\label{sec:triang}

\begin{theorem}[semialgebraic triangulation]
\label{thm:triang}
Let $X\subset\R^N$ be a compact semialgebraic set and let $X_1,\dots,X_r$
be semialgebraic subsets of $X$. There are a finite simplicial complex
$\mathcal{T}$ in some $\R^M$, with vertices in $\Ralg^M$, and a
semialgebraic homeomorphism $\varkappa\colon|\mathcal{T}|\to X$, such that
each $X_i$ is a union of images under $\varkappa$ of open simplices of
$\mathcal{T}$.
\end{theorem}

Here an \emph{open simplex} is the relative interior of a simplex, and
the realisation $|\mathcal{T}|$ is the disjoint union of the open
simplices of $\mathcal{T}$. Each point $p\in|\mathcal{T}|$ has barycentric
coordinates $(\lambda_v(p))_v$, indexed by the vertices $v$ of
$\mathcal{T}$, and these are continuous semialgebraic functions on
$|\mathcal{T}|$. The theorem is \citet[Theorem 9.2.1]{BochnakCosteRoy1998},
which is proved there over an arbitrary real closed field; see also
\citet{Lojasiewicz1964}. I apply it over the real closed field $\Ralg$,
to the sets of points of $X$ and of the $X_i$ with coordinates in
$\Ralg$; the set $X\cap\Ralg^N$ is closed and bounded in $\Ralg^N$. This
gives $\mathcal{T}$ and a homeomorphism defined over $\Ralg$. The formulas
which define its graph define a subset of the corresponding real space,
the extension of the graph to $\R$ \citep[Proposition 5.1.1 and
Definition 5.1.2]{BochnakCosteRoy1998}, and the assertions that this
subset is the graph of a map $\varkappa$,
that $\varkappa$ is a continuous bijection of $|\mathcal{T}|$ onto $X$ and
that each $X_i$ is the image of a given union of open simplices are
expressed by first-order sentences with parameters in $\Ralg$; so they
hold over $\R$ because they hold over $\Ralg$, by the transfer principle
\citep[Proposition 5.2.3]{BochnakCosteRoy1998}. A continuous bijection of compact
spaces is a homeomorphism. The formal proof uses the corresponding
theorem \lean{Geo.SA.triangulation} of the library \citep{OAIrepo}.

\section{Reduction to algebraic coefficients}
\label{sec:qbar}

\begin{proposition}
\label{prop:qbar}
Suppose that some non-zero $f\in\C[x_1,\dots,x_n]$ has $M_m(f)=0$ for all
$m\ge1$. Then there is a non-constant $f_0\in\Qbar[x_1,\dots,x_n]$ with
$M_m(f_0)=0$ for all $m\ge1$.
\end{proposition}

\begin{proof}
Let $A$ be the finite set of exponents $\alpha\in\N^n$ of the monomials of
$f$, and write a general polynomial with these monomials as
$f_c=\sum_{\alpha\in A}c_\alpha x^\alpha$. Since $\int_{[0,1]^n}x^\beta\,\dd
x=\prod_i(\beta_i+1)^{-1}$ is rational, expanding $f_c^m$ shows that
$M_m(f_c)=\mu_m(c)$ for a polynomial $\mu_m\in\Q[c_\alpha:\alpha\in A]$.
Fix $\alpha_0\in A$ with a non-zero coefficient in $f$, and let $t$ be a
further variable. Let $J$ be the ideal of $\Qbar[c,t]$ generated by the
polynomials $\mu_m$, $m\ge1$, and by $t\,c_{\alpha_0}-1$. If $J$ had
no zero in $\Qbar^{A}\times\Qbar$, then by the Nullstellensatz $1\in J$,
and the resulting identity $1=\sum_ia_ib_i$, a finite sum with $b_i$
among the generators and $a_i\in\Qbar[c,t]$, would show that the
generators have no common zero in $\C^A\times\C$ either. But the coefficients of $f$,
together with the inverse of its coefficient at $\alpha_0$, are such a zero.
So there is a zero $(c,t)$ with algebraic coordinates. The polynomial
$f_0=f_c$ has algebraic coefficients, vanishing moments, and
$c_{\alpha_0}\ne0$. So $f_0\ne0$, and $f_0$ is not constant, because a
constant $c\ne0$ has $M_1=c\ne0$.
\end{proof}

The same use of the Nullstellensatz, for polynomials in one variable,
is the third reduction in the proof of Theorem~4.1 of
\citet{FrancoisePakovichYomdinZhao2011}. Equivalently: the $\Q$-algebra generated by the coefficients of $f$ and
the inverse of one non-zero coefficient is finitely generated, so it has
a homomorphism to $\Qbar$, and this homomorphism preserves the vanishing
of the moments.

\section{The Cauchy transform of the value distribution}
\label{sec:cauchy}

Let $f\in\C[x_1,\dots,x_n]$ be non-zero, and put
\begin{equation}
R_0=\sup_{x\in[0,1]^n}|f(x)|,\qquad
\Phi(s)=\int_{[0,1]^n}\frac{\dd x}{s-f(x)} .
\label{eq:Phi}
\end{equation}
The integral defining $\Phi(s)$ converges absolutely for almost every
$s\in\C$, by the next lemma.

\begin{lemma}
\label{lem:Phi-loc}
The function $(s,x)\mapsto1/(s-f(x))$ is integrable on $K\times[0,1]^n$ for
every compact $K\subset\C$. Hence $\Phi$ is defined almost everywhere and
is locally integrable.
\end{lemma}

\begin{proof}
Let $K$ lie in the disc $|s|<\rho$. For every $z\in\C$,
\begin{equation}
\int_{|s|<\rho}\frac{\dA(s)}{|s-z|}\le\int_{|s-z|<\rho}\frac{\dA(s)}{|s-z|}
+\frac{1}{\rho}\,\pi\rho^2=3\pi\rho,
\label{eq:disc-bound}
\end{equation}
since $|s-z|^{-1}\le\rho^{-1}$ off the disc $|s-z|<\rho$. The claim follows
from Tonelli's theorem, with $z=f(x)$.
\end{proof}

\begin{lemma}[the $\dbar$ equation]
\label{lem:dbar-Phi}
For every $X\in C_c^\infty(\C)$,
\begin{equation}
\int_{\C}\Phi(s)\,\dbar X(s)\,\dA(s)=-\pi\int_{[0,1]^n}X(f(x))\,\dd x .
\label{eq:dbar-Phi}
\end{equation}
\end{lemma}

\begin{proof}
For $X\in C_c^\infty(\C)$ and $z\in\C$ the Cauchy--Pompeiu formula
\citep[Theorem 1.2.1]{Hormander1990} gives
\begin{equation}
\int_{\C}\frac{\dbar X(s)}{s-z}\,\dA(s)=-\pi X(z).
\label{eq:pompeiu}
\end{equation}
Put $z=f(x)$ and integrate over the cube. The order of integration may
be exchanged by \autoref{lem:Phi-loc}, since $\dbar X$ is bounded with
compact support.
\end{proof}

\begin{lemma}[the far field]
\label{lem:far}
If $M_m(f)=0$ for all $m\ge1$, then $\Phi(s)=1/s$ for $|s|>R_0$.
\end{lemma}

\begin{proof}
For $|s|>R_0$ the series $1/(s-f(x))=\sum_{m\ge0}f(x)^m/s^{m+1}$ converges
uniformly on the cube. Integrating term by term gives
$\Phi(s)=\sum_{m\ge0}M_m(f)/s^{m+1}$, with $M_0(f)=1$.
\end{proof}

The rest of this section is an estimate for $\Phi$ near the origin. The
function $\Phi$ may be unbounded near any value of $f$ on the cube; only
its behaviour near $0$ matters for the Mellin transform of
\autoref{sec:mellin}.

\begin{lemma}[logarithmic integrability]
\label{lem:logint}
For every $n\ge0$ and every non-zero $f\in\C[x_1,\dots,x_n]$,
\begin{equation}
\int_{[0,1]^n}\logp\frac{1}{|f(x)|}\,\dd x<\infty .
\end{equation}
\end{lemma}

\begin{proof}
First let $p(t)=c\prod_{i=1}^d(t-r_i)$ be a non-zero polynomial in one
variable. For non-zero $a,b\in\C$ one has
$\logp(1/|ab|)\le\logp(1/|a|)+\logp(1/|b|)$, and $|t-r|\ge|t-\Re r|$ for
real $t$. Hence
\begin{equation}
\int_0^1\logp\frac{1}{|p(t)|}\,\dd t\le\logp\frac1{|c|}+\sum_{i=1}^d
\int_{\R}\logp\frac{1}{|t-\Re r_i|}\,\dd t=\logp\frac{1}{|c|}+2d,
\label{eq:log-one}
\end{equation}
because $\int_{-1}^1(-\log|u|)\,\dd u=2$. The point is that the bound
depends on $p$ only through its degree and its leading coefficient; this
is what makes the following induction work.

The lemma is proved by induction on $n$. For $n=0$ the polynomial is a
non-zero constant and the cube is a point, so the claim is trivial. For
$n\ge1$ write $f=\sum_{k=0}^dc_k(x')\,x_n^k$ with $x'=(x_1,\dots,x_{n-1})$
and $c_d\ne0$. By the induction hypothesis $\logp(1/|c_d|)$ is integrable
on $[0,1]^{n-1}$, and in particular $c_d(x')\ne0$ for almost every $x'$.
For such $x'$, \eqref{eq:log-one} bounds the integral of
$\logp(1/|f(x',t)|)$ over $t\in[0,1]$ by $\logp(1/|c_d(x')|)+2d$. The claim
follows by Tonelli's theorem.
\end{proof}

\begin{lemma}[a kernel bound]
\label{lem:kernel}
For $z\in\C\setminus\{0\}$,
\begin{equation}
\int_{|s|<1}\frac{\dA(s)}{|s|\,|s-z|}\le 4\pi+8\pi\log2+8\pi\logp\frac{1}{|z|}.
\label{eq:kernel}
\end{equation}
\end{lemma}

\begin{proof}
Split the disc into three parts. Where $|s-z|<|z|/2$ one has $|s|>|z|/2$,
so the integrand is at most $(2/|z|)\,|s-z|^{-1}$, and the integral over
this part is at most $(2/|z|)\cdot2\pi\cdot|z|/2=2\pi$. Where $|s|<|z|/2$
one has $|s-z|>|z|/2$, and the integral is at most $2\pi$ in the same way.
On the rest, $|s|\ge|z|/2$ and $|s-z|\ge|z|/2$. There $|s-z|\ge|s|/4$: if
$|s|\ge2|z|$ then $|s-z|\ge|s|-|z|\ge|s|/2$, and otherwise
$|s-z|\ge|z|/2>|s|/4$. So the integrand is at most $4/|s|^2$, and the
integral over the part of the annulus $|z|/2\le|s|<1$ is at most
$8\pi\logp(2/|z|)\le8\pi\log 2+8\pi\logp(1/|z|)$.
\end{proof}

\begin{lemma}[the bulk estimate]
\label{lem:bulk}
Let $f\ne0$. Then
\begin{equation}
\int_{|s|<1}\frac{|\Phi(s)|}{|s|}\,\dA(s)<\infty .
\label{eq:bulk}
\end{equation}
Consequently, for every $w>0$, every measurable set $S$ in the unit disc
and every measurable function $k$ on $S$ with $|k(s)|\le|s|^{w-1}$, the
integral $\int_Sk\,\Phi\,\dA$ converges absolutely; and for $w\in(0,1]$
it is bounded uniformly in $S$, $k$ and $w$.
\end{lemma}

\begin{proof}
By Tonelli's theorem and \autoref{lem:kernel}, the integral in
\eqref{eq:bulk} is at most
\begin{equation}
\int_{[0,1]^n}\int_{|s|<1}\frac{\dA(s)}{|s|\,|s-f(x)|}\,\dd x
\le4\pi+8\pi\log2+8\pi\int_{[0,1]^n}\logp\frac{1}{|f(x)|}\,\dd x,
\end{equation}
which is finite by \autoref{lem:logint}; the set where $f(x)=0$ is a null
set, as the zero set of a non-zero polynomial. For the second statement, $|s|^{w-1}\le|s|^{-1}$ when $|s|<1$ and
$0<w\le1$; and for $w>1$ the function $|s|^{w-1}$ is bounded on the disc,
while $\Phi$ is integrable there by \autoref{lem:Phi-loc}.
\end{proof}

\section{Thimble currents and the sector identity}
\label{sec:sector}

The following definition isolates what the geometric part of the paper
provides. It involves no hypothesis on the moments.

\begin{definition}
\label{def:thimble}
Let $f\in\Qbar[x_1,\dots,x_n]$ be non-constant. A \emph{thimble current}
for $f$ consists of angles $\gamma_1<\theta_1<\theta_2<\gamma_2$ in
$\pi\Q$ with $\gamma_2-\gamma_1<\pi$, an integer $N\ge1$, semialgebraic
functions $F,g\colon\R^N\to\C$, and a real number $R\ge R_0$, with
$R_0=\sup_{[0,1]^n}|f|$ as in \eqref{eq:Phi}, such that, with
$V=\cone(\gamma_1,\gamma_2)$:
\begin{itemize}
\item[(T1)] for every compact $K\subset V$, the function $g$ is integrable
on $F^{-1}(K)$;
\item[(T2)] for every $X\in C_c^\infty(V)$,
\begin{equation}
\int_{\R^N}\dbar X(F(\xi))\,g(\xi)\,\dd\xi=\int_{[0,1]^n}X(f(x))\,\dd x;
\label{eq:T2}
\end{equation}
\item[(T3)] $|F(\xi)|\le R$ for every $\xi$ with $g(\xi)\ne0$.
\end{itemize}
The sector $S=S(\theta_1,\theta_2)$, whose closure in
$\C\setminus\{0\}$ lies in $V$, is the \emph{sector of the thimble
current}. The current to which the name refers is the push-forward
$F_*(g\,\dd\xi)$ of the density $g\,\dd\xi$ by $F$, restricted to $V$;
the data above are a presentation of it.
\end{definition}

Recall that $X$ and $\dbar X$ are extended by zero outside $V$. The
integral on the left of \eqref{eq:T2} converges by (T1), since $\dbar X$
is bounded with compact support in $V$. In words, (T1) and (T2) say that
the push-forward $F_*(g\,\dd\xi)$ is a complex Radon measure on the cone
$V$ whose $\dbar$, in the sense of distributions, is $-f_*(\dd x)$ there;
and (T3) says that it is carried by a bounded set. The existence of
thimble currents is the content of \autoref{thm:thimble}. Nothing is
assumed about the behaviour of $F_*(g\,\dd\xi)$ at the vertex of the
cone; \autoref{lem:mass} shows that semialgebraicity gives enough control
there.

\begin{lemma}[uniqueness for $\dbar$]
\label{lem:dbar-unique}
Let $V\subseteq\C$ be open and connected, and let $\Lambda\colon
C_c(V)\to\C$ be a linear functional such that for every compact $K\subset
V$ there is a constant $C_K$ with $|\Lambda(\varphi)|\le C_K\sup|\varphi|$
whenever $\supp\varphi\subseteq K$. Suppose that
$\Lambda(\dbar X)=0$ for every $X\in C_c^\infty(V)$, and that there is a
non-empty open set $V'\subseteq V$ with $\Lambda(\varphi)=0$ for every
$\varphi\in C_c(V')$. Then $\Lambda=0$.
\end{lemma}

This is a form of Weyl's lemma together with the identity theorem: a
distribution annihilated by $\dbar$ is a holomorphic function
\citep[Theorem 4.4.1, applied to the Cauchy--Riemann
operator]{Hormander1990ALPDO}. Since the functional
$\Lambda$ is given here on continuous rather than smooth functions, I
include the short direct proof.

\begin{proof}
Let $W$ be the union of all open sets $U\subseteq V$ such that $\Lambda$
vanishes on $C_c(U)$. By a partition of unity, $\Lambda$ vanishes on
$C_c(W)$. The set $W$ is open and contains $V'$, so it is enough to show
that $W$ is closed in $V$.

Fix $\chi\in C_c^\infty(\C)$ with $\chi\ge0$, with support in the unit
disc and with $\int\chi\,\dA=1$, and put
$\chi_\eps(s)=\eps^{-2}\chi(s/\eps)$. Let $s_0\in V$ be a limit point of
$W$, and choose $r>0$ such that the disc $\mathbb{D}(s_0,3r)$ lies in $V$. For
$0<\eps<r$ and $s\in \mathbb{D}(s_0,2r)$ the function
$\zeta\mapsto\chi_\eps(\zeta-s)$ lies in $C_c^\infty(V)$, and I put
\begin{equation}
e_\eps(s)=\Lambda\bigl(\chi_\eps(\cdot-s)\bigr).
\end{equation}
The difference quotients of $s\mapsto\chi_\eps(\cdot-s)$ converge
uniformly, with supports in a fixed compact subset of $V$. By the bound
on $\Lambda$, the function $e_\eps$ is therefore continuously
differentiable on $\mathbb{D}(s_0,2r)$, with
\begin{equation}
\dbar e_\eps(s)=-\Lambda\bigl((\dbar\chi_\eps)(\cdot-s)\bigr)
=-\Lambda\bigl(\dbar[\chi_\eps(\cdot-s)]\bigr)=0 .
\end{equation}
So $e_\eps$ is holomorphic on $\mathbb{D}(s_0,2r)$. Since $s_0$ is a limit point of
$W$, there is a disc $\mathbb{D}(s_1,2\eta)\subseteq W\cap \mathbb{D}(s_0,r)$. If $\eps<\eta$
and $s\in \mathbb{D}(s_1,\eta)$ then $\chi_\eps(\cdot-s)$ has support in $W$, so
$e_\eps(s)=0$. By the identity theorem $e_\eps=0$ on $\mathbb{D}(s_0,2r)$ for all
$\eps<\min(\eta,r)$.

Now let $\varphi\in C_c(\mathbb{D}(s_0,r))$ and put
$\varphi_\eps(\zeta)=\int\varphi(s)\chi_\eps(\zeta-s)\,\dA(s)$. The
Riemann sums of this integral converge uniformly in $\zeta$, with supports
in a fixed compact set, so
$\Lambda(\varphi_\eps)=\int\varphi(s)\,e_\eps(s)\,\dA(s)=0$. As $\eps\to0$,
$\varphi_\eps\to\varphi$ uniformly with supports in a fixed compact subset
of $V$, and so $\Lambda(\varphi)=\lim\Lambda(\varphi_\eps)=0$. Hence
$\mathbb{D}(s_0,r)\subseteq W$, and $W$ is closed in $V$.
\end{proof}

\begin{proposition}[the sector identity]
\label{prop:sector}
Let $f\in\Qbar[x_1,\dots,x_n]$ be non-constant with $M_m(f)=0$ for all
$m\ge1$, and suppose that $f$ has a thimble current, with the notation of
\autoref{def:thimble}. Then for every $\varphi\in C_c(V)$,
\begin{equation}
\int_V\varphi(s)\Bigl(\Phi(s)-\frac1s\Bigr)\dA(s)
=-\pi\int_{\R^N}\varphi(F(\xi))\,g(\xi)\,\dd\xi .
\label{eq:sector}
\end{equation}
\end{proposition}

\begin{proof}
For $\varphi\in C_c(V)$, extended by zero to $\C$, let
$\Lambda(\varphi)$ be the difference of the two sides of
\eqref{eq:sector}. By \autoref{lem:Phi-loc} and (T1) this is
a linear functional on $C_c(V)$ which satisfies the bound required in
\autoref{lem:dbar-unique}; note that $0\notin V$, so $1/s$ is locally
bounded on $V$. The cone $V$ is connected.

Let $X\in C_c^\infty(V)$. By \autoref{lem:dbar-Phi},
$\int\Phi\,\dbar X\,\dA=-\pi\int_{[0,1]^n}X(f)\,\dd x$. By the
Cauchy--Pompeiu formula \eqref{eq:pompeiu} with $z=0$,
$\int\dbar X(s)\,s^{-1}\dA=-\pi X(0)=0$. By (T2),
$\pi\int\dbar X(F)\,g\,\dd\xi=\pi\int_{[0,1]^n}X(f)\,\dd x$. Combining
these with the signs of \eqref{eq:sector},
$\Lambda(\dbar X)=-\pi\int X(f)-0+\pi\int X(f)=0$.

Let $V'=\{s\in V:|s|>R\}$, which is open and not empty. If $\varphi\in
C_c(V')$ then $\varphi\,(\Phi-1/s)=0$ by \autoref{lem:far}, since $R\ge
R_0$, and $\varphi(F(\xi))\,g(\xi)=0$ for all $\xi$ by (T3). So $\Lambda$ vanishes
on $C_c(V')$. By \autoref{lem:dbar-unique}, $\Lambda=0$.
\end{proof}

\section{The Mellin transform}
\label{sec:mellin}

In this section $f\in\Qbar[x_1,\dots,x_n]$ is non-constant, all its
moments vanish, and it has a thimble current, with the notation of
\autoref{def:thimble}; $S=S(\theta_1,\theta_2)$ is its sector, and
$\Sigma=F^{-1}(S)\subseteq\R^N$. The sector identity is applied to the
radial weight $|s|^{w-1}$ on $S$. Three things have to be computed or
estimated: the contribution of $1/s$, the contribution of $\Phi$, and the
integral over the thimble.

\begin{lemma}
\label{lem:a}
For $w>0$,
\begin{equation}
\int_S\frac{|s|^{w-1}}{s}\,\dA(s)=\frac{c_S}{w},\qquad
c_S=\ii\,\bigl(\e^{-\ii\theta_2}-\e^{-\ii\theta_1}\bigr),
\end{equation}
and $c_S$ is a non-zero algebraic number.
\end{lemma}

\begin{proof}
In polar coordinates $|s|^{w-1}/s=r^{w-2}\e^{-\ii\theta}$, so the integral
is $\int_0^1r^{w-1}\,\dd r\int_{\theta_1}^{\theta_2}\e^{-\ii\theta}\,\dd
\theta$. The number $c_S$ is algebraic because $\theta_1,\theta_2\in\pi\Q$,
and it is not zero because $0<\theta_2-\theta_1<2\pi$.
\end{proof}

What matters here is that the angular integral is a non-zero algebraic
number. A weight whose phase cancelled that of $1/s$, such as
$|s|^{w}/\bar s$, for which the integrand is $|s|^{w-2}$, would give
instead the opening $\theta_2-\theta_1$ of the sector, a rational multiple of $\pi$, and the argument would yield
nothing.

\begin{lemma}
\label{lem:B}
The integral
\begin{equation}
B(w)=\int_S|s|^{w-1}\,\Phi(s)\,\dA(s)
\end{equation}
converges absolutely for $\Re w>0$ and defines a holomorphic function
there. It is bounded for $w\in(0,1]$.
\end{lemma}

\begin{proof}
Convergence and the bound are \autoref{lem:bulk}. For $\Re w\ge\sigma>0$
the integrand is holomorphic in $w$ and dominated by the integrable
function $|s|^{\sigma-1}|\Phi(s)|$ on $S$, so $B$ is holomorphic.
\end{proof}

The integral over the thimble need not converge for small $w$, because
(T1) gives no control of $g$ near $F^{-1}(0)$. The next lemma shows that
it converges for large $w$. It uses only that $F$ and $g$ are
semialgebraic and that $g$ is integrable away from the vertex of the
sector.

\begin{lemma}[tame mass]
\label{lem:mass}
Let $N\ge1$, let $F,g\colon\R^N\to\C$ be semialgebraic, let
$S=S(\theta_1,\theta_2)$ with $\theta_1,\theta_2\in\pi\Q$ and
$\theta_1<\theta_2<\theta_1+\pi$, and let
$\Sigma=F^{-1}(S)$. Suppose that for every $r>0$ the function $g$ is
integrable on $\{\xi\in\Sigma:|F(\xi)|\ge r\}$. Then there is $w_0>0$ such
that $|F|^{w_0-1}|g|$ is integrable on $\Sigma$.
\end{lemma}

\begin{proof}
Let $\mathfrak{r}=|F|$ and $h=|g|$ on $\Sigma$, and $\mathfrak{r}=h=0$ off $\Sigma$; these
functions are semialgebraic, $0\le \mathfrak{r}\le1$, and $\mathfrak{r}>0$ on $\Sigma$. Let
$T=\mathfrak{r}\circ\Theta$ and $H=(h\circ\Theta)J_\Theta$ on $(0,1)^N$, with $\Theta$
as in \eqref{eq:Theta}, and apply \autoref{thm:rect} to $T$ and $H$. By
\eqref{eq:rect-cov}, for $w>0$,
\begin{equation}
\int_\Sigma|F|^{w-1}|g|\,\dd\xi=\sum_k\int_{(0,1)^N}(T\circ\tau_k)^{w-1}
(H\circ\tau_k)\,|\det\tau_k'|\,\dd y,
\label{eq:mass}
\end{equation}
where the power $(T\circ\tau_k)^{w-1}$ is understood to be $0$ where
$T\circ\tau_k=0$; the same convention for powers is made in
\autoref{thm:z} below.
Fix $k$. The function $T\circ\tau_k$ is monomial and non-negative, so it
is either identically zero or positive on the whole open cube. If
$T\circ\tau_k=0$ identically, or $H\circ\tau_k=0$
identically, the $k$th term vanishes. Otherwise
$T\circ\tau_k=y^{\kappa}u$ with $\kappa\in\N^N$ and a unit $u>0$, and
$(H\circ\tau_k)|\det\tau_k'|=y^{\lambda}v$ with $\lambda\in\Z^N$ and a
unit $v>0$.

I claim that $\lambda_i>-1$ for every $i$ with $\kappa_i=0$. Let
$\kappa_i=0$ and let $Y_i$ be the set of $y\in(0,1)^N$ with $y_j>1/2$ for
all $j\ne i$. On $Y_i$ the function $y^\kappa u$ is bounded below by some
$r_0>0$. So $\Theta\circ\tau_k$ maps $Y_i$ into the set where
$\mathfrak{r}\ge r_0$, which is the set $\{\xi\in\Sigma:|F(\xi)|\ge r_0\}$ of the
hypothesis, because $\mathfrak{r}=0$ off $\Sigma$. Since $h$ is integrable on
this set, the change of variables formula gives $\int_{Y_i}y^\lambda
v\,\dd y<\infty$. On $Y_i$ the function $y^\lambda v$ is bounded below by a
positive multiple of $y_i^{\lambda_i}$. Hence $\int_0^1y_i^{\lambda_i}\,\dd
y_i<\infty$, that is, $\lambda_i>-1$.

Now choose $w_0>0$ so large that $(w_0-1)\kappa_i+\lambda_i>-1$ for all $i$
with $\kappa_i\ge1$, in all the charts. With the claim, the same
inequality holds for all $i$, and every term of \eqref{eq:mass} with
$w=w_0$ is finite.
\end{proof}

Let $0<r\le1$. By (T1), $g$ is integrable on $F^{-1}(K)$ for the compact
set $K=\{\rho\e^{\ii\theta}:r\le\rho\le1,\
\theta_1\le\theta\le\theta_2\}\subset V$, which contains $\{s\in S:|s|\ge r\}$. So \autoref{lem:mass}
applies to the thimble current, and I fix $w_0>0$ such that
\begin{equation}
\int_{\Sigma}|F(\xi)|^{w_0-1}\,|g(\xi)|\,\dd\xi<\infty .
\label{eq:T4}
\end{equation}

\begin{lemma}[the weighted identity]
\label{lem:weighted}
For every real $w\ge w_0$,
\begin{equation}
B(w)-\frac{c_S}{w}=-\pi\int_{\Sigma}|F(\xi)|^{w-1}\,g(\xi)\,\dd\xi,
\label{eq:weighted}
\end{equation}
and the integral on the right converges absolutely.
\end{lemma}

\begin{proof}
Let $\chi_j(s)=\min\bigl(1,\max(0,\,j\dist(s,\C\setminus S)-1)\bigr)$. Then
$\chi_j$ is continuous with compact support in $S$, $0\le\chi_j\le1$, and
$\chi_j\to1$ pointwise on $S$. The function $\chi_j(s)|s|^{w-1}$ lies in
$C_c(S)\subseteq C_c(V)$, and \eqref{eq:sector} gives
\begin{equation}
\int_S\chi_j(s)\,|s|^{w-1}\Bigl(\Phi(s)-\frac1s\Bigr)\dA(s)
=-\pi\int_{\Sigma}\chi_j(F(\xi))\,|F(\xi)|^{w-1}\,g(\xi)\,\dd\xi .
\end{equation}
Let $j\to\infty$. On the left the integrand is dominated by
$|s|^{w-1}|\Phi|+|s|^{w-2}$; the first term is integrable on $S$ by
\autoref{lem:bulk}, and the second because $w>0$, as in \autoref{lem:a}.
On the right the integrand is dominated by
$|F|^{w-1}|g|\le|F|^{w_0-1}|g|$ on $\Sigma$, since $|F|<1$ there, and
this is integrable by \eqref{eq:T4}. The claim follows by dominated
convergence and \autoref{lem:a}.
\end{proof}

The right-hand side of \eqref{eq:weighted} is an integral of a power of a
semialgebraic function against a semialgebraic density. The following
theorem, proved in \autoref{sec:z}, controls such integrals.

\begin{theorem}[Laurent coefficients of semialgebraic Mellin integrals]
\label{thm:z}
Let $N\ge1$, let $\mathfrak{r}\colon\R^N\to[0,\infty)$ be bounded and
semialgebraic, and let $\tilde g\colon\R^N\to\C$ be semialgebraic. Put
$\mathfrak{r}^w=0$ where $\mathfrak{r}=0$, and suppose that
$\mathfrak{r}^{w_0}\tilde g$ is integrable for some $w_0>0$. Then $\mathfrak{r}^w\tilde g$ is
integrable for every $w\ge w_0$, and the function
\begin{equation}
I(w)=\int_{\R^N}\mathfrak{r}(\xi)^{w}\,\tilde g(\xi)\,\dd\xi,\qquad w\ge w_0,
\end{equation}
has the following property. There are $\eps>0$, a polynomial
\begin{equation}
Q(w)=\prod_{i=1}^{q}(\kappa_iw+\lambda_i)\qquad\text{with integers }
\kappa_i\ge1\text{ and }\lambda_i,\quad q\ge0,
\label{eq:Q}
\end{equation}
and a function $G$, holomorphic on the half-plane $\Re w>-\eps$, all of
whose Taylor coefficients at $w=0$ lie in $\Per$, such that
$Q(w)\,I(w)=G(w)$ for all real $w\ge w_0$. Consequently, if $A$ is a
real-analytic function on $(0,\infty)$, with complex values, such that $A(w)=I(w)$ for $w\ge w_0$,
and if $wA(w)$ has a limit $L$ as $w\to0^+$, then $L\in\Per$.
\end{theorem}

Only the last assertion, on the limit $L$, is used in this paper, in
the proof of \autoref{prop:mellin}; the first assertion is the
structural statement from which it follows.
The polynomial $Q$ produced by the proof has no zeros in $[w_0,\infty)$:
each of its factors is positive there, as is shown in the proof of
\autoref{prop:z-period}. Thus $I$ is the restriction to
$[w_0,\infty)$ of the function $G/Q$,
which is meromorphic on the half-plane $\Re w>-\eps$ with poles among the
rational numbers $-\lambda_i/\kappa_i$, and whose Laurent coefficients at
$0$ are periods, since the Taylor coefficients of $w^{m}/Q(w)$ at $0$ are
rational when $w^m$ is the exact power of $w$ dividing $Q$. Some of the
numbers $-\lambda_i/\kappa_i$ may lie in $(0,w_0)$; this is harmless,
since the argument uses only analytic continuation from $[w_0,\infty)$.

The theorem is close to known results. The meromorphic continuation of
integrals of complex powers, with poles at rational points, is the
theorem of \citet{BernsteinGelfand1969} and \citet{Atiyah1970}. That the
Laurent coefficients at integer points are periods was proved by
\citet[Theorems 1.2 and 2.8, in the numbering of the published
version]{BelkaleBrosnan2003} for
integrals $\int_\Delta f^w\omega$ of a regular function $f\ge0$ against an
algebraic differential form $\omega$ of top degree over a compact
semialgebraic domain $\Delta$ in a smooth algebraic variety, all defined
over a subfield of $\Ralg$, where $\Delta$ is assumed to be
``preoriented semiarithmetic'' in their terminology; and the analogous statement for the Laurent coefficients of
dimensionally regularised Feynman integrals, proved by sector
decomposition and integration by parts, is due to
\citet{BognerWeinzierl2009}. \citet{CluckersMiller2013} and the papers
cited there study the integrability and the asymptotics of parametric
integrals of subanalytic functions, without the arithmetic. In
\autoref{thm:z} the function $\mathfrak{r}$ and the density $\tilde g$ are arbitrary
semialgebraic functions on $\R^N$, with no continuity or compactness
assumed, and the density may fail to be integrable. The proof by
rectilinearisation is short once \autoref{thm:rect} is
available. In the formal development the theorem is called ``Theorem Z'',
and only its last assertion is formalised (Appendix~\ref{app:lean}).

\begin{proposition}
\label{prop:mellin}
Let $f\in\Qbar[x_1,\dots,x_n]$ be non-constant with $M_m(f)=0$ for all
$m\ge1$. If $f$ has a thimble current, then $1/\pi\in\Per$.
\end{proposition}

\begin{proof}
Define $\mathfrak{r}=|F|$ and $\tilde g=g/|F|$ on $\Sigma$, and $\mathfrak{r}=0$, $\tilde g=0$
off $\Sigma$. These functions are semialgebraic, $0\le \mathfrak{r}\le1$, and
$\mathfrak{r}^{w_0}|\tilde g|=|F|^{w_0-1}|g|$ on $\Sigma$, which is integrable by
\eqref{eq:T4}. The integral $I(w)$ of \autoref{thm:z} is the integral on
the right of \eqref{eq:weighted}. Hence $I(w)=A(w)$ for $w\ge w_0$, where
\begin{equation}
A(w)=\frac1\pi\Bigl(\frac{c_S}{w}-B(w)\Bigr).
\end{equation}
By \autoref{lem:B}, $A$ is real-analytic on $(0,\infty)$ and
$wA(w)\to c_S/\pi$ as $w\to0^+$. By \autoref{thm:z}, $c_S/\pi\in\Per$.
Since $c_S$ is a non-zero algebraic number (\autoref{lem:a}) and $\Per$ is
a $\Qbar$-algebra, $1/\pi\in\Per$.
\end{proof}

\section{Proof of \texorpdfstring{\autoref{thm:z}}{the theorem on Laurent coefficients}}
\label{sec:z}

This section is independent of the rest of the paper, apart from
\autoref{sec:prelim}. The plan is classical: reduce to monomial data by
rectilinearisation, and then continue the integral to $w=0$ by
integration by parts. Two points need care. After rectilinearisation the
integrand on the cube $(0,1)^N$ is a monomial times a function which is
analytic up to the boundary but does not vanish on the faces $y_j=1$; so
ordinary integration by parts in $y_j$ would produce integrals over these
faces. I use a variant without boundary terms. And the Taylor
coefficients at $w=0$ involve logarithms, which are not semialgebraic;
they are periods all the same.

Fix $w_0>0$. Say that a function $I\colon[w_0,\infty)\to\C$ is \emph{of
period type} if there are $\eps>0$, a polynomial $Q$ of the form
\eqref{eq:Q}, and a function $G$, holomorphic on the half-plane
$\Re w>-\eps$ with all Taylor coefficients at $0$ in $\Per$, such that
$Q(w)I(w)=G(w)$ for $w\ge w_0$. Since $\Per$ is a ring, the functions $G$
of this kind, for a given $\eps$, are closed under sums and under
multiplication by polynomials with coefficients in $\Qbar$. Hence the
functions of period type on $[w_0,\infty)$ are closed under sums, and
under multiplication by $\ii$ and by polynomials in $\Q[w]$: if
$Q_1I_1=G_1$ and $Q_2I_2=G_2$ on $[w_0,\infty)$, then
$Q_1Q_2(I_1+I_2)=Q_2G_1+Q_1G_2$ there, and the right-hand side is
holomorphic on the smaller of the two half-planes.

\subsection{Reduction to monomial integrals}

Let $\mathcal{S}_N$ be the set of semialgebraic functions
$[0,1]^N\to\R$ which are restrictions of real-analytic functions on a
neighbourhood of $[0,1]^N$. It is a ring which contains the polynomials
with coefficients in $\Ralg$ and the units of semialgebraic monomial
functions, extended to the closed cube. It is closed under the partial
derivatives $\partial_j$: the derivative is semialgebraic on the open
cube by \autoref{lem:sa-facts}(ii), and on the closed cube because it is
continuous there, so that its graph is the closure of its graph over
the open cube. And if $u\in\mathcal{S}_N$ has no zero on
$[0,1]^N$ then $1/u\in\mathcal{S}_N$.

\begin{lemma}
\label{lem:z-mono}
Under the hypotheses of \autoref{thm:z}, $\mathfrak{r}^w\tilde g$ is integrable for
$w\ge w_0$, and $I$ is a finite sum of functions of the form $J$ or $\ii
J$ with
\begin{equation}
J(w)=\int_{(0,1)^N}y^{w\kappa+\lambda}\,u(y)^{w}\,v(y)\,\dd y,\qquad
w\ge w_0,
\label{eq:J}
\end{equation}
where $\kappa\in\N^N$, $\lambda\in\Z^N$ with $w_0\kappa_i+\lambda_i>-1$
for every $i$, and $u,v\in\mathcal{S}_N$ with $u>0$ on $[0,1]^N$.
\end{lemma}

\begin{proof}
Let $C=\max(1,\sup \mathfrak{r})$. Then
$\mathfrak{r}^w|\tilde g|\le C^{w-w_0}\mathfrak{r}^{w_0}|\tilde g|$,
which gives the integrability. Splitting $\tilde g$ into real and
imaginary parts, I may assume that $\tilde g$ is real. The change of
variables \eqref{eq:Theta} gives $I(w)=\int_{(0,1)^N}T^wH\,\dd y$ with
$T=\mathfrak{r}\circ\Theta$ and $H=(\tilde g\circ\Theta)\,J_\Theta$, both
semialgebraic. Apply \autoref{thm:rect} to $T$ and $H$. By
\eqref{eq:rect-cov},
\begin{equation}
I(w)=\sum_k\int_{(0,1)^N}(T\circ\tau_k)^w\,(H\circ\tau_k)\,|\det
\tau_k'|\,\dd y .
\end{equation}
Fix $k$. If $T\circ\tau_k=0$ or $H\circ\tau_k=0$ identically, the $k$th
term is zero. Otherwise $T\circ\tau_k=y^\kappa u$, where the unit $u$ is
positive because $T\ge0$, and $\kappa\in\N^N$ because $T$ is bounded; and
$(H\circ\tau_k)\,|\det\tau_k'|=y^\lambda v$ with $\lambda\in\Z^N$ and a
unit $v$, as a product of monomial functions. The units are semialgebraic,
so $u,v\in\mathcal{S}_N$, and the $k$th term has the form \eqref{eq:J}.
The integrand at $w=w_0$ is integrable, and $u^{w_0}|v|$ is bounded below
by a positive constant, so $y^{w_0\kappa+\lambda}$ is integrable on the
cube, which means that $w_0\kappa_i+\lambda_i>-1$ for every $i$.
\end{proof}

\subsection{Integration by parts without boundary terms}

\begin{lemma}
\label{lem:ibp}
Let $e>-1$ and let $\phi$ be continuously differentiable on $[0,1]$.
Then
\begin{equation}
(e+1)\int_0^1s^{e}\phi(s)\,\dd s=\int_0^1s^{e+1}\bigl((e+2)\phi(s)-
(1-s)\phi'(s)\bigr)\,\dd s .
\label{eq:ibp}
\end{equation}
\end{lemma}

\begin{proof}
The function $s^{e+1}(1-s)\phi(s)$ vanishes at $s=0$ and at $s=1$, and
its derivative on $(0,1]$ is
$(e+1)s^e\phi-(e+2)s^{e+1}\phi+s^{e+1}(1-s)\phi'$, which
is integrable on $(0,1)$. Integrate over $[\delta,1]$ and let
$\delta\to0^+$; the derivative may be unbounded near $0$ when $e<0$, but
the boundary term $\delta^{e+1}(1-\delta)\phi(\delta)$ tends to $0$.
\end{proof}

The factor $1-s$ removes the boundary term at $s=1$, at the price of a
shift $e+1\mapsto e+2$ in one coefficient. This is a standard device; its
use here is that the right-hand side has the same form as the left, with
$e$ replaced by $e+1$ and with no integral over a face. Now fix
$\kappa\in\N^N$ and a function $u\in\mathcal{S}_N$ with $u>0$ on
$[0,1]^N$. For $\lambda\in\Z^N$ with $w_0\kappa_i+\lambda_i>-1$ for all
$i$, and for $v\in\mathcal{S}_N$, let $J_{\lambda,v}$ be the function
\eqref{eq:J}; the integral converges absolutely for $w\ge w_0$.

\begin{lemma}[the recursion]
\label{lem:z-rec}
Let $\lambda$ and $v$ be as above, let $1\le j\le N$, and let
$\lambda'=\lambda+e_j$, where $e_j$ is the $j$th unit vector. Then for
$w\ge w_0$,
\begin{equation}
(\kappa_jw+\lambda_j+1)\,J_{\lambda,v}(w)=(\kappa_jw+\lambda_j+2)\,
J_{\lambda',v}(w)-J_{\lambda',v_2}(w)-w\,J_{\lambda',v_3}(w),
\label{eq:rec}
\end{equation}
where $v_2=(1-y_j)\,\partial_jv$ and
$v_3=(1-y_j)\,(\partial_ju/u)\,v$ lie in $\mathcal{S}_N$.
\end{lemma}

\begin{proof}
Fix the variables other than $y_j$, and apply \autoref{lem:ibp} in the
variable $s=y_j$ with $e=w\kappa_j+\lambda_j>-1$ and $\phi=u^wv$, for
which $\phi'=u^w(\partial_jv+w(\partial_ju/u)v)$. Then multiply by the
remaining factors of $y^{w\kappa+\lambda}$ and integrate over the other
variables; all the integrands are integrable on the cube, so Fubini's
theorem applies.
\end{proof}

\subsection{The tame case}

\begin{lemma}[logarithms]
\label{lem:log}
Let $\phi\colon(0,1)^N\to(0,\infty)$ and $h\colon(0,1)^N\to\R$ be
semialgebraic, let $k\ge0$ be an integer, and suppose that
$|\log\phi|^k\,|h|$ is integrable. Then
\begin{equation}
\int_{(0,1)^N}(\log\phi(y))^k\,h(y)\,\dd y\in\Per .
\end{equation}
\end{lemma}

\begin{proof}
For $c>0$ and $r\in\R$ let $\ell(c,r)=1/r$ if $1<r<c$,
$\ell(c,r)=-1/r$ if $c<r<1$, and $\ell(c,r)=0$ otherwise. Then $\ell$ is
semialgebraic, $\int_\R\ell(c,r)\,\dd r=\log c$ and
$\int_\R|\ell(c,r)|\,\dd r=|\log c|$. The function
\begin{equation}
(y,r_1,\dots,r_k)\mapsto h(y)\prod_{i=1}^k\ell(\phi(y),r_i)
\end{equation}
on $(0,1)^N\times\R^k$, extended by zero to $\R^{N+k}$, is semialgebraic.
By Tonelli's theorem it is integrable, with the integral of its absolute
value equal to $\int|\log\phi|^k|h|$, and by Fubini's theorem its integral
is $\int(\log\phi)^kh$. This is a period by \autoref{prop:sa-period}.
\end{proof}

\begin{lemma}[the tame case]
\label{lem:z-tame}
If $\lambda_i\ge0$ for every $i$, then $J_{\lambda,v}$ is the restriction
to $[w_0,\infty)$ of a function $G$ which is holomorphic on a half-plane
$\Re w>-\eps$, $\eps>0$, and whose Taylor coefficients at $w=0$ lie in
$\Per$. In particular $J_{\lambda,v}$ is of period type, with $Q=1$.
\end{lemma}

\begin{proof}
Let $\eps=1/(1+\max_i\kappa_i)$, and for $\Re w>-\eps$ let
$G(w)=\int_{(0,1)^N}y^{w\kappa+\lambda}u^wv\,\dd y$. Let $0<\eps'<\eps$
and $M>0$. For $-\eps'\le\Re w\le M$ the integrand is dominated by a
constant multiple of $y^{-\eps'\kappa}$, and its $k$th derivative with
respect to $w$, which is $(\log(y^\kappa u))^k$ times the integrand, by a
constant multiple of $(1+\sum_i|\log y_i|)^k\,y^{-\eps'\kappa}$. Both are
integrable on the cube since $\eps'\kappa_i<1$. So $G$ is holomorphic,
and one may differentiate under the integral sign:
\begin{equation}
\frac{G^{(k)}(0)}{k!}=\frac{1}{k!}\int_{(0,1)^N}\bigl(\log(y^\kappa
u(y))\bigr)^k\,y^\lambda\,v(y)\,\dd y .
\end{equation}
Here $\phi=y^\kappa u$ is positive and semialgebraic, $h=y^\lambda v$ is
bounded and semialgebraic, and $|\log\phi|^k|h|$ is integrable. By
\autoref{lem:log} the Taylor coefficients are periods.
\end{proof}

\subsection{Conclusion}

\begin{proposition}
\label{prop:z-period}
For all $\lambda\in\Z^N$ with $w_0\kappa_i+\lambda_i>-1$ for every $i$,
and all $v\in\mathcal{S}_N$, the function $J_{\lambda,v}$ is of period
type.
\end{proposition}

\begin{proof}
By induction on the \emph{defect} $\sum_i\max(0,-\lambda_i)$,
simultaneously for all $v$. If the defect is $0$ this is
\autoref{lem:z-tame}. If it is positive, choose $j$ with $\lambda_j<0$.
Since $w_0\kappa_j+\lambda_j>-1$ and $\lambda_j\le-1$, one has
$\kappa_j\ge1$, so $\kappa_jw+\lambda_j+1$ is a factor of the kind allowed
in \eqref{eq:Q}, and it is positive for $w\ge w_0$. The vector $\lambda'=\lambda+e_j$ satisfies the same
inequalities as $\lambda$, and its defect is smaller by $1$. By the
induction hypothesis the three functions on the right of \eqref{eq:rec}
are of period type, hence so is the right-hand side: $Q'(w)$ times the
right-hand side is a function $G$ of the required kind, for some $Q'$ of
the form \eqref{eq:Q}. Then $Q(w)=(\kappa_jw+\lambda_j+1)\,Q'(w)$
satisfies $QJ_{\lambda,v}=G$ on $[w_0,\infty)$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:z}]
By \autoref{lem:z-mono} and \autoref{prop:z-period}, $I$ is a finite sum
of functions of period type, so it is of period type: $Q(w)I(w)=G(w)$ for
$w\ge w_0$.

Now let $A$ be real-analytic on $(0,\infty)$ with $A=I$ on
$[w_0,\infty)$, and suppose that $wA(w)\to L$ as $w\to0^+$. The functions
$QA$ and $G$ are real-analytic on $(0,\infty)$ and agree on
$[w_0,\infty)$, so they agree on $(0,\infty)$. Write $Q(w)=w^mQ_1(w)$ with
$Q_1\in\Q[w]$ and $Q_1(0)\ne0$. The Taylor coefficients of $1/Q_1$ at $0$
are rational, so $G(w)/Q_1(w)=\sum_{k\ge0}c_kw^k$ near $0$ with all
$c_k\in\Per$, and
\begin{equation}
wA(w)=w^{1-m}\sum_{k\ge0}c_kw^k
\end{equation}
for small $w>0$. If $m=0$ then $L=0$. If $m\ge1$, the existence of a
finite limit forces $c_k=0$ for $k<m-1$, and then $L=c_{m-1}$. In either
case $L\in\Per$.
\end{proof}

\begin{remark}
\label{rem:z-poles}
The hypothesis that the limit exists cannot be dropped: for $\mathfrak{r}=x_1x_2$
and $\tilde g=1/(x_1x_2)$ on the open unit square, both extended by
zero to the rest of $\R^2$, one has $I(w)=1/w^2$. The proof
gives the continuation of $I$ only to a half-plane $\Re w>-\eps$, which
is all that is needed; further integrations by parts in the tame case
would continue it to the whole plane, with poles at rational numbers, as
for the local zeta functions of \citet{Atiyah1970} and
\citet{BernsteinGelfand1969}.
\end{remark}

\section{Weighted asymptotic critical values}
\label{sec:kd}

The remaining sections construct a thimble current. From now on
$f\in\Qbar[z_1,\dots,z_n]$ is non-constant. To deform the cube inside
$\C^n$ while keeping each face in the flats that contain it, I use vector
fields whose $j$th component vanishes on $\{z_j=0\}$ and on $\{z_j=1\}$.
The size of the derivative of $f$ along such fields is measured by the
function
\begin{equation}
D(z)=\Bigl(\sum_{j=1}^n\varrho(z_j)^2\,|\partial_jf(z)|^2\Bigr)^{1/2},
\qquad\varrho(\zeta)=\min(|\zeta|,|\zeta-1|),
\label{eq:D}
\end{equation}
which is continuous and semialgebraic on $\C^n$. The weight $\varrho$ has
two roles. It vanishes at $0$ and at $1$, so that a field of the form
$v_j=\varrho(z_j)^2\,\overline{\partial_jf}\cdot(\ldots)$ preserves the
flats; this is what makes the side faces drop out of Stokes' theorem in
\autoref{prop:stokes-P}. And it grows like $|\zeta|$ at infinity. This
makes the quantity $D$ of the same kind
as the quantity $(1+|z|)\,|\nabla f(z)|$ of the Malgrange condition, and
it is what allows the normalised field \eqref{eq:field} of
\autoref{sec:push} to have at most linear growth (property (c)
there); a field of the form above has no such bound in general.

\begin{definition}
\label{def:kd}
The set $\KD(f)$ of \emph{weighted asymptotic critical values} of $f$ is
the set of $c\in\C$ for which there is a sequence $z^{(\ell)}\in\C^n$,
$\ell\in\N$, with $D(z^{(\ell)})\to0$ and $f(z^{(\ell)})\to c$.
\end{definition}

The sequence may be bounded or not. Bounded sequences give the critical
values of $f$ and of its restrictions to all the intersections of flats,
including the values of $f$ at the vertices of the cube, where $D=0$.
Indeed a limit point $z$ of such a sequence has $D(z)=0$, that is, for
each $j$ either $z_j\in\{0,1\}$ or $\partial_jf(z)=0$; this says that
$z$ is a critical point of the restriction of $f$ to the intersection
of the flats $\{\zeta_j=z_j\}$ over all $j$ with $z_j\in\{0,1\}$.
Unbounded sequences give values of the kind known, for the weight
$1+|z|$, as asymptotic critical values. The set of asymptotic critical
values of a polynomial is finite: \citet[Theorems 3.1 and
4.1]{KurdykaOrroSimon2000} prove that the set of generalised critical
values of a differentiable semialgebraic map $\R^n\to\R^k$, and the set
of asymptotic critical values of a complex polynomial map $\C^n\to\C^k$,
have dimension less than $k$. For
complex polynomials see also \citet{Rabier1997} and
\citet{JelonekKurdyka2003}. The condition that $|z|\,|\nabla f(z)|$
is bounded below along sequences which tend to infinity with $f(z)\to t_0$
is called the Malgrange condition for the fibre over $t_0$ in the
monograph of \citet[Definition 1.3.1]{Tibar2007}, where it is shown to
be equivalent to a transversality condition at infinity and to fail for
only finitely many $t_0$ (Proposition~1.3.2 and Corollary~1.2.13 there). Those theorems do not give the
statement needed here, because a lower bound for $(1+|z|)\,|\nabla f|$
does not give one for $D$: the weight $\varrho(z_j)$ degenerates
independently along each of the $2n$ flats, and $D$ behaves near them like
a logarithmic derivative. The following theorem is the corresponding
variant. It is a modest extension of the known results; the proof
below is by rectilinearisation.

\begin{theorem}
\label{thm:kd}
The set $\KD(f)$ is finite.
\end{theorem}

Finiteness is used through the following consequence. In
\autoref{sec:push} it is applied to a compact truncated angular sector,
that is, to a closed angular sector cut off at a finite radius, minus a
neighbourhood of its vertex.

\begin{corollary}
\label{cor:kd-lower}
If $A\subset\C$ is compact and disjoint from $\KD(f)$, then $D$ is
bounded below by a positive constant on $f^{-1}(A)$.
\end{corollary}

\begin{proof}
Otherwise there is a sequence $z^{(\ell)}$ with $f(z^{(\ell)})\in A$ and
$D(z^{(\ell)})\to0$; a subsequence of $f(z^{(\ell)})$ converges to a point
of $A\cap\KD(f)$.
\end{proof}

The rest of this section proves \autoref{thm:kd}. Let $N=2n$, identify
$\C^n$ with $\R^N$, and let $\Theta\colon(0,1)^N\to\C^n$ be the
diffeomorphism \eqref{eq:Theta}. Let $\beta(\zeta)=\zeta/\sqrt{1+|\zeta|^2}$
for $\zeta\in\C$; this is a semialgebraic homeomorphism of $\C$ onto the
open unit disc, and it does not increase distances. Indeed its real
derivative at $\zeta$ multiplies the vectors in the direction of $\zeta$
by $(1+|\zeta|^2)^{-3/2}$ and the vectors orthogonal to $\zeta$ by
$(1+|\zeta|^2)^{-1/2}$, so it has norm at most $1$. Consider the
following $3n+3$ semialgebraic functions on $\C^n$:
\begin{equation}
\Re z_j,\quad\Re z_j-1,\quad\Im z_j\quad(1\le j\le n),\qquad
E=\frac{D}{1+D},\quad\Re\beta(f),\quad\Im\beta(f).
\label{eq:kd-family}
\end{equation}
Apply \autoref{thm:rect} to their compositions with $\Theta$, and let
$\tau_k$ be the resulting charts. Put
$\phi_k=\Theta\circ\tau_k\colon(0,1)^N\to\C^n$. Each $\phi_k$ is a
real-analytic diffeomorphism onto an open set, and the union of these
open sets is dense in $\C^n$. The composition of each function in
\eqref{eq:kd-family} with each $\phi_k$ is monomial.

Since $f$ is not constant, $D$ does not vanish identically on any
non-empty open set: otherwise all $\partial_jf$ would vanish on the part
of that set which lies off the flats, which is again open and non-empty
because the flats are nowhere dense, and hence everywhere. So $E\circ\phi_k$ is not identically zero. The functions
$E\circ\phi_k$ and $\beta\circ f\circ\phi_k$ are bounded, and the first
and the real and imaginary parts of the second are monomial; so they
extend to real-analytic functions on a neighbourhood of the closed cube.
Let $\hat E_k\colon[0,1]^N\to[0,1]$ and $\hat\beta_k\colon[0,1]^N\to\C$
denote the extensions. Thus
\begin{equation}
\hat E_k(y)=y^{d}\,u(y),\qquad d\in\N^N,\quad u>0\ \text{on }[0,1]^N .
\label{eq:Ehat}
\end{equation}

\begin{lemma}[the logarithmic derivative of a monomial function]
\label{lem:logder}
Let $F$ be a monomial function on $(0,1)^N$, let $1\le i\le N$ and let
$\eps>0$. There is a constant $C$ such that $|\partial_iF(y)|\le C|F(y)|$
for all $y\in(0,1)^N$ with $y_i\ge\eps$.
\end{lemma}

\begin{proof}
If $F$ is identically zero there is nothing to prove. Otherwise
$F=y^du$, so $\partial_iF=F\cdot(d_i/y_i+\partial_iu/u)$, and
$\partial_iu/u$ is bounded on the cube.
\end{proof}

\begin{lemma}
\label{lem:kd-chart}
Fix a chart $\phi=\phi_k$, an index $i$ and $\eps>0$. There is a constant
$C$ such that, for all $y\in(0,1)^N$ with $y_i\ge\eps$,
\begin{equation}
\bigl|\partial_{y_i}\bigl(\beta\circ f\circ\phi\bigr)(y)\bigr|
\le C\,D(\phi(y)).
\label{eq:kd-chart}
\end{equation}
\end{lemma}

\begin{proof}
Write $z=\phi(y)$ and $z_j=\xi_j+\ii\eta_j$ with $\xi_j,\eta_j$ real. By
\autoref{lem:logder} applied to $\xi_j$, $\xi_j-1$ and $\eta_j$ as
functions of $y$, there is $C_1$ with
\begin{equation}
|\partial_{y_i}\xi_j|\le C_1\min(|\xi_j|,|\xi_j-1|),\qquad
|\partial_{y_i}\eta_j|\le C_1|\eta_j|
\end{equation}
when $y_i\ge\eps$. Since $\min(|\xi_j|,|\xi_j-1|)\le\varrho(z_j)$ and
$|\eta_j|\le\varrho(z_j)$, this gives
$|\partial_{y_i}z_j|\le2C_1\varrho(z_j)$. As $f$ is holomorphic, the chain
rule and the Cauchy--Schwarz inequality give
\begin{equation}
|\partial_{y_i}(f\circ\phi)|=\Bigl|\sum_j\partial_jf(z)\,\partial_{y_i}z_j
\Bigr|\le2C_1\sum_j\varrho(z_j)\,|\partial_jf(z)|\le2C_1\sqrt{n}\,D(z).
\end{equation}
Finally the derivative of $\beta$ has norm at most $1$.
\end{proof}

\begin{lemma}
\label{lem:kd-line}
Fix a chart $\phi_k$, and let $p\in[0,1]^N$ with $\hat E_k(p)=0$. Let $l$
be an index with $p_l>0$, and let $p'$ be the point obtained from $p$ by
replacing its $l$th coordinate by $1$. Then $\hat E_k(p')=0$ and
$\hat\beta_k(p')=\hat\beta_k(p)$.
\end{lemma}

\begin{proof}
If $p_l=1$ then $p'=p$ and there is nothing to prove, so let $0<p_l<1$.
For a point $q\in[0,1]^N$ and $\sigma\in[p_l,1]$ let $q^\sigma$ be the
point obtained from $q$ by replacing its $l$th coordinate by $\sigma$. By
\eqref{eq:Ehat}, $\hat E_k(p)=0$ means that $p_i=0$ for some $i$ with
$d_i>0$. Then $i\ne l$, so the $i$th coordinate of $p^\sigma$ is zero, and
$\hat E_k(p^\sigma)=0$ for all $\sigma\in[p_l,1]$. In particular $\hat
E_k(p')=0$.

Let $q\in(0,1)^N$ and $p_l<\sigma_1<1$. The points $q^\sigma$ with
$p_l\le\sigma\le\sigma_1$ lie in the open cube, and their $l$th coordinate
is at least $p_l$. Take $\eps=p_l$ in \autoref{lem:kd-chart}. Since
$D=E/(1-E)$, integrating \eqref{eq:kd-chart} along the segment gives
\begin{equation}
\bigl|\hat\beta_k(q^{\sigma_1})-\hat\beta_k(q^{p_l})\bigr|
\le C\int_{p_l}^{\sigma_1}\frac{\hat E_k(q^\sigma)}{1-\hat
E_k(q^\sigma)}\,\dd\sigma .
\label{eq:kd-int}
\end{equation}
Now let $q\to p$ in the open cube. By the uniform continuity of $\hat E_k$
on the closed cube, $\hat E_k(q^\sigma)\to\hat E_k(p^\sigma)=0$ uniformly
in $\sigma\in[p_l,1]$; in particular $1-\hat E_k(q^\sigma)\ge1/2$ for $q$
close to $p$, and the right-hand side of \eqref{eq:kd-int} tends to $0$.
The left-hand side tends to $|\hat\beta_k(p^{\sigma_1})-\hat\beta_k(p)|$
by continuity. So $\hat\beta_k(p^{\sigma_1})=\hat\beta_k(p)$ for all
$\sigma_1\in(p_l,1)$, and letting $\sigma_1\to1$ gives
$\hat\beta_k(p')=\hat\beta_k(p)$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:kd}]
Let $c\in\KD(f)$, with a sequence $z^{(\ell)}$ as in \autoref{def:kd}.
Since $D$ and $f$ are continuous and the union of the open sets
$\phi_k((0,1)^N)$ is dense, the points $z^{(\ell)}$ may be moved slightly
so that they lie in this union, the $\ell$th point by so little that
$D$ and $f$ change by less than $1/\ell$ at it; then still
$D(z^{(\ell)})\to0$ and $f(z^{(\ell)})\to c$. Passing to a subsequence, they all lie in
the image of one chart $\phi_k$, and the points
$y^{(\ell)}=\phi_k^{-1}(z^{(\ell)})$ converge to a point $p\in[0,1]^N$. By
continuity, $\hat E_k(p)=0$ and $\hat\beta_k(p)=\beta(c)$.

Apply \autoref{lem:kd-line} successively to all the indices $l$ with
$0<p_l<1$. Each application replaces one such coordinate by $1$ and
leaves the others unchanged; by the lemma the new point again satisfies
$\hat E_k=0$, so that the lemma applies to it, and $\hat\beta_k$ has the
same value at it. The coordinates equal to $0$ or $1$ are never changed.
This gives a vertex $p^*\in\{0,1\}^N$ of the cube with
$\hat\beta_k(p^*)=\hat\beta_k(p)=\beta(c)$. Hence
\begin{equation}
\beta(\KD(f))\subseteq\bigcup_{k}\hat\beta_k\bigl(\{0,1\}^N\bigr),
\end{equation}
which is a finite set, and $\beta$ is injective.
\end{proof}

The proof shows also that every element of $\KD(f)$ is an algebraic
number. The graph of $\hat\beta_k$ is the closure of the graph of
$\beta\circ f\circ\phi_k$, so $\hat\beta_k$ is semialgebraic (over
$\Ralg$); its values at the vertices of the cube are therefore
algebraic, and so are their images under the semialgebraic map
$\beta^{-1}$. This is not used below.

\section{The push}
\label{sec:push}

In this section the cube is deformed, by a map which preserves the flats,
so that its image under $f$ avoids a cone, except near the origin. The
natural tool would be the flow of a vector field; but flows of
semialgebraic vector fields need not be semialgebraic, so I use a finite
Euler scheme instead.
The push only brings the values of $f$ in the cone inside a disc of a
given radius $\delta$; the construction gives no more than this, because
the lower bound for the weighted gradient is available only away from
the vertex of the cone. The vertex $0$ itself may well belong to
$\KD(f)$, for instance if $f$ vanishes at a vertex of the cube or has
the critical value $0$. The uniform escape property
\eqref{eq:intro-escape} asks for more, and the missing part is supplied by
the contraction of \autoref{sec:contract}, which works only for small
$\delta$; this is why the push is needed for every $\delta>0$.

\begin{proposition}[the push]
\label{prop:push}
Let $\alpha_1<\gamma_1<\gamma_2<\alpha_2$ with $\alpha_2-\alpha_1<\pi$ and
$\gamma_1,\gamma_2\in\pi\Q$, and suppose that the closed angular sector
$\{r\e^{\ii\theta}:r>0,\ \alpha_1\le\theta\le\alpha_2\}$ of
$\C\setminus\{0\}$ is disjoint from $\KD(f)$; the point $0$ is not in
this sector, and it may belong to $\KD(f)$. Then for every $\delta>0$
there is a continuous semialgebraic
map $\Psi\colon[0,1]^n\to\C^n$ which preserves the flats and such that,
for all $x\in[0,1]^n$,
\begin{equation}
f(\Psi(x))\in\cone(\gamma_1,\gamma_2)\quad\Longrightarrow\quad
|f(\Psi(x))|<\delta .
\label{eq:push}
\end{equation}
\end{proposition}

\begin{proof}
Decreasing $\delta$, I may assume that $\delta$ is rational and
$0<\delta<1$. Let $R_1\ge1$ be a rational number with
$R_1\ge R_0=\sup_{[0,1]^n}|f|$.

\emph{The cut-off.} Let $\Gamma=\{\e^{\ii\theta}:\gamma_1\le\theta\le
\gamma_2\}$, a semialgebraic arc of the unit circle. Choose a rational
$\eps_1>0$ so small that every point $u$ of the unit circle with
$\dist(u,\Gamma)\le2\eps_1$ has the form $\e^{\ii\theta}$ with
$\alpha_1\le\theta\le\alpha_2$. Let $\chi_{\mathrm{rad}}\colon[0,\infty)\to
[0,1]$ be continuous and piecewise linear with rational nodes, equal to
$1$ on $[\delta/2,R_1+1]$ and to $0$ outside $(\delta/4,R_1+2)$, and let
\begin{equation}
\chi(s)=\chi_{\mathrm{rad}}(|s|)\cdot\min\Bigl(1,\max\Bigl(0,\,2-
\frac{\dist(s/|s|,\Gamma)}{\eps_1}\Bigr)\Bigr)\quad(s\ne0),\qquad\chi(0)=0 .
\end{equation}
Then $\chi\colon\C\to[0,1]$ is continuous and semialgebraic. Its support
lies in the compact set $A_0$ of all $s$ with $\delta/4\le|s|\le R_1+2$ and
$\dist(s/|s|,\Gamma)\le2\eps_1$, and $\chi(s)=1$ whenever
$\delta/2\le|s|\le R_1+1$ and $\dist(s/|s|,\Gamma)\le\eps_1$. The set $A_0$
lies in the closed sector of the statement, so it is disjoint from
$\KD(f)$. By \autoref{cor:kd-lower} there is a rational $c>0$ with
$D\ge c$ on $f^{-1}(A_0)$.

\emph{The vector field.} For $z\in\C^n$ and $1\le j\le n$ let
\begin{equation}
v_j(z)=-\chi(f(z))\,f(z)\,\frac{\varrho(z_j)^2\,\overline{\partial_jf(z)}}
{\max(D(z)^2,c^2)} .
\label{eq:field}
\end{equation}
The map $v=(v_1,\dots,v_n)\colon\C^n\to\C^n$ is continuous and
semialgebraic, and it has the following properties.
\begin{itemize}
\item[(a)] $v_j(z)=0$ if $z_j\in\{0,1\}$, because $\varrho(0)=\varrho(1)=0$.
\item[(b)] $\sum_j\partial_jf(z)\,v_j(z)=-\chi(f(z))\,f(z)$. Indeed the
left-hand side is $-\chi(f)\,f\,D^2/\max(D^2,c^2)$, and $D(z)\ge c$
whenever $\chi(f(z))\ne0$.
\item[(c)] $|v(z)|\le L|z|$ with $L=(R_1+2)/c$. Indeed $|f|\le R_1+2$ where
$\chi(f)\ne0$, and $\varrho(z_j)|\partial_jf|\le D$ and
$D/\max(D^2,c^2)\le1/c$, so $|v_j(z)|\le L\,\varrho(z_j)\le L|z_j|$.
\end{itemize}

\emph{The Euler scheme.} Fix an integer $m_0\ge1$ with
$R_1\e^{-m_0}<\delta/4$. For an integer $\nu\ge2$ let
$\mathcal{E}(z)=z+\nu^{-1}v(z)$, and let $\Psi$ be the restriction to
$[0,1]^n$ of the $k_*$-fold iterate of $\mathcal{E}$, where
$k_*=m_0\nu$. This map is continuous and semialgebraic, and it
preserves the flats by (a). I show that \eqref{eq:push} holds when $\nu$
is large enough.

Fix $x\in[0,1]^n$, and let $z^{(0)}=x$ and
$z^{(k+1)}=\mathcal{E}(z^{(k)})$ for $0\le k<k_*$, and
$s_k=f(z^{(k)})$ for $0\le k\le k_*$. By (c),
$|z^{(k)}|\le(1+L/\nu)^k\sqrt n\le\rho$ with $\rho=\e^{Lm_0}\sqrt n$, which does
not depend on $\nu$. Since $f$ is a polynomial there is a constant $C_2$
with $|f(z+\zeta)-f(z)-\sum_j\partial_jf(z)\zeta_j|\le C_2|\zeta|^2$ for
$|z|\le\rho$ and $|\zeta|\le L\rho$. With (b) this gives, for $0\le k<k_*$,
\begin{equation}
s_{k+1}=\bigl(1-\nu^{-1}\chi(s_k)\bigr)s_k+e_k,\qquad
|e_k|\le\eta:=C_2L^2\rho^2\nu^{-2} .
\label{eq:planar}
\end{equation}
Here $k_*\eta=m_0C_2L^2\rho^2/\nu$, which tends to $0$ as $\nu\to\infty$. I
take $\nu$ so large that
\begin{equation}
k_*\eta\le\min(\delta/4,\,1,\,\eps_1\delta/6).
\end{equation}

\emph{The planar argument.} Write $s_*=s_{k_*}=f(\Psi(x))$, and suppose
that $s_*\in\cone(\gamma_1,\gamma_2)$ and $|s_*|\ge\delta$. Since
$0\le1-\nu^{-1}\chi\le1$, \eqref{eq:planar} gives
$|s_{k+1}|\le|s_k|+\eta$. Hence, for all $k\le k_*$,
\begin{equation}
|s_k|\ge|s_*|-k_*\eta\ge\tfrac34\delta\qquad\text{and}\qquad
|s_k|\le|s_0|+k_*\eta\le R_1+1 .
\label{eq:planar-mod}
\end{equation}
Let $\hat s_k=s_k/|s_k|$. The point $s_k'=(1-\nu^{-1}\chi(s_k))s_k$ has
the same direction as $s_k$ and $|s_k'|\ge|s_k|/2\ge3\delta/8$, because
$\nu\ge2$. For non-zero $p,q\in\C$ one has
$|p/|p|-q/|q||\le2|p-q|/|p|$, because
$p/|p|-q/|q|=(p-q)/|p|+q\,(|q|-|p|)/(|p|\,|q|)$. So
$|\hat s_{k+1}-\hat s_k|\le2\eta/|s_k'|\le6\eta/\delta$, and
\begin{equation}
|\hat s_k-\hat s_{k_*}|\le6k_*\eta/\delta\le\eps_1\qquad(0\le k\le k_*).
\end{equation}
Since $\hat s_{k_*}\in\Gamma$, this and \eqref{eq:planar-mod} give
$\chi(s_k)=1$ for every $k$. Then \eqref{eq:planar} gives
$|s_{k+1}|\le(1-\nu^{-1})|s_k|+\eta$, and so
\begin{equation}
|s_*|\le(1-\nu^{-1})^{k_*}|s_0|+k_*\eta\le\e^{-m_0}R_1+k_*\eta
<\delta/4+\delta/4 ,
\end{equation}
which contradicts $|s_*|\ge\delta$. This proves \eqref{eq:push}.
\end{proof}

The argument uses no Lipschitz bound for the cut-off $\chi$. A point whose
image ends in the cone far from the origin must have had its image in the
region $\chi=1$ at all earlier times, and there the scheme contracts
$|f|$ at the rate $\e^{-t}$, up to the accumulated discretisation error
$k_*\eta$.

\section{The contraction}
\label{sec:contract}

After the push, the points of the image of the cube whose values under
$f$ lie in the cone have $|f|<\delta$. The set where $|f|<\delta$ is
now retracted towards the zero set of $f$, uniformly. In the construction
of \autoref{sec:thimble} the contraction is chosen first, and it
determines the radius $\delta$; the push is then chosen for this
$\delta$, and nothing is known in advance about where it sends the cube.
So the retraction has to be defined, with uniform estimates, on all of
$\C^n$. This is achieved by a compactification.

\begin{proposition}[the contraction]
\label{prop:contract}
Let $\gamma_1<\gamma_2<\gamma_1+\pi$ be in $\pi\Q$ and let
$V=\cone(\gamma_1,\gamma_2)$. There are $\delta>0$ and a continuous
semialgebraic map $\Xi\colon[0,1)\times\C^n\to\C^n$ such that, for all
$\sigma\in[0,1)$ and $z\in\C^n$:
\begin{itemize}
\item[(C1)] $\Xi(0,z)=z$;
\item[(C2)] $\Xi(\sigma,\cdot)$ preserves the flats;
\item[(C3)] if $f(\Xi(\sigma,z))\in V$ then $f(z)\in V$;
\item[(C4)] $|f(\Xi(\sigma,z))|\le\max(|f(z)|,1)$;
\item[(C5)] $\sup\{|f(\Xi(\sigma,z))|:z\in\C^n,\ |f(z)|<\delta\}\to0$ as
$\sigma\to1$.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{Compactification.} Let $\beta_n(z)=z/\sqrt{1+|z|^2}$, a
semialgebraic homeomorphism of $\C^n$ onto its open unit ball, and let
$\beta=\beta_1$. Let
\begin{equation}
\iota\colon\C^n\to\C^n\times\C,\qquad\iota(z)=\bigl(\beta_n(z),\,
\beta(f(z))\bigr),
\end{equation}
and let $\mathcal{G}$ be the closure of $\iota(\C^n)$, a compact
semialgebraic set. Let $\mathrm{pr}\colon\mathcal{G}\to\C$ be the last
coordinate, so that $\mathrm{pr}\circ\iota=\beta\circ f$ and
$|\mathrm{pr}|\le1$, and let $Z=\mathrm{pr}^{-1}(0)$, a closed subset of
$\mathcal{G}$. The set $\mathcal{G}^\circ=\iota(\C^n)$ is the graph of a
continuous function on the open unit ball, so it is closed in the
product of the open ball with $\C$; hence $\mathcal{G}^\circ$ is the set of
points of $\mathcal{G}$ whose first component has norm less than $1$, and
$\iota$ is a homeomorphism of $\C^n$ onto $\mathcal{G}^\circ$.

\emph{Triangulation.} Apply \autoref{thm:triang} to $\mathcal{G}$ and to
the semialgebraic subsets
\begin{equation}
Z,\qquad\mathcal{G}^\circ,\qquad\iota(\{z_j=0\}),\qquad\iota(\{z_j=1\})
\quad(1\le j\le n),\qquad\mathrm{pr}^{-1}(V).
\label{eq:family}
\end{equation}
This gives a complex $\mathcal{T}$ and a semialgebraic homeomorphism
$\varkappa\colon|\mathcal{T}|\to\mathcal{G}$. The retraction is
constructed in $|\mathcal{T}|$, where convex combinations and distances
are those of the ambient space $\R^M$, and I write
$\tilde Z=\varkappa^{-1}(Z)$ and
$\widetilde{\mathrm{pr}}=\mathrm{pr}\circ\varkappa$. Since $\tilde Z$ is
closed and is a union of open simplices, it is the realisation of a
subcomplex $\mathcal{T}_Z$ of $\mathcal{T}$. Replacing $\mathcal{T}$ by
its first barycentric subdivision, I may assume that $\mathcal{T}_Z$ is
\emph{full}:
a simplex of $\mathcal{T}$ whose vertices all lie in $\tilde Z$ is a
simplex of $\mathcal{T}_Z$. The subdivision does not affect the
conclusion of \autoref{thm:triang}: every open simplex of $\mathcal{T}$
is a union of open simplices of the subdivision, and the new vertices,
the barycentres of the simplices of $\mathcal{T}$, are again in
$\Ralg^M$. And it makes the subcomplex full. Indeed a simplex of the
subdivision is spanned by the barycentres of a chain
$\varsigma_0\subset\dots\subset\varsigma_k$ of simplices of
$\mathcal{T}$, and it is contained in $\varsigma_k$. If the barycentre
of $\varsigma_k$ lies in $\tilde Z$, then the open simplex of
$\varsigma_k$ lies in $\tilde Z$, and so does $\varsigma_k$, because
$\tilde Z$ is closed.

\emph{The retraction.} For $p\in|\mathcal{T}|$ with barycentric
coordinates $\lambda_v(p)$, let $\lambda_Z(p)=\sum_{v\in\tilde Z}
\lambda_v(p)$, and let $U=\{p:\lambda_Z(p)>0\}$, an open semialgebraic
neighbourhood of $\tilde Z$ in $|\mathcal{T}|$. For $p\in U$ let
\begin{equation}
r(p)=\frac{1}{\lambda_Z(p)}\sum_{v\in\tilde Z}\lambda_v(p)\,v,\qquad
H(\sigma,p)=(1-\sigma)\,p+\sigma\,r(p)\quad(0\le\sigma\le1).
\end{equation}
The vertices $v\in\tilde Z$ with $\lambda_v(p)>0$ span a face of the
simplex that contains $p$, and this face lies in $\tilde Z$ because
$\mathcal{T}_Z$ is full; so $r(p)\in\tilde Z$. The map
$H\colon[0,1]\times U\to|\mathcal{T}|$ is continuous and semialgebraic,
with $H(0,p)=p$ and $H(1,p)=r(p)$, and $H(\sigma,p)=p$ for
$p\in\tilde Z$. The barycentric coordinates of $H(\sigma,p)$ are
$(1-\sigma)\lambda_v(p)$ for $v\notin\tilde Z$ and
$(1-\sigma+\sigma/\lambda_Z(p))\lambda_v(p)$ for $v\in\tilde Z$.
Therefore:
\begin{itemize}
\item[(H1)] for $\sigma<1$, the point $H(\sigma,p)$ lies in the same open
simplex as $p$; hence it lies in $U$, and $\varkappa(H(\sigma,p))$ lies in
a given set of the family \eqref{eq:family} if and only if $\varkappa(p)$
does;
\item[(H2)] $|H(\sigma,p)-r(p)|\le(1-\sigma)\operatorname{diam}
|\mathcal{T}|$.
\end{itemize}

\emph{Localisation.} Let $W$ be the set of $p\in U$ with
$|\widetilde{\mathrm{pr}}(H(\sigma,p))|<1/2$ for all $\sigma\in[0,1]$.
Since $[0,1]$ is compact, $W$ is open in $|\mathcal{T}|$, by the tube
lemma, and it contains $\tilde Z$, because $H(\sigma,p)=p$ for
$p\in\tilde Z$. So $|\widetilde{\mathrm{pr}}|$ has a positive lower bound
$\mu$ on the compact set $|\mathcal{T}|\setminus W$ (put $\mu=1$ if this
set is empty). Choose a rational $\delta_1$ with $0<2\delta_1<\mu$, and
let
\begin{equation}
b(z)=\min\Bigl(1,\max\Bigl(0,\,2-\frac{|\beta(f(z))|}{\delta_1}\Bigr)
\Bigr),
\end{equation}
a continuous semialgebraic function on $\C^n$ which is $1$ where
$|\beta\circ f|\le\delta_1$ and $0$ where $|\beta\circ f|\ge2\delta_1$.
Let $\tilde\iota=\varkappa^{-1}\circ\iota\colon\C^n\to|\mathcal{T}|$, so
that $\widetilde{\mathrm{pr}}\circ\tilde\iota=\beta\circ f$, and define,
for $0\le\sigma<1$,
\begin{equation}
\Xi(\sigma,z)=
\begin{cases}
\tilde\iota^{-1}\bigl(H(\sigma\,b(z),\tilde\iota(z))\bigr)&\text{if }
|\beta(f(z))|\le2\delta_1,\\
z&\text{if }|\beta(f(z))|\ge2\delta_1 .
\end{cases}
\end{equation}
In the first case $|\widetilde{\mathrm{pr}}(\tilde\iota(z))|<\mu$, so
$\tilde\iota(z)\in W\subseteq U$; and
$\varkappa(H(\sigma b(z),\tilde\iota(z)))\in\mathcal{G}^\circ$ by (H1),
since $\sigma b(z)<1$ and $\iota(z)\in\mathcal{G}^\circ$; so
$\tilde\iota^{-1}$ may be applied. The two cases agree where both apply,
because $b(z)=0$ there. Both cases are defined on closed semialgebraic
sets, with rational $\delta_1$. So $\Xi$ is well defined, continuous and
semialgebraic.

\emph{Verification.} (C1) is clear. (C2) and (C3) follow from (H1),
applied to the sets $\iota(\{z_j=0\})$, $\iota(\{z_j=1\})$ and
$\mathrm{pr}^{-1}(V)$; note that $\beta$ preserves directions, so
$\mathrm{pr}(\iota(z))\in V$ if and only if $f(z)\in V$. For (C4), in the
first case of the definition $|\beta(f(\Xi(\sigma,z)))|<1/2$ by the
definition of $W$, and so $|f(\Xi(\sigma,z))|<1/\sqrt3<1$; in the second
case $\Xi(\sigma,z)=z$. For (C5) take
$\delta=\delta_1$; the set of $z$ with $|f(z)|<\delta_1$ is not empty,
since a non-constant polynomial has a zero. If $|f(z)|<\delta_1$ then
$|\beta(f(z))|\le|f(z)|<\delta_1$, so $b(z)=1$ and
$\Xi(\sigma,z)=\tilde\iota^{-1}(H(\sigma,\tilde\iota(z)))$. Let $\omega$
be the modulus of continuity of $\widetilde{\mathrm{pr}}$ on the compact
set $|\mathcal{T}|$. Since $\widetilde{\mathrm{pr}}(r(p))=0$, (H2) gives
$|\widetilde{\mathrm{pr}}(H(\sigma,p))|\le\omega((1-\sigma)
\operatorname{diam}|\mathcal{T}|)$ for all $p\in U$, and this tends to $0$
as $\sigma\to1$. Finally $|f|=|\beta(f)|/\sqrt{1-|\beta(f)|^2}\le
2|\beta(f)|$ at the point $\Xi(\sigma,z)$, where $|\beta(f)|<1/2$.
\end{proof}

At $\sigma=1$ the retraction $H$ may reach points of $\mathcal{G}$
outside $\mathcal{G}^\circ$, that is, points at infinity; this is why
$\Xi$ is defined only for $\sigma<1$, and why \eqref{eq:intro-escape} is a
statement about the escape of the values of $f$ and not about the
convergence of the deformation in $\C^n$.

\section{Stokes' theorem for continuous semialgebraic maps}
\label{sec:stokes}

The maps constructed in the last two sections are continuous and
semialgebraic, but they are not Lipschitz in general, and their
derivatives may be unbounded. This section proves Stokes' theorem for
such maps of a cube. Results of this kind are known in the theory of
analytic and semialgebraic chains, regarded as currents
\citep{Hardt1972,KontsevichSoibelman2000}. In particular
\citet[Theorem 3.5]{HardtLambrechtsTurchinVolic2011} prove that
$\partial(f_*[\![M]\!])=f_*[\![\partial M]\!]$ for a semialgebraic map
$f$ of a compact oriented semialgebraic manifold $M$, where $f_*$ is the
push-forward of semialgebraic chains, regarded as currents. In the
construction which precedes their Definition~3.1, the current
$f_*[\![M]\!]$ is defined on a smooth form as the sum of the integrals of
its pull-back over the strata of a suitable stratification of $M$ on
which $f$ has maximal rank; this is, in substance, the integral of the
pull-back density defined below. So \autoref{thm:stokes} is largely
contained in their theorem, applied to the cube. I nevertheless give a
self-contained proof in the form needed here,
based on \autoref{thm:rect}. The idea is the following. On each chart of
a rectilinearisation the map is smooth up to the boundary, and the
classical form of Stokes' theorem applies; but the charts do not fit together
along their boundaries in any controlled way, so one cannot simply add
the results. What the charts do give is an estimate: the two sides of
Stokes' formula for a form $a\,\dd w_c$ are each bounded by a constant
times $\sup|a|$, although the left-hand side involves the derivatives of
$a$ (\autoref{lem:tame}(ii)). With this estimate, Stokes' formula for
general forms follows from the cases in which it is evident, by
approximation and an induction.

\subsection{Statement}

In this section $N\ge1$ is the dimension of the target space. Let
$d\ge0$ and let $\Upsilon\colon[0,1]^d\to\R^N$ be continuous. For a
multi-index $c=(c_1,\dots,c_d)\in\{1,\dots,N\}^d$ let
\begin{equation}
J_c(\Upsilon)(u)=\det\Bigl(\frac{\partial\Upsilon_{c_i}}{\partial u_j}(u)
\Bigr)_{i,j=1}^{d}
\end{equation}
at the interior points $u$ of the cube where $\Upsilon$ is differentiable, and
$J_c(\Upsilon)(u)=0$ at all other points. Let $w_1,\dots,w_N$ be the
coordinates of $\R^N$ and $\dd w_c=\dd w_{c_1}\wedge\dots\wedge\dd
w_{c_d}$. For a $d$-form $\omega=\sum_ca_c\,\dd w_c$ on $\R^N$ with
continuous complex coefficients, the \emph{pull-back density} is the
function
\begin{equation}
\Upsilon^*\omega=\sum_c(a_c\circ\Upsilon)\,J_c(\Upsilon)
\end{equation}
on the cube, and $\int_{[0,1]^d}\Upsilon^*\omega$ denotes its Lebesgue
integral, when it exists. The sum is over all multi-indices, and it
depends only on $\omega$ and not on the coefficients $a_c$ chosen to
represent it, because $J_c(\Upsilon)$, like $\dd w_c$, changes sign when
two entries of $c$ are exchanged and vanishes when two entries are
equal. At a point where $\Upsilon$ is differentiable,
$\Upsilon^*\omega$ is the coefficient of $\dd u_1\wedge\dots\wedge\dd u_d$ in
the usual pull-back of $\omega$ by the derivative of $\Upsilon$; so the
pull-back density respects the exterior algebra at such points. For
$1\le i\le d$ and $e\in\{0,1\}$ let
$\iota_{i,e}\colon[0,1]^{d-1}\to[0,1]^d$ be the facet map which inserts
$e$ as the $i$th coordinate. For a $(d-1)$-form $\eta$ put
\begin{equation}
\int_{\partial}\Upsilon^*\eta=\sum_{i=1}^d(-1)^{i-1}\Bigl(\int_{[0,1]^{d-1}}
(\Upsilon\circ\iota_{i,1})^*\eta-\int_{[0,1]^{d-1}}(\Upsilon\circ\iota_{i,0})^*\eta
\Bigr).
\label{eq:bdry}
\end{equation}
Note that the facet terms are pull-back densities of the maps
$\Upsilon\circ\iota_{i,e}$ of the $(d-1)$-cube; they do not involve the
derivative of $\Upsilon$ in the direction normal to the facet. For $d=0$
the cube is a point, the only multi-index is the empty one, with
$J_\emptyset(\Upsilon)=1$, a $0$-form is a function $a$, and its pull-back
density is the number $a(\Upsilon)$. So for $d=1$ the boundary term
\eqref{eq:bdry} of a function $a$ reads $a(\Upsilon(1))-a(\Upsilon(0))$.

\begin{theorem}
\label{thm:stokes}
Let $d\ge1$, let $\Upsilon\colon[0,1]^d\to\R^N$ be continuous and
semialgebraic, and let
$\eta$ be a smooth $(d-1)$-form on $\R^N$ with complex coefficients. Then
$\Upsilon$ is differentiable almost everywhere, the functions $J_c(\Upsilon)$
and $J_{c'}(\Upsilon\circ\iota_{i,e})$ are integrable for all $c$, $c'$,
$i$ and $e$, and
\begin{equation}
\int_{[0,1]^d}\Upsilon^*(\dd\eta)=\int_{\partial}\Upsilon^*\eta .
\label{eq:stokes}
\end{equation}
\end{theorem}

\subsection{Tame maps}

\begin{definition}
\label{def:tame}
A continuous map $\Upsilon\colon[0,1]^d\to\R^N$ is \emph{tame} if there are
finitely many maps $\tau_k\colon(0,1)^d\to(0,1)^d$, each continuously
differentiable and injective with a Jacobian determinant without zeros,
with pairwise disjoint images whose union has full measure in the cube,
and maps $\psi_k$ of class $C^2$ on a neighbourhood of $[0,1]^d$, such
that $\Upsilon\circ\tau_k=\psi_k$ on $(0,1)^d$.
\end{definition}

\begin{lemma}
\label{lem:sa-tame}
A continuous semialgebraic map $\Upsilon\colon[0,1]^d\to\R^N$ is tame, and so
are its compositions with the facet maps $\iota_{i,e}$.
\end{lemma}

\begin{proof}
Apply \autoref{thm:rect} to the components of $\Upsilon$ on the open cube.
For each chart $\tau_k$ the components of $\Upsilon\circ\tau_k$ are bounded
monomial functions, so they extend to real-analytic functions on a
neighbourhood of the closed cube. The images of the charts have full
measure by \autoref{lem:rect-cov}. The maps $\Upsilon\circ\iota_{i,e}$ are
again continuous and semialgebraic. For $d=0$ every map of the point is
tame, with the identity as the only chart.
\end{proof}

\begin{lemma}
\label{lem:tame}
Let $\Upsilon$ be tame, with $\tau_k$ and $\psi_k$ as in \autoref{def:tame}.
\begin{itemize}
\item[(i)] $\Upsilon$ is differentiable at every point of the images of the
$\tau_k$, hence almost everywhere. There are signs $s_k\in\{1,-1\}$ such
that for every $c$ and every continuous function $a$ on $\R^N$, the
function $(a\circ\Upsilon)J_c(\Upsilon)$ is measurable and integrable, and
\begin{equation}
\int_{[0,1]^d}(a\circ\Upsilon)\,J_c(\Upsilon)\,\dd u=\sum_ks_k\int_{[0,1]^d}
(a\circ\psi_k)\,J_c(\psi_k)\,\dd y .
\label{eq:tame-transfer}
\end{equation}
In particular $\bigl|\int(a\circ\Upsilon)J_c(\Upsilon)\bigr|\le
M\sup_{\Upsilon([0,1]^d)}|a|$ with $M=\sum_k\int|J_c(\psi_k)|$.
\item[(ii)] Let $d\ge1$, and suppose that the maps
$\Upsilon\circ\iota_{i,e}$ are also
tame. Then for every multi-index $c$ of length $d-1$ there is a constant
$M$ such that for every continuously differentiable function $a$ on
$\R^N$,
\begin{equation}
\Bigl|\int_{[0,1]^d}\Upsilon^*\dd(a\,\dd w_c)\Bigr|+
\Bigl|\int_{\partial}\Upsilon^*(a\,\dd w_c)\Bigr|\le
M\sup_{\Upsilon([0,1]^d)}|a| .
\label{eq:order0}
\end{equation}
\end{itemize}
\end{lemma}

The point of (ii) is that the left-hand side involves the derivatives of
$a$, but the bound does not.

\begin{proof}
(i) By the inverse function theorem $\tau_k$ is a $C^1$ diffeomorphism
onto an open set, on which $\Upsilon=\psi_k\circ\tau_k^{-1}$ is differentiable.
By the chain rule $J_c(\psi_k)(y)=J_c(\Upsilon)(\tau_k(y))\,\det\tau_k'(y)$.
So $J_c(\Upsilon)$ is continuous on the union of the images of the
$\tau_k$, an open set of full measure, and $(a\circ\Upsilon)J_c(\Upsilon)$
is measurable.
The sign $s_k$ of $\det\tau_k'$ is constant because the open cube is
connected. The change of variables formula on each chart gives
\eqref{eq:tame-transfer}, and the same computation with absolute values
gives the integrability, since $J_c(\psi_k)$ is bounded.

(ii) By (i), $\int\Upsilon^*\dd(a\,\dd w_c)=\sum_ks_k\int\psi_k^*\dd(a\,\dd
w_c)$. Each $\psi_k$ is of class $C^2$ on the closed cube and $a$ is of
class $C^1$, so the pull-back
$(a\circ\psi_k)\,\dd\psi_{k,c_1}\wedge\dots\wedge\dd\psi_{k,c_{d-1}}$ is
a form of class $C^1$ whose exterior derivative is the pull-back of
$\dd(a\,\dd w_c)$; this is why class $C^2$ is required in
\autoref{def:tame}. So
Stokes' theorem in its classical form on the cube gives $\int\psi_k^*\dd(a\,\dd
w_c)=\int_{\partial}\psi_k^*(a\,\dd w_c)$, which is bounded by
$\sup_{\psi_k([0,1]^d)}|a|$ times the sum over the facets of
$\int|J_c(\psi_k\circ\iota_{i,e})|$ (for $d=1$ this sum is $2$). Moreover
$\psi_k([0,1]^d)\subseteq\Upsilon([0,1]^d)$, by continuity. The boundary term
of $\Upsilon$ is bounded by (i), applied to the tame maps
$\Upsilon\circ\iota_{i,e}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\autoref{thm:stokes}}{Stokes' theorem}}

\begin{proof}
The first two assertions of the theorem follow from \autoref{lem:sa-tame}
and \autoref{lem:tame}(i). For a continuous semialgebraic map $\Upsilon$ of
the $d$-cube and a smooth $(d-1)$-form $\eta$, define the \emph{Stokes
defect}
\begin{equation}
\Delta(\Upsilon,\eta)=\int_{[0,1]^d}\Upsilon^*(\dd\eta)-\int_{\partial}\Upsilon^*\eta ,
\end{equation}
which is linear in $\eta$. I prove that $\Delta(\Upsilon,\eta)=0$ by induction on
$d$. So let $d\ge1$, and assume the theorem for cubes of dimension $d-1$
if $d\ge2$. By \autoref{lem:sa-tame}, the estimate of
\autoref{lem:tame}(ii) is available for every continuous semialgebraic
map of a cube.

\emph{Step 1: reduction to graphs.} Let $\Gamma\colon[0,1]^d\to\R^{d+N}$,
$\Gamma(u)=(u,\Upsilon(u))$, be the graph map of $\Upsilon$. It is continuous and
semialgebraic, and $\Upsilon=\mathrm{proj}\circ\Gamma$ for the linear projection
$\mathrm{proj}\colon\R^{d+N}\to\R^N$. The maps $\Gamma$ and $\Upsilon$ are
differentiable at the same points, and likewise on the facets, so
pull-back densities are compatible with $\mathrm{proj}$, on the cube and on its
facets, and $\Delta(\Upsilon,\eta)=\Delta(\Gamma,\mathrm{proj}^*\eta)$.
It is therefore enough to prove that $\Delta(\Gamma,\eta)=0$ for every smooth
$(d-1)$-form $\eta$ on $\R^{d+N}$. Write the coordinates of $\R^{d+N}$ as
$(x_1,\dots,x_d,y_1,\dots,y_N)$, and call the $x_i$ \emph{horizontal} and
the $y_l$ \emph{vertical}. The gain is that $x_i\circ\Gamma=u_i$.

\emph{Step 2: exact forms.} Let $d\ge2$ and let $\mu$ be a smooth
$(d-2)$-form. Then $\Delta(\Gamma,\dd\mu)=0$. Indeed $\dd\dd\mu=0$, so
\begin{equation}
\Delta(\Gamma,\dd\mu)=-\int_{\partial}\Gamma^*\dd\mu
=-\sum_{i=1}^d(-1)^{i-1}\sum_{e\in\{0,1\}}(-1)^{1-e}
\int_{\partial}(\Gamma\circ\iota_{i,e})^*\mu ,
\end{equation}
where the second equality is the induction hypothesis, applied to the
continuous semialgebraic maps $\Gamma\circ\iota_{i,e}$ of the
$(d-1)$-cube. The right-hand side is a signed sum of integrals of
$\mu$ over the faces of codimension two of the cube: the composition
$\iota_{i,e}\circ\iota_{j,e'}$, with $1\le i\le d$ and $1\le j\le
d-1$, occurs with the sign
$(-1)^{i-1}(-1)^{1-e}(-1)^{j-1}(-1)^{1-e'}$, apart from the minus
sign in front of the whole sum, which is common to all the terms. Each face occurs twice,
since $\iota_{i,e}\circ\iota_{j,e'}=\iota_{j+1,e'}\circ
\iota_{i,e}$ for $i\le j$, and $(i,j)\mapsto(j+1,i)$ is a bijection
from the pairs with $i\le j$ to the pairs with first entry greater than
the second. The second occurrence has the sign
$(-1)^{j}(-1)^{1-e'}(-1)^{i-1}(-1)^{1-e}$, which is the opposite. So
the sum is zero.

\emph{Step 3: horizontal forms.} Let $\eta=a\,\dd x_c$, where all the
entries of $c$ are horizontal. I claim that $\Delta(\Gamma,\eta)=0$. Let
$\eps>0$. The function $a\circ\Gamma$ is continuous on the cube, so there
is a smooth function $q$ on $\R^d$ with $|a(\Gamma(u))-q(u)|<\eps$ for all
$u\in[0,1]^d$. Let $\tilde a(x,y)=q(x)$. Because $x\circ\Gamma$ is the
identity, the pull-back densities of $\tilde a\,\dd x_c$ and of
$\dd(\tilde a\,\dd x_c)$ under $\Gamma$ and its facet maps are those of
the forms $q\,\dd u_c$ and $\dd(q\,\dd u_c)$ under the identity map of the
cube, almost everywhere. So $\Delta(\Gamma,\tilde a\,\dd x_c)=0$ by
Stokes' theorem in its classical form. By \autoref{lem:tame}(ii),
\begin{equation}
|\Delta(\Gamma,\eta)|=|\Delta(\Gamma,(a-\tilde a)\,\dd x_c)|\le
M\sup_{\Gamma([0,1]^d)}|a-\tilde a|\le M\eps .
\end{equation}
Since $\eps$ is arbitrary, $\Delta(\Gamma,\eta)=0$. For $d=1$ every $0$-form is
horizontal, so this completes the case $d=1$.

\emph{Step 4: induction on the number of vertical indices.} Let $d\ge2$.
By linearity it is enough to treat $\eta=a\,\dd w_c$, where $w$ stands for
the coordinates $(x,y)$. I prove $\Delta(\Gamma,a\,\dd w_c)=0$ by induction on
the number $r$ of vertical entries of $c$. The case $r=0$ is Step 3. Let
$r\ge1$. Permuting the entries of $c$ changes $\eta$ by a sign, so I may
assume that $\eta=a\,\dd y_l\wedge\dd w_{c'}$, where $c'$ has $r-1$
vertical entries. Let $\eps>0$, and choose a polynomial $p$ on $\R^d$ with
$|\Upsilon_l(u)-p(u)|<\eps$ on the cube. Let $\varsigma(x,y)=y_l-p(x)$, so that
$|\varsigma\circ\Gamma|<\eps$ on the cube, and let $\mu=\varsigma\,a\,\dd
w_{c'}$. Then
\begin{equation}
\dd\mu=a\,\dd y_l\wedge\dd w_{c'}-a\,\dd p\wedge\dd w_{c'}+
\varsigma\,\dd a\wedge\dd w_{c'} .
\end{equation}
By Step 2, $\Delta(\Gamma,\dd\mu)=0$. The form $a\,\dd p\wedge\dd
w_{c'}=\sum_ia\,\partial_ip\,\dd x_i\wedge\dd w_{c'}$ is a sum of forms
with $r-1$ vertical indices, so its defect vanishes by the induction
hypothesis. Therefore
\begin{equation}
\Delta(\Gamma,\eta)=-\Delta(\Gamma,\varsigma\,\dd a\wedge\dd w_{c'})
=-\sum_j\Delta\bigl(\Gamma,\varsigma\,\partial_ja\,\dd w_j\wedge\dd w_{c'}\bigr),
\end{equation}
where $j$ runs over all the coordinates of $\R^{d+N}$. By
\autoref{lem:tame}(ii) this is bounded in absolute value by
$\eps\sum_jM_j\sup_{\Gamma([0,1]^d)}|\partial_ja|$, with constants $M_j$
which do not depend on $\eps$. Hence $\Delta(\Gamma,\eta)=0$.
\end{proof}

\subsection{Application to deformations of the cube}

Recall that $f\in\Qbar[z_1,\dots,z_n]$ is the fixed non-constant
polynomial. For a map $P$ from a subset of $\R\times\R^n$ to $\C^n$, with
components $P_1,\dots,P_n$, let
\begin{equation}
\Jac_P=\det\frac{\partial\bigl(\,\overline{f\circ P},\,P_1,\dots,P_n
\bigr)}{\partial(t,x_1,\dots,x_n)},\qquad
\delta_{P,t}(x)=\det\Bigl(\frac{\partial P_i(t,x)}{\partial x_j}
\Bigr)_{i,j=1}^n
\label{eq:JacP}
\end{equation}
be the complex Jacobian determinants, the first at the interior points
where $P$ is differentiable and the second where $x\mapsto P(t,x)$ is
differentiable; both are set to $0$ elsewhere.

\begin{proposition}
\label{prop:stokes-P}
Let $T>0$ be real algebraic, and let $P\colon[0,T]\times[0,1]^n\to\C^n$ be
continuous and semialgebraic, such that $P(t,\cdot)$ preserves the flats
for every $t$. Then $\Jac_P$ is integrable on $[0,T]\times[0,1]^n$, and for
every $X\in C_c^\infty(\C)$,
\begin{equation}
\begin{split}
\int_{[0,T]\times[0,1]^n}\dbar X(f(P))\,\Jac_P\,\dd t\,\dd x={}&
\int_{[0,1]^n}X\bigl(f(P(T,x))\bigr)\,\delta_{P,T}(x)\,\dd x\\
&-\int_{[0,1]^n}X\bigl(f(P(0,x))\bigr)\,\delta_{P,0}(x)\,\dd x .
\end{split}
\label{eq:stokes-P}
\end{equation}
\end{proposition}

\begin{proof}
Let $\tilde P(u_0,x)=P(Tu_0,x)$ and $\Upsilon=(f\circ\tilde P,\tilde
P)\colon[0,1]^{n+1}\to\C^{n+1}=\R^{2n+2}$, a continuous semialgebraic map.
Let $z_0,\dots,z_n$ be the complex coordinates of $\C^{n+1}$. In terms of
their real and imaginary parts, the forms below are linear combinations,
with complex constants times $X(z_0)$ or its derivatives as
coefficients, of the real basis forms $\dd w_c$ of $\R^{2n+2}$, and
\autoref{thm:stokes} is linear in the form. Apply it to
\begin{equation}
\eta=X(z_0)\,\dd z_1\wedge\dots\wedge\dd z_n,\qquad
\dd\eta=\dbar X(z_0)\,\dd\bar z_0\wedge\dd z_1\wedge\dots\wedge\dd z_n+
\partial X(z_0)\,\dd z_0\wedge\dd z_1\wedge\dots\wedge\dd z_n .
\end{equation}
At a point where $\tilde P$ is differentiable, the pull-back of $\dd z_0$
is $\dd(f\circ\tilde P)=\sum_j\partial_jf(\tilde P)\,\dd\tilde P_j$,
because $f$ is holomorphic; so the pull-back of $\dd
z_0\wedge\dd z_1\wedge\dots\wedge\dd z_n$ vanishes. Since the pull-back
density is multilinear in the rows of the derivative at such a point,
the pull-back density of $\dd\bar z_0\wedge\dd z_1\wedge\dots\wedge\dd
z_n$ is the complex determinant $\Jac_{\tilde P}$; here the coordinates
of the cube are taken in the order $(u_0,x_1,\dots,x_n)$ and the factor
$\dd\bar z_0$ comes first, which is the order of the columns and of the
rows in \eqref{eq:JacP}. So the pull-back density
of $\dd\eta$ is $\dbar X(f(\tilde P))\,\Jac_{\tilde P}$, with
$\Jac_{\tilde P}(u_0,x)=T\,\Jac_P(Tu_0,x)$. By the same expansion,
$\Jac_{\tilde P}$ is a linear combination, with constant complex
coefficients, of the maximal minors $J_c(\Upsilon)$ of the real
derivative of $\Upsilon=(f\circ\tilde P,\tilde P)$; so the
integrability of $\Jac_P$
follows from that of these minors. The substitution $t=Tu_0$
turns the left-hand side of \eqref{eq:stokes} into the left-hand side of
\eqref{eq:stokes-P}.

On the facets $u_0=1$ and $u_0=0$ the pull-back densities of $\eta$ are
the two integrands on the right of \eqref{eq:stokes-P}, and these facets
carry the signs $+$ and $-$. On a facet $x_j=e$, $e\in\{0,1\}$, the
$j$th component of $\tilde P$ is constant, equal to $e$, since $P$
preserves the flats; so the pull-back of $\dd z_j$ to this facet
vanishes, and the facet contributes nothing.
\end{proof}

\section{Construction of the thimble current}
\label{sec:thimble}

\begin{theorem}
\label{thm:thimble}
Every non-constant $f\in\Qbar[x_1,\dots,x_n]$ has a thimble current, in
the sense of \autoref{def:thimble}, with $N=n+1$.
\end{theorem}

\begin{proof}
\emph{The angles.} By \autoref{thm:kd} the set $\KD(f)$ is finite, so
there are $\alpha_1<\alpha_2<\alpha_1+\pi$ such that the closed angular
sector $\{r\e^{\ii\theta}:r>0,\ \alpha_1\le\theta\le\alpha_2\}$ is disjoint
from $\KD(f)$. Choose $\gamma_1<\theta_1<\theta_2<\gamma_2$ in $\pi\Q$ with
$\alpha_1<\gamma_1$ and $\gamma_2<\alpha_2$, and let
$V=\cone(\gamma_1,\gamma_2)$.

\emph{The map.} Let $\delta>0$ and $\Xi$ be given by
\autoref{prop:contract} for the cone $V$. Let $\Psi$ be given by
\autoref{prop:push} for the angles $\alpha_1<\gamma_1<\gamma_2<\alpha_2$
and for this $\delta$. Note the order: the contraction determines
$\delta$, and the push is then chosen for this $\delta$. Define
$P\colon[0,2)\times[0,1]^n\to\C^n$ by
\begin{equation}
P(t,x)=
\begin{cases}
(1-t)\,x+t\,\Psi(x),&0\le t\le1,\\
\Xi(t-1,\Psi(x)),&1\le t<2 .
\end{cases}
\label{eq:P}
\end{equation}
The two cases agree at $t=1$ by (C1). So $P$ is continuous and
semialgebraic, $P(0,x)=x$, and $P(t,\cdot)$ preserves the flats for every
$t$, because $\Psi$ and $\Xi(\sigma,\cdot)$ do.

\emph{Uniform escape.} I claim that for every compact $K\subset V$ there
is $T_K\in[1,2)$ such that
\begin{equation}
f(P(t,x))\notin K\qquad\text{for all }t\in[T_K,2)\text{ and all }
x\in[0,1]^n .
\label{eq:escape}
\end{equation}
If $K$ is empty take $T_K=1$. Otherwise let $r>0$ be the distance from $K$
to the origin. By (C5) there is $\sigma_0\in[0,1)$ such that
$|f(\Xi(\sigma,z))|<r$ whenever $\sigma_0\le\sigma<1$ and $|f(z)|<\delta$.
Let $T_K=1+\sigma_0$, and suppose that $t\ge T_K$ and
$f(P(t,x))=f(\Xi(t-1,\Psi(x)))\in K$. Then $f(\Psi(x))\in V$ by (C3), so
$|f(\Psi(x))|<\delta$ by \eqref{eq:push}, and so $|f(P(t,x))|<r$, which
is impossible.

\emph{The functions.} Let $\Omega$ be the interior of
$[0,2)\times[0,1]^n$ in $\R^{n+1}$, and define $F,g\colon\R^{n+1}\to\C$ by
\begin{equation}
F=f\circ P,\qquad g=-\Jac_P\qquad\text{on }\Omega,
\end{equation}
with $\Jac_P$ as in \eqref{eq:JacP}, and $F=g=0$ off $\Omega$. These
functions are semialgebraic, by \autoref{lem:sa-facts}(ii). They differ
from $f\circ P$ and $-\Jac_P$ only on the boundary of the parameter
domain, a null set, on which $g=0$. Let
\begin{equation}
R=\max\Bigl(1,\ \sup_{[0,1]\times[0,1]^n}|f\circ P|\Bigr).
\end{equation}
Then $R\ge R_0$, since $P(0,x)=x$.

\emph{Condition} (T1). Let $K\subset V$ be compact and let $T$ be a real
algebraic number with $T_K<T<2$. Since $0\notin K$, \eqref{eq:escape}
gives $F^{-1}(K)\subseteq[0,T]\times[0,1]^n$, and $\Jac_P$ is integrable on
$[0,T]\times[0,1]^n$ by \autoref{prop:stokes-P}.

\emph{Condition} (T2). Let $X\in C_c^\infty(V)$, extended by zero to $\C$,
let $K$ be its support, and let $T$ be as before. Apply
\autoref{prop:stokes-P} to the restriction of $P$ to $[0,T]\times[0,1]^n$.
On the left of \eqref{eq:stokes-P} the integrand vanishes for $t\ge T_K$,
by \eqref{eq:escape}, so the left-hand side is $-\int\dbar
X(F)\,g\,\dd\xi$. On the right the first term vanishes, because
$f(P(T,x))\notin K$ for every $x$, and the second term, with its sign,
is $-\int_{[0,1]^n}X(f(x))\,\dd x$, because $P(0,x)=x$ and so
$\delta_{P,0}=1$. Changing the signs gives \eqref{eq:T2}.

\emph{Condition} (T3). For $t\le1$, $|F(t,x)|\le R$ by the definition of
$R$. For $1\le t<2$, (C4) gives
$|F(t,x)|\le\max(|f(\Psi(x))|,1)\le R$. So $|F|\le R$ everywhere.
\end{proof}

The map $P$ does not present a chain whose only boundary is the cube.
Its restriction to $[0,T]\times[0,1]^n$ has, besides the cube at $t=0$, a
terminal boundary at $t=T$ and side boundaries over the faces of the
cube. The side boundaries are invisible to the forms $X(f)\,\dd
z_1\wedge\dots\wedge\dd z_n$, because they lie in the flats, and the
terminal boundary is invisible to test functions $X$ supported in a
compact subset of $V$, once $T$ is close enough to $2$. This is all that
(T2) says.

\section{Proof of the main results}
\label{sec:proof}

\begin{proof}[Proof of \autoref{thm:A}]
Let $f\in\C[x_1,\dots,x_n]$ be non-zero with $M_m(f)=0$ for all $m\ge1$.
By \autoref{prop:qbar} there is a non-constant polynomial $f_0$ with
algebraic coefficients and vanishing moments. By \autoref{thm:thimble},
$f_0$ has a thimble current. By \autoref{prop:mellin}, $1/\pi\in\Per$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:main}]
If $f\ne0$ had vanishing moments, then $1/\pi\in\Per$ by
\autoref{thm:A}, contrary to \autoref{thm:oai}.
\end{proof}

The dependencies are as follows. \autoref{prop:mellin} uses the sector
identity (\autoref{prop:sector}), the bulk estimate (\autoref{lem:bulk}),
the tame mass lemma (\autoref{lem:mass}) and \autoref{thm:z}.
\autoref{thm:thimble} uses the finiteness of the weighted asymptotic
critical values (\autoref{thm:kd}), the push (\autoref{prop:push}), the
contraction (\autoref{prop:contract}) and Stokes' theorem
(\autoref{prop:stokes-P}). The rectilinearisation theorem
(\autoref{thm:rect}, proved in Appendix~\ref{app:rect}) enters four times: in
\autoref{thm:z}, in \autoref{thm:kd}, in \autoref{thm:stokes} and in
\autoref{lem:mass}. The triangulation theorem (\autoref{thm:triang})
enters in \autoref{prop:contract}. The hypothesis on the moments is used
only in \autoref{prop:qbar} and, through \autoref{lem:far}, in
\autoref{prop:sector}; the algebraicity of the coefficients is used to
make all the constructions semialgebraic over $\Ralg$, so that
\autoref{prop:sa-period} applies at the end. Apart from
\autoref{thm:oai}, which is used only in the proof of \autoref{thm:main},
the external results used are standard: the Nullstellensatz, the
Tarski--Seidenberg theorem and the elementary theory of semialgebraic
sets, the triangulation theorem, and classical analysis.

\begin{corollary}
\label{cor:eventual}
Let $f\in\C[x_1,\dots,x_n]$ be non-zero, and suppose that there is an
integer $m_0\ge1$
with $M_m(f)=0$ for all $m\ge m_0$. Then $1/\pi\in\Per$. Hence, by
\autoref{thm:oai}, a polynomial whose moments vanish from
some point on is zero.
\end{corollary}

\begin{proof}
The polynomial $f^{m_0}$ is non-zero, and
$M_k(f^{m_0})=M_{km_0}(f)=0$ for all $k\ge1$. Apply \autoref{thm:A} to
$f^{m_0}$.
\end{proof}

\begin{remark}[the size of the moments]
\label{rem:scope}
For $n=1$ and $f\ne0$, \citet{MugerTuset2020} show that the upper limit
of $|M_m(f)|^{1/m}$ is positive. The proof given here does not give this
for $n\ge2$; it gives only \autoref{cor:eventual}. I have not
investigated whether the stronger statement can be deduced from
\autoref{cor:eventual} by a study of the generating function
$\sum_mM_m(f)\,t^m$.
\end{remark}

\begin{remark}[what is used about the cube]
\label{rem:cube}
This remark and the next are heuristic: the statements introduced by
``one expects'' are not proved, and are meant only to show where the
arithmetic of the cube enters.
Two properties of the cube with the measure $\dd x$ enter the proof.
First, its faces lie in coordinate hyperplanes, which a deformation can
be made to preserve, so that the side terms in \autoref{prop:stokes-P}
vanish. Second, its volume $M_0=1$ is a non-zero algebraic number. If the
volume were $M_0$, with the integration form normalised in the same way,
the far field in \autoref{lem:far} would be $M_0/s$,
and one expects that the conclusion of \autoref{prop:mellin} would be
$M_0\,c_S/\pi\in\Per$. What is needed for a contradiction is then
$M_0/\pi\notin\Per$, and for this it suffices that $M_0$ is a non-zero
algebraic number. The total mass by itself is not what matters:
multiplying the measure $\dd x$ by a constant, even by $\pi$, changes
neither the hypothesis nor the conclusion of \autoref{thm:main}. What
matters is the mass in relation to the arithmetic normalisation of the
form, as in \autoref{rem:long}. For example, on
the closed unit disc in $\R^2$ the polynomial $x_1+\ii x_2$ has vanishing
moments, by rotation invariance, and the area of the disc is $\pi$; the
expected conclusion would be $c_S\in\Per$, which is true, so no
contradiction could arise in this way. (The disc lacks the first
property as well, so the construction of this paper does not apply to
it as it stands.) I have not examined
which other semialgebraic domains could be treated by the method. Every
non-degenerate box, and every parallelepiped, is covered by
\autoref{thm:main} itself, through an affine change of variables: an
invertible affine substitution multiplies all the moments by the same
non-zero constant.
\end{remark}

\begin{remark}[Long's example]
\label{rem:long}
Heuristically, the example \eqref{eq:long} of \citet{Long2026} escapes
for the same reason. There the measure on $[0,1]\times S^1$ is
$\dd x\,\dd z/(2\pi\ii z)$. If the circle is given the algebraic form
$\dd z/z$ instead, the zeroth moment becomes $2\pi\ii$; if the Haar
measure is kept, the form carries the factor $1/(2\pi\ii)$. What matters
is the ratio of the total mass to the normalisation of the form, and this
is the same in both descriptions. If one follows the steps of the proof,
one expects the conclusion to become
$c_S/\pi\in(2\pi\ii)^{-1}\Per$, which is true, and
there would be no contradiction. I have not carried out the construction of a
thimble in that setting; the remark is only meant to show where the
arithmetic of the cube enters.
\end{remark}

\section*{Acknowledgements}

This proof was AI-generated with fairly limited input from the human
author. The formal proof and this manuscript were developed with Claude Opus 
5.5 and Claude Fable 5.2. The proof relies on the
\textsc{Lean} library of the OpenAI mathematics repository for the
transcendence theorem and for the rectilinearisation and triangulation
theorems, and on \textsc{Mathlib}.

\appendix

\section{Proof of the rectilinearisation theorem}
\label{app:rect}

This appendix proves \autoref{thm:rect}. The proof is by induction on the
dimension, and follows the formal proof \lean{Rect.complete} of the
library \citep{OAIrepo}; the differences are described at the end. Write
$B_N=(0,1)^N$ and $\bar B_N=[0,1]^N$, and let $\mathcal{A}_N$ be the ring of
functions $\bar B_N\to\R$ which are restrictions of real-analytic functions on
a neighbourhood of $\bar B_N$. A unit, in the sense of
\autoref{def:monomial}, is an element of $\mathcal{A}_N$ without zeros. A
bounded monomial function on $B_N$ is the restriction of an element of
$\mathcal{A}_N$. Polynomials have coefficients in $\Ralg$ unless stated
otherwise (in \autoref{lem:simple-root} and in the lemmas on firm
polynomials the coefficients are arbitrary real numbers or functions),
and semialgebraic means semialgebraic over $\Ralg$.

\subsection{Preliminaries}

\begin{lemma}[simple roots]
\label{lem:simple-root}
Let $a_0,\dots,a_d\in\mathcal{A}_N$ and let $Y\colon \bar B_N\to\R$ be
continuous, such that for every $x\in \bar B_N$ the number $Y(x)$ is a simple
root of the polynomial $\sum_ka_k(x)\,Y^k$. Then $Y\in\mathcal{A}_N$.
\end{lemma}

\begin{proof}
If $N=0$ there is nothing to prove, so let $N\ge1$.
Extend the $a_k$ analytically to a neighbourhood of $\bar B_N$. By the analytic
implicit function theorem, each $x_0\in \bar B_N$ is the centre of an open
Euclidean ball $U_{x_0}$ on which there is an analytic function $Y_{x_0}$ with
$\sum_ka_kY_{x_0}^k=0$ and $Y_{x_0}(x_0)=Y(x_0)$, and such that
$Y_{x_0}(x)$ is the only root of $\sum_ka_k(x)Y^k$ in an interval around
$Y(x_0)$, for $x\in U_{x_0}$. Shrinking the ball, the continuity of $Y$
gives $Y=Y_{x_0}$ on $U_{x_0}\cap \bar B_N$. If two such balls meet, their
intersection is convex and contains a point of the segment between the
centres, because by the triangle inequality the distance between the
centres is less than the sum of the radii. This point lies in the convex
set $\bar B_N$; so the intersection, being open, contains a non-empty
open subset of $B_N$, on which
the two functions agree with $Y$; so they agree on the intersection. The
functions $Y_{x_0}$ therefore glue to an analytic extension of $Y$.
\end{proof}

In particular $\mathcal{A}_N$ contains $1/a$ and $|a|^{1/m}$ for every
unit $a$ and every integer $m\ge1$. If $\sigma\colon \bar B_M\to \bar B_N$ has
components in $\mathcal{A}_M$, then $a\circ\sigma\in\mathcal{A}_M$ for
$a\in\mathcal{A}_N$.

A \emph{chart} of $B_N$ is a map $\tau\colon B_N\to B_N$ which is
semialgebraic, real-analytic and injective, with a Jacobian determinant
without zeros. A \emph{cover} of $B_N$ is a finite family of charts with
pairwise disjoint images whose union is dense in $B_N$. A chart or a
cover is \emph{adapted} to a family of functions on $B_N$ if the Jacobian
determinant of each chart, and the composition of each function with each
chart, are monomial. \autoref{thm:rect} says that every finite family of
semialgebraic functions on $B_N$ has an adapted cover; call this
statement $\mathrm{Rect}(N)$, and let $\mathrm{Pol}(N)$ be the same statement
for finite families of polynomials. The proof consists of the
implications $\mathrm{Rect}(N)\Rightarrow\mathrm{Pol}(N+1)$
(Appendix~\ref{sec:cyl}) and $\mathrm{Pol}(N)\Rightarrow\mathrm{Rect}(N)$
(Appendix~\ref{sec:lift}). The statement $\mathrm{Rect}(0)$ holds: $B_0$ is a
point, a semialgebraic function on it is a real algebraic constant, and
the identity is an adapted cover.

If $(\tau_k)$ is a cover of $B_N$ and, for each $k$, $(\sigma_{kl})_l$ is
a cover of $B_N$, then $(\tau_k\circ\sigma_{kl})_{k,l}$ is a cover: the
images are disjoint because the $\tau_k$ are injective with disjoint
images, and their union is dense because the $\tau_k$ are continuous. The
Jacobian determinant of $\tau_k\circ\sigma_{kl}$ is
$(\det\tau_k'\circ\sigma_{kl})\cdot\det\sigma_{kl}'$. It is monomial if
$\det\tau_k'$ and $\det\sigma_{kl}'$ are monomial and $\sigma_{kl}$ is a
monomial map in the sense defined next; this is the case in both places
where covers are composed below, where the $\sigma_{kl}$ are compositions
of blow maps or power maps.

A map $\sigma\colon B_M\to B_N$ is \emph{monomial} if its components are
monomial functions. They are then bounded and positive, so $\sigma$
extends to a map $\bar B_M\to \bar B_N$ with components in $\mathcal{A}_M$, and the
exponents of its components are non-negative. If $F=y^du$ is a monomial
function on $B_N$ then $F\circ\sigma=\prod_i\sigma_i^{d_i}\cdot(u\circ
\sigma)$ is monomial on $B_M$. I use three kinds of monomial maps: the
projection $B_{N+1}\to B_N$ which forgets a coordinate; the \emph{power
maps} $\rho_m(y)=(y_1^m,\dots,y_N^m)$, for integers $m\ge1$, each of which is a chart
of $B_N$ onto $B_N$ with monomial Jacobian determinant; and the
\emph{blow maps} $\mathrm{bl}_{ij}$, $i\ne j$, which replace the coordinate
$y_j$ by $y_iy_j$ and leave the others unchanged. The map $\mathrm{bl}_{ij}$ is
a chart of $B_N$ with image $\{y_j<y_i\}$ and Jacobian determinant $y_i$,
and the pair $(\mathrm{bl}_{ij},\mathrm{bl}_{ji})$ is a cover of $B_N$. It acts on
exponents by $y^d\circ\mathrm{bl}_{ij}=y^{d'}$ with $d'_i=d_i+d_j$ and
$d'_l=d_l$ for $l\ne i$. Note also that if $F$ is monomial and $m\ge1$ is an integer
then $|F\circ\rho_m|^{1/m}$ is monomial: if $F=y^du$ then
$|F\circ\rho_m|^{1/m}=y^d\,|u\circ\rho_m|^{1/m}$.

Two monomial functions $F,F'$ on $B_N$ are \emph{comparable} if
$|F|\le C|F'|$ on $B_N$ or $|F'|\le C|F|$ on $B_N$, for some constant
$C$. If neither vanishes identically and $F/F'=y^du$, this means that
$d\ge0$ or $d\le0$ componentwise.

\begin{lemma}[toric subdivision]
\label{lem:toric}
Let $F_1,\dots,F_r$ be monomial functions on $B_N$. There is a cover
$(\sigma_l)$ of $B_N$ by compositions of blow maps such that, for each
$l$, the functions $F_1\circ\sigma_l,\dots,F_r\circ\sigma_l$ are pairwise
comparable. Here the empty composition, the identity map, is allowed.
\end{lemma}

\begin{proof}
Comparability of two monomial functions is preserved under composition
with a blow map. If $N=0$ the functions are constants, any two of them
are comparable, and the identity cover will do; so let $N\ge1$. It is
enough to treat two functions $F,F'$, neither
identically zero, and then to treat the pairs one after another,
composing the covers. Let $F/F'=y^du$, and let $d_-=\min_id_i$ and
$d_+=\max_id_i$. If $d_-\ge0$ or $d_+\le0$ there is nothing to do.
Otherwise choose $i$ with $d_i=d_+>0$ and $j$ with $d_j=d_-<0$, and
consider the cover $(\mathrm{bl}_{ij},\mathrm{bl}_{ji})$. Under $\mathrm{bl}_{ij}$ the
exponent $d_i$ is replaced by $d_++d_-$, and under $\mathrm{bl}_{ji}$ the
exponent $d_j$ is replaced by $d_++d_-$; the other exponents do not
change, so that all the new exponents still lie in $[d_-,d_+]$. Since
$d_-<d_++d_-<d_+$, in both cases the pair consisting of
$d_+-d_-$ and of the number of indices $l$ with $d_l\in\{d_-,d_+\}$
decreases in the lexicographic order. So after finitely many steps of
this kind, applied on each branch, all the exponent vectors are $\ge0$
or $\le0$.
\end{proof}

\begin{lemma}[normalisation]
\label{lem:normal}
Let $c_0,\dots,c_d$ be pairwise comparable monomial functions on $B_N$,
not all identically zero. There is an index $j$ such that $c_j$ has no
zeros on $B_N$ and each quotient $a_k=c_k/c_j$ is the restriction of an
element of $\mathcal{A}_N$.
\end{lemma}

\begin{proof}
The relation ``$|F|\le C|F'|$ for some $C$'' is a total preorder on the
$c_k$, so there is $j$ with $|c_k|\le C|c_j|$ for all $k$. Then $c_j$ is
not identically zero, hence has no zeros, and $c_k/c_j$ is a bounded
monomial function.
\end{proof}

\begin{lemma}[sums without cancellation]
\label{lem:add}
Let $F,F'$ be monomial functions on $B_N$ with $|F'|\le|F|$ and
$|F|\le C|F+F'|$ on $B_N$, for some constant $C$. Then $F+F'$ is
monomial.
\end{lemma}

\begin{proof}
If $F=0$ identically then $F'=0$. Otherwise $F'/F$ is a bounded monomial
function, so it extends to some $a\in\mathcal{A}_N$, and
$F+F'=F\cdot(1+a)$ with $|1+a|\ge1/C$ on $B_N$, hence on $\bar B_N$. So $1+a$
is a unit.
\end{proof}

\subsection{Firm polynomials and secure roots}

The inductive steps produce functions as values, or as roots, of
polynomials whose coefficients are already monomial. The following
notions make it possible to pass to the closed cube.

Let $b>0$. A polynomial $\Pi\in\R[Y]$ is \emph{firm} on $(0,b)$ if
$|\Pi(y_2)|\ge\min(|\Pi(y_1)|,|\Pi(y_3)|)$ whenever $0<y_1<y_2<y_3<b$. A number
$y>0$ is a \emph{secure root} of $\Pi$ if $\Pi(y)=0$ and the derivative $\Pi'$
is firm on $(0,2y)$.

\begin{lemma}
\label{lem:firm}
Let $b>0$, and let $\Pi$ and the $\Pi_i$ be polynomials in $\R[Y]$.
\begin{itemize}
\item[(i)] If each of $\Pi$ and $\Pi'$ either vanishes identically or has no
zero in $(0,b)$, then $\Pi$ is firm on $(0,b)$.
\item[(ii)] If $\Pi\ne0$ is firm on $(0,b)$, then $\Pi$ has no zero in
$(0,b)$.
\item[(iii)] If $\Pi_i\to \Pi$ coefficientwise, with degrees at most $d$, and
$b_i\to b>0$, and $\Pi_i$ is firm on $(0,b_i)$, then $\Pi$ is firm on
$(0,b)$.
\item[(iv)] A non-zero polynomial has at most one secure root, and a
secure root of a non-zero polynomial is a simple root.
\item[(v)] If $\Pi_i\to \Pi$ coefficientwise, with degrees at most $d$, and
$y_i$ is a secure root of $\Pi_i$ with $y_i\to y>0$, then $y$ is a secure
root of $\Pi$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) If $\Pi\ne0$ then $\Pi$ has a constant sign on $(0,b)$ and is monotone
there, so $|\Pi|$ is monotone. (ii) Suppose that $\Pi(y_2)=0$ with $0<y_2<b$. Since $\Pi\ne0$ has
finitely many zeros, there are $y_1<y_2<y_3$ in the interval with
$\Pi(y_1)\ne0$ and $\Pi(y_3)\ne0$, which contradicts firmness. (iii) Given
$0<y_1<y_2<y_3<b$, one has $y_3<b_i$ for large $i$; pass to the limit in
the inequality. (iv) Let $y$ be a secure root of $\Pi\ne0$. Then $\Pi'\ne0$,
since a non-zero constant has no root; so $\Pi'$ has no zero in $(0,2y)$ by
(ii), and in particular $\Pi'(y)\ne0$. If $y<y'$ were two secure roots,
$\Pi'$ would have no zero in $(0,2y')$, which contains $[y,y']$,
contradicting Rolle's theorem. (v) follows from (iii).
\end{proof}

\begin{lemma}[values]
\label{lem:eval}
Let $c_0,\dots,c_d$ be pairwise comparable monomial functions on $B_N$,
and suppose that for every $x\in B_N$ the polynomial
$\Pi_x(Y)=\sum_kc_k(x)\,Y^k$ is firm on $(0,2)$. Then $x\mapsto \Pi_x(1)$ is
monomial.
\end{lemma}

\begin{proof}
If all $c_k$ vanish identically this is clear. Otherwise let $j$ and
$a_k\in\mathcal{A}_N$ be as in \autoref{lem:normal}, and for $x\in \bar B_N$
let $\bar \Pi_x(Y)=\sum_ka_k(x)Y^k$. For $x\in B_N$, $\bar \Pi_x=\Pi_x/c_j(x)$ is
firm on $(0,2)$. By \autoref{lem:firm}(iii) and the continuity of the
$a_k$, $\bar \Pi_x$ is firm on $(0,2)$ for every $x\in \bar B_N$, and it is not
zero because $a_j=1$. By \autoref{lem:firm}(ii), $\bar \Pi_x(1)\ne0$. So
$\sum_ka_k$ is a unit, and $\Pi_x(1)=c_j(x)\sum_ka_k(x)$.
\end{proof}

\begin{lemma}[roots]
\label{lem:root}
Let $c_0,\dots,c_d$ be pairwise comparable monomial functions on $B_N$,
not all identically zero, and let $\Pi_x(Y)=\sum_kc_k(x)\,Y^k$. Let
$0<c\le C$ and let $\eta\colon B_N\to[c,C]$ be a function such that
$\eta(x)$ is a secure root of $\Pi_x$ for every $x\in B_N$. Then $\eta$ is
the restriction of a unit.
\end{lemma}

\begin{proof}
Let $j$, $a_k$ and $\bar \Pi_x$ be as in the previous proof; a secure root
of $\Pi_x$ is a secure root of $\bar \Pi_x$, for $x\in B_N$. Let
$\Gamma\subseteq \bar B_N\times[c,C]$ be the set of pairs $(x,y')$ such that
$y'$ is a secure root of $\bar \Pi_x$. By \autoref{lem:firm}(v), $\Gamma$ is
closed. It contains the graph of $\eta$, so by compactness its projection
to $\bar B_N$ is all of $\bar B_N$. Since $\bar \Pi_x\ne0$, \autoref{lem:firm}(iv)
shows that $\Gamma$ is the graph of a function $Y\colon \bar B_N\to[c,C]$,
which extends $\eta$, and that $Y(x)$ is a simple root of $\bar \Pi_x$. A
function with closed graph and values in a compact set is continuous. By
\autoref{lem:simple-root}, $Y\in\mathcal{A}_N$, and $Y\ge c>0$.
\end{proof}

\subsection{From dimension \texorpdfstring{$N$}{N} to polynomials in
dimension \texorpdfstring{$N+1$}{N+1}}
\label{sec:cyl}

Assume $\mathrm{Rect}(N)$. Write the points of $B_{N+1}$ as $(x,z)$ with
$x\in B_N$ and $z\in(0,1)$, and let $p_1,\dots,p_r\in\Ralg[x,z]$ be
non-zero polynomials; zero polynomials may be discarded, since their
compositions with charts are monomial, and if $r=0$ the cover
constructed below is still a cover. For $x\in B_N$ let $M(x)$ be the set of
$z\in(0,1)$ which are zeros of one of the polynomials $p_j(x,\cdot)$ or
$\partial_zp_j(x,\cdot)$ that does not vanish identically. It has at most
$D_0=2\sum_j\deg_zp_j$ elements. Define $m_0(x)=0$ and
$m_{i+1}(x)=\min\bigl(\{1\}\cup(M(x)\cap(m_i(x),1))\bigr)$. The functions
$m_i$ are semialgebraic, $0=m_0\le m_1\le\dots\le m_{D_0+1}=1$, and the
intervals $(m_i(x),m_{i+1}(x))$ contain no point of $M(x)$. Each
non-empty interval is divided into two halves, which are parametrised
from its two ends: for $0\le i\le D_0$ put
\begin{equation}
a_{i,0}=m_i,\quad b_{i,0}=\tfrac12(m_{i+1}-m_i),\qquad
a_{i,1}=m_{i+1},\quad b_{i,1}=-\tfrac12(m_{i+1}-m_i),
\end{equation}
so that $t\mapsto a_{i,e}(x)+b_{i,e}(x)\,t$ maps $(0,1)$ onto one half of
the interval and $(0,2)$ onto the whole interval, when $b_{i,e}(x)\ne0$.
Let
\begin{equation}
c_{i,e,j,k}(x)=\frac{1}{k!}\,\partial_z^kp_j\bigl(x,a_{i,e}(x)\bigr)\,
b_{i,e}(x)^k,\quad\text{so that}\quad
p_j\bigl(x,a_{i,e}(x)+b_{i,e}(x)\,s\bigr)=\sum_kc_{i,e,j,k}(x)\,s^k .
\label{eq:taylor}
\end{equation}
By $\mathrm{Rect}(N)$ there is a cover $(\sigma_l)$ of $B_N$ adapted to the
semialgebraic functions $a_{i,e}$, $b_{i,e}$ and $c_{i,e,j,k}$. For each
$l$ and each $(i,e)$ such that $b_{i,e}\circ\sigma_l$ is not identically
zero, and hence has no zeros, define
\begin{equation}
\tau_{l,i,e}(y,t)=\bigl(\sigma_l(y),\ a_{i,e}(\sigma_l(y))+
b_{i,e}(\sigma_l(y))\,t\bigr),\qquad(y,t)\in B_N\times(0,1).
\end{equation}

\emph{These maps form a cover of $B_{N+1}$.} Each is semialgebraic and
analytic, because monomial functions are analytic on the open cube; it is
injective because $\sigma_l$ is and $b_{i,e}\circ\sigma_l\ne0$; it maps
into $B_{N+1}$; and its Jacobian determinant is
$(b_{i,e}\circ\sigma_l)\cdot\det\sigma_l'$, a function of $y$ alone which
is monomial on $B_N$, hence on $B_{N+1}$, and has no zeros. The images
are pairwise disjoint: for different $l$ because the images of the
$\sigma_l$ are disjoint, and for the same $l$ because different $(i,e)$
parametrise disjoint half-intervals over each point. Their union is
dense: if $x=\sigma_l(y)$ and $z\in(0,1)$ is neither a point $m_i(x)$ nor
a midpoint of an interval, then $z$ lies in a half-interval with
$b_{i,e}(x)\ne0$, so $(x,z)$ is in the image of $\tau_{l,i,e}$; and the
points $(x,z)$ of this kind are dense in $B_{N+1}$, since the union of the
images of the $\sigma_l$ is dense in $B_N$.

\emph{Refinement.} Fix $\tau=\tau_{l,i,e}$. The functions
$C_{j,k}(y,t)=c_{i,e,j,k}(\sigma_l(y))\,t^k$ are monomial on $B_{N+1}$,
and by \eqref{eq:taylor}
\begin{equation}
p_j(\tau(y,t))=\Pi_{j,(y,t)}(1),\qquad\text{where}\qquad
\Pi_{j,(y,t)}(Y)=\sum_kC_{j,k}(y,t)\,Y^k=p_j\bigl(x,a_{i,e}(x)+b_{i,e}(x)\,
tY\bigr)
\end{equation}
with $x=\sigma_l(y)$. For $0<Y<2$ and $0<t<1$ the point
$a_{i,e}(x)+b_{i,e}(x)\,tY$ lies in the open interval
$(m_i(x),m_{i+1}(x))$, which contains no zero of $p_j(x,\cdot)$ or of
$\partial_zp_j(x,\cdot)$ unless that polynomial vanishes identically. So
each of $\Pi_{j,(y,t)}$ and its derivative vanishes identically or has no
zero in $(0,2)$, and $\Pi_{j,(y,t)}$ is firm on $(0,2)$ by
\autoref{lem:firm}(i). By \autoref{lem:toric} there is a cover
$(\varpi_q)$ of $B_{N+1}$ by compositions of blow maps, depending on
$(l,i,e)$, such that for each $q$ the
functions $C_{j,k}\circ\varpi_q$, for all $j$ and $k$, are pairwise
comparable. Firmness is a pointwise condition, so \autoref{lem:eval}
applies to the coefficients $C_{j,k}\circ\varpi_q$ for each $j$, and shows
that $p_j\circ\tau\circ\varpi_q$ is monomial. The Jacobian determinant of
$\tau\circ\varpi_q$ is monomial, as a product of monomial functions
composed with monomial maps. So the maps $\tau_{l,i,e}\circ\varpi_q$ form a
cover of $B_{N+1}$ adapted to $p_1,\dots,p_r$. This proves
$\mathrm{Pol}(N+1)$.

\subsection{From polynomials to semialgebraic functions}
\label{sec:lift}

Assume $\mathrm{Pol}(N)$. Let $\mathcal{F}$ be a finite set of non-zero polynomials in
$\Ralg[x_1,\dots,x_N]$. An \emph{$\mathcal{F}$-map} is a map $\tau\colon B_N\to B_N$
with open image such that $p\circ\tau$ is monomial for every $p\in \mathcal{F}$.
Nothing else is required of $\tau$: it is an arbitrary map, not assumed
to be continuous, semialgebraic or injective. This generality costs
nothing, because the lemmas of the previous section concern functions on
$B_N$ and make no reference to charts.
Then $p\circ\tau$ is not identically zero, since the image of $\tau$ is
open and not empty ($B_N$ is not empty, even for $N=0$) and a non-zero
polynomial does not vanish on a non-empty open set; so it has no zeros,
and a constant sign. If $\tau$ is an $\mathcal{F}$-map then so is $\tau\circ\rho_m$ for
every $m\ge1$.

Let $A\subseteq B_N$ be semialgebraic and let $h\colon A\to\R$ be a
semialgebraic function. Say that $h$ is \emph{preparable} on $A$ if there
are a set $\mathcal{F}$ as above and an integer $m\ge1$ such that
$h\circ\tau\circ\rho_m$ is monomial for every $\mathcal{F}$-map $\tau$ with
$\tau(B_N)\subseteq A$. The pair $(\mathcal{F},m)$ may be replaced by any $(\mathcal{F}',m')$
with $\mathcal{F}\subseteq \mathcal{F}'$ and $m\mid m'$: an
$\mathcal{F}'$-map is an $\mathcal{F}$-map, and
$h\circ\tau\circ\rho_{m'}=(h\circ\tau\circ\rho_m)\circ\rho_{m'/m}$ is
the composition of a monomial function with a monomial map. So finitely
many preparable functions
on $A$ have a common pair. The following properties hold.
\begin{itemize}
\item[(a)] Polynomials are preparable on $B_N$, and the restriction of a
preparable function to a semialgebraic subset is preparable.
\item[(b)] If $h_1,h_2$ are preparable on $A$ then so are $h_1h_2$ and
$|h_1|$; so is $h_1/h_2$ if $h_2$ has no zeros on $A$; and so is
$|h_1|^{1/k}$ for every integer $k\ge1$ (replace $m$ by $km$).
\item[(c)] If $A=A_1\cup\dots\cup A_q$ with semialgebraic $A_i$, and $h$
is preparable on each $A_i$, then $h$ is preparable on $A$.
\end{itemize}
For (a), a non-zero polynomial $p$ is preparable with the pair
$(\{p\},1)$, the zero polynomial with any pair, and a subset of $A$
contains the images of fewer maps. For (b), take a common pair
$(\mathcal{F},m)$ for $h_1$ and $h_2$. Products and absolute values of
monomial functions are monomial, and so is the inverse $y^{-d}u^{-1}$ of
a monomial function $y^du$ without zeros. For the root, use the pair
$(\mathcal{F},km)$: one has $h_1\circ\tau\circ\rho_{km}=G\circ\rho_k$
with $G=h_1\circ\tau\circ\rho_m$ monomial, and $|G\circ\rho_k|^{1/k}$ is
monomial, as was noted after the definition of the power maps.
For (c), each $A_i$ is a Boolean combination of sets $\{p>0\}$ for
finitely many polynomials $p$, and $h$ is preparable on $A_i$ with a
pair $(\mathcal{F}_i,m_i)$. Let $\mathcal{F}$ consist of the non-zero
polynomials $p$ and of the elements of all the $\mathcal{F}_i$, and let
$m$ be the least common multiple of the $m_i$; then $h$ is preparable on
$A$ with the pair $(\mathcal{F},m)$. Indeed, since
these polynomials have constant signs on the image of an $\mathcal{F}$-map, the
image lies in $A_i$ or in its complement, for each $i$; if it lies in
$A$, it lies in some $A_i$. In the same way, if $h_1,h_2$ are
semialgebraic functions on $A$, then $A$ is the union of the
semialgebraic sets where $|h_1|\le|h_2|$ and where $|h_2|\le|h_1|$; so in
proving that a function is preparable on $A$ one may assume, by (c), that
finitely many given semialgebraic functions on $A$ are pointwise ordered
by absolute value in a fixed way.

\begin{proposition}
\label{prop:preparable}
Every semialgebraic function $h\colon B_N\to\R$ is preparable on $B_N$.
\end{proposition}

Granted this, $\mathrm{Rect}(N)$ follows. Let $F_1,\dots,F_r$ be
semialgebraic functions on $B_N$, with a common pair $(\mathcal{F},m)$. By
$\mathrm{Pol}(N)$ there is a cover $(\tau_k)$ adapted to $\mathcal{F}$. Each $\tau_k$
is an $\mathcal{F}$-map, so the charts $\tau_k\circ\rho_m$ form a cover adapted to
$F_1,\dots,F_r$.

The graph of a semialgebraic function $h$ on a subset of $B_N$ is a
finite union of sets defined by finitely many polynomial equations and
strict inequalities. A piece defined by inequalities alone would be open
in $\R^{N+1}$, which is impossible for a non-empty subset of a graph. So
each piece satisfies a non-trivial equation, and the product of these
equations is a non-zero polynomial $p\in\Ralg[x][Y]$ with $p(x,h(x))=0$
for all $x$. \autoref{prop:preparable} is therefore the case $A=B_N$ of
the following statement, for all $d$.

\begin{itemize}
\item[$\mathrm{E}(d)$] Let $A\subseteq B_N$ be semialgebraic, let
$h\colon A\to\R$ be semialgebraic, and suppose that there is a non-zero
$p\in\Ralg[x][Y]$ of degree at most $d$ in $Y$ with $p(x,h(x))=0$ for all
$x\in A$. Then $h$ is preparable on $A$.
\end{itemize}

\begin{proof}[Proof of $\mathrm{E}(d)$, by induction on $d$]
Write $p_x=p(x,\cdot)\in\R[Y]$. Let $q\in\Ralg[x]$ be a non-zero
coefficient of $p$. No $\{q\}$-map has its image in $\{q=0\}$, so every
function is preparable on $A\cap\{q=0\}$, and by (c) I may assume that
$q\ne0$ on $A$; then $p_x\ne0$ for $x\in A$. Here and below, a
reduction ``by (c)'' replaces $A$ by each of finitely many semialgebraic
subsets which cover it; the hypotheses of $\mathrm{E}(d)$ hold on each
subset with the same $p$, the functions already shown to be preparable
on $A$ remain so on the subsets by (a), and it is enough to prove that
$h$ is preparable on each of them. If $d=0$ this means that
$p_x$ is a non-zero constant, which has no root, so $A$ is empty. Let
$d\ge1$ and assume $\mathrm{E}(d-1)$.

\emph{The centre.} For $x\in A$ let $\mathcal{C}(x)$ be the finite set
consisting of $0$ and of the real roots of those of the polynomials
$p_x'$ and $p_x''$ which are not zero. Let $\gamma(x)$ be the point of
$\mathcal{C}(x)$ nearest to $h(x)$, the smaller one if there are two.
Then $\gamma\colon A\to\R$ is semialgebraic, $|h-\gamma|\le|h|$ because
$0\in\mathcal{C}(x)$, and
\begin{equation}
\partial_Y^ep_x(Y)\ne0\qquad\text{whenever }|Y-h(x)|<|h(x)-\gamma(x)|
\text{ and }\partial_Y^ep_x\ne0,\qquad e=1,2.
\label{eq:centre}
\end{equation}
That is, neither of the derivatives $p_x'$ and $p_x''$, unless it is the
zero polynomial, has a root nearer to $h(x)$ than $\gamma(x)$.

\emph{Polynomials in the centre are preparable.} Let
$r\in\Ralg[x][Y]$; I claim that $x\mapsto r(x,\gamma(x))$ is preparable on
$A$. By (c) it is enough to prove this on each of the three semialgebraic
sets $A_0=\{\gamma=0\}$ and $A_e=\{x\in A:\partial_Y^ep_x\ne0,\ \partial_Y^ep(x,
\gamma(x))=0\}$, $e=1,2$, which cover $A$. On $A_0$ the function is a
polynomial. Let $e\in\{1,2\}$ with $A_e\ne\emptyset$, and let
$\tilde p=\partial_Y^ep$, and let $d'$ be the degree of $\tilde p$ in
$Y$, as a polynomial with coefficients in $\Ralg[x]$. Then $d'\le d-1$,
and $d'\ge1$: for $x\in A_e$ the polynomial $\partial_Y^ep_x$, whose
degree is at most $d'$, is not zero and has the root $\gamma(x)$, so it
is not constant. Over the field
$K=\Ralg(x)$, the $d'+1$ powers $1,r,\dots,r^{d'}$ are linearly dependent
modulo $\tilde p$ in $K[Y]$. Clearing denominators, there are
$\alpha_0,\dots,\alpha_{d'}\in\Ralg[x]$, not all zero, and
$s\in\Ralg[x][Y]$ with
$\sum_i\alpha_i(x)\,r(x,Y)^i=\tilde p(x,Y)\,s(x,Y)$. Putting
$Y=\gamma(x)$ shows that the function $r(x,\gamma(x))$ on $A_e$ is annihilated by
the non-zero polynomial $\sum_i\alpha_i(x)Y^i$, of degree at most
$d-1$ in $Y$. By $\mathrm{E}(d-1)$ it is preparable on $A_e$.

In particular $\gamma$ is preparable on $A$, and so are the Taylor
coefficients
\begin{equation}
h_k(x)=\frac{1}{k!}\,\partial_Y^kp(x,\gamma(x)),\qquad
p_x(\gamma(x)+Y)=\sum_{k=0}^dh_k(x)\,Y^k .
\end{equation}

\emph{The scale.} On the set $\{h=\gamma\}$ the function $h$ is preparable. On
its complement in $A$, the number $y_0=h(x)-\gamma(x)\ne0$ is a root of the
non-zero polynomial $\sum_kh_k(x)Y^k$. Among the terms $h_k(x)y_0^k$,
whose sum is zero, let the $k_1$th have the largest absolute value; then
some other term, the $k_2$th, has absolute value at least $1/d$ times as
large. With $\{i,j\}=\{k_1,k_2\}$ and $i<j$ this gives $h_i(x)\ne0$,
$h_j(x)\ne0$ and
\begin{equation}
\frac1d\le\frac{|y_0|}{|h_i(x)/h_j(x)|^{1/(j-i)}}\le d .
\label{eq:scale}
\end{equation}
By (c) I may therefore assume that $A$ is a set on which $h-\gamma$ has a
constant sign $\epsilon\in\{1,-1\}$, the functions $h_i$ and $h_j$ have
no zeros, and \eqref{eq:scale} holds, for fixed
$i<j$. Let $\mathfrak{s}=\epsilon\,|h_i/h_j|^{1/(j-i)}$, which is
preparable on $A$ by (b) and has no zeros, and let
$\eta=(h-\gamma)/\mathfrak{s}$, a semialgebraic function on $A$ with values
in $[1/d,d]$. For $x\in A$ consider the polynomial
\begin{equation}
\Pi_x(Y)=p_x\bigl(\gamma(x)+\mathfrak{s}(x)\,Y\bigr)=\sum_kC_k(x)\,Y^k,\qquad
C_k=h_k\,\mathfrak{s}^k .
\end{equation}
The functions $C_k$ are preparable on $A$, $\Pi_x\ne0$, and
$\Pi_x(\eta(x))=0$. For $0<Y<2\eta(x)$ the point
$\gamma(x)+\mathfrak{s}(x)Y$ lies strictly between $\gamma(x)$ and
$2h(x)-\gamma(x)$, so by \eqref{eq:centre} each of $\Pi_x'$ and $\Pi_x''$
vanishes identically or has no zero in $(0,2\eta(x))$. By
\autoref{lem:firm}(i), $\Pi_x'$ is firm on $(0,2\eta(x))$: the number
$\eta(x)$ is a secure root of $\Pi_x$. This is why the roots of $p_x''$,
and not only those of $p_x'$, were included in $\mathcal{C}(x)$.

\emph{Conclusion.} By (c) I may assume in addition that the functions
$|C_k|$ are pointwise ordered on $A$ in a fixed way, and that either
$|\gamma|\le|h-\gamma|$ on $A$ or $|h-\gamma|\le|\gamma|$ on $A$. Let $(\mathcal{F},m)$ be a common pair
for $\gamma$, $\mathfrak{s}$ and the $C_k$, let $\tau$ be an $\mathcal{F}$-map with image in $A$,
and let $\tau'=\tau\circ\rho_m$. The functions $C_k\circ\tau'$ are
monomial and pairwise comparable, they are not all identically zero, and
$\eta\circ\tau'$ takes values in $[1/d,d]$ and is a secure root of
$\sum_k(C_k\circ\tau')Y^k$ at each point. By \autoref{lem:root},
$\eta\circ\tau'$ is the restriction of a unit. Hence
$(h-\gamma)\circ\tau'=(\mathfrak{s}\circ\tau')(\eta\circ\tau')$ is monomial, and so is
$\gamma\circ\tau'$. Finally $h=\gamma+(h-\gamma)$, where $|h-\gamma|\le|h|$ and therefore $|\gamma|\le2|h|$. By \autoref{lem:add},
applied with the larger of the two summands as $F$ and with $C=2$,
$h\circ\tau'$ is monomial. So $h$ is preparable on $A$ with the pair
$(\mathcal{F},m)$.
\end{proof}

This completes the proof of \autoref{thm:rect}: $\mathrm{Rect}(0)$ holds,
and $\mathrm{Rect}(N)\Rightarrow\mathrm{Pol}(N+1)\Rightarrow\mathrm{Rect}(N+1)$.

\paragraph{Comparison with the formal proof.}
The formal proof works over $\Q$ and with a smaller class of units: the
functions without zeros in the class obtained from the coordinates by
repeatedly taking continuous
simple roots of polynomials whose coefficients are already in the class
(\lean{Gate}; the absence of zeros is imposed separately, in the
definition \lean{Order} of a monomial function); by \autoref{lem:simple-root} these lie in $\mathcal{A}_N$,
and nothing more is needed here. The formal theorem \lean{Rect.complete}
takes quantifier elimination for semialgebraic sets as a hypothesis
(an instance argument \lean{SA.QE}), which is proved in the library as
\lean{Geo.SA.QE.assembled}. In the step from polynomials to
semialgebraic functions it avoids the explicit bookkeeping of the pairs
$(\mathcal{F},m)$ and of the finite covers of $A$ by working with an ultrafilter on
the set of charts, on which every semialgebraic condition is eventually
decided (\lean{finite\_poly\_test}); the argument above is the same with
the finite sets made explicit. The notions of firm polynomial and secure
root, the two lemmas on values and roots, the toric subdivision and the
cylindrical step are those of the formal proof (\lean{Firm},
\lean{Secure}, \lean{Clear.eval}, \lean{Clear.root},
\lean{split\_compare}, \lean{cylinder}).

\section{The sources of \texorpdfstring{\autoref{thm:oai}}{the theorem that 1/pi is not a period}}
\label{app:sources}

This appendix describes the two proofs of \autoref{thm:oai}: a formal
proof in the \textsc{Lean} library of the OpenAI mathematics repository,
and a written deduction from a theorem on the Galois orbits of period
matrices. The statement is $1/\pi\notin\Per$, for the ring $\Per$ of
\autoref{def:period}; since $\ii\in\Qbar\subseteq\Per$, it is equivalent
to $1/(2\pi\ii)\notin\Per$. Write $\varpi=2\pi\ii$.

\subsection{The formal proof}

The library \citep{OAIrepo} contains a definition \lean{KZ.periodRing} of
the ring of periods, which is \autoref{def:period}, and a proposition
\lean{KZ.UnitsResult} with three clauses: the units of this ring are
exactly the non-zero algebraic numbers; $\pi$ belongs to the ring; and
$\pi^{-1}$ does not. The third clause is \autoref{thm:oai}. The
proposition is proved in the library, as the declaration
\lean{KZ.UnitsResult.assembled}, with no axioms beyond the three standard
ones of \textsc{Lean}. This formal proof is part of the formal
development of the present paper, and it is checked as part of the
verification of the formal statement of \autoref{thm:main}
(Appendix~\ref{app:lean}).

The formal proof goes as follows. The third clause is derived, in
\lean{Degree.unitsResult}, from the second clause $\pi\in\Per$
(\lean{KZ.PiPeriod}) and from a statement \lean{KZ.PiCost}: there is a
function $d$ from $\C$ to the natural numbers with $d(xy)=d(x)+d(y)$
whenever $x,y\in\Per$ and $xy\ne0$, and with $d(\pi)=1$. Indeed
$d(1)=0$, so the equation $\pi\cdot\pi^{-1}=1$ is impossible in $\Per$.
The function $d$ is the degree of a polynomial in an auxiliary variable,
obtained by letting a torus act on comparison matrices, as in the written
argument below. Its construction (\lean{Degree.piCost}) rests on two
statements about a class of \emph{geometric systems}
(\lean{HGeometric}), which are generated, by sums, tensor products,
duals and subquotients, from the cohomology of finite formal complexes
(\lean{Cell}) of schemes of finite type over $\Q$. Each system carries a
matrix $P$, the comparison from Betti to de Rham cohomology in a rational
Betti basis and a de Rham basis, so that the periods are the entries of
$P^{-1}$, and the action of a torus which encodes its mixed Hodge
structure.
\begin{itemize}
\item \lean{CellCapture}: every integral as in \autoref{def:period} is a
rational combination of entries of the matrices $P^{-1}$ of the total
cohomology in degree zero of such complexes, in which every term is an
affine scheme, smooth over $\Q$, of relative dimension at most the number
of variables of the integral.
\item \lean{HComparisonTheorem}: for every geometric system $X$, (1) the
torus operators define a mixed Hodge structure (field \lean{mhs}); (2)
the smallest algebraic subgroup of $\mathrm{GL}_n$ over $\Q$ which
contains the torus operators and all the matrices $P^{-1}\sigma(P)$, for
automorphisms $\sigma$ of $\C$ over $\Qbar$, is equal to the smallest one
which contains the torus operators alone (field \lean{group\_eq}); and
(3) the Zariski closure over $\Qbar$ of the point $P$ is the whole
torsor $P\cdot G$ under the first of these groups (field
\lean{generic}). A further field, \lean{transport}, is a compatibility
of these groups with conjugation by automorphisms of $\C$.
\end{itemize}
The construction of $d$ uses (1) and (3): by (3), a polynomial relation
over $\Qbar$ between the entries of $P^{-1}$ persists under the action of
the torus (\lean{Comparison.eq}), and (1) ensures that the torus acts
through a homomorphism (\lean{Exhibits.eval\_one}). The first clause of
\lean{KZ.UnitsResult}, on units, uses (2) as well. The formal proof and
the written deduction described next take different routes: the first
goes through the comparison statement above, the second through a
statement on orbits under $2$-adic Galois groups.

\subsection{The written deduction}

\paragraph{The orbit theorem.}
Theorem~7.3 of \citet{OAIMonodromy}, the \emph{period orbit bound},
reads: ``Let $U$ be a compatibly presented system at a number field
point, with Betti to de Rham comparison $c_U$. In the Betti marking the
identity component of the Zariski closure of the dyadic Galois image is
defined over $\Q$. Write $G$ for this rational group. Every polynomial
over $\Qbar$ vanishing at $c_U^{-1}$ vanishes on $G(\C)c_U^{-1}$.'' The
compatibly presented systems, defined in Section~8.1 of that paper, are
built from the cohomology of smooth quasi-projective varieties, of pairs
consisting of such a variety and a smooth divisor, and from Tate objects,
by finite sums, tensor products and subquotients, with their Betti, de
Rham and $2$-adic \'etale realisations; Section~5.3 there states that
the case in which the base is $\operatorname{Spec}\Qbar$ is included. So
the theorem applies to every finite direct sum $U$ of cohomology groups
of smooth quasi-projective varieties over a number field and of the Tate
object $\Q(-1)=H^1(\mathbb{G}_m)$. For the cohomology of a smooth variety
the entries of $c_U^{-1}$ are periods, and $\Q(-1)$ contributes the
entry $\varpi$. This case of the theorem is the hypothesis called (O) by
\citet{Stander2026} and by \citet{ZhangYang2026}.

\paragraph{The deductions.}
Three preprints deduce $1/\pi\notin\Per$ from the orbit theorem,
together with standard inputs (resolution of singularities, the
comparison of Kontsevich--Zagier periods with periods of pairs, and
$p$-adic Hodge theory):
\citet[Theorem 2]{Stander2026}, \citet[Theorem 1.1]{ZhangYang2026} and
\citet[Corollary 4.4]{Goel2026}. All three define the ring of periods
with rational data and before inverting $\varpi$, as in
\autoref{lem:period-ring}(iii); so it is the ring $\Per$. All three
prove more, namely that the periods which are algebraic over
$\Qbar(\pi)$ are the elements of $\Qbar[\pi]$.
\citet{Goel2026} obtains this as the case $r=0$, with $K=\Qbar(\pi)$, of
a classification of the periods which are algebraic over the field
generated by $\varpi$ and by the period matrices of $r$ pairwise
twist-inequivalent non-CM newforms of weight at least~$2$ (his
Theorem~4.3); his Corollary~4.4 uses only the case $r=0$, for which his
modular inputs reduce to the $2$-adic cyclotomic character. Stander and
Zhang--Yang state the orbit theorem as an explicit hypothesis, called
(O); Goel invokes it as established. \citet{ZhangYang2026} also
determine the units of $\Per$ (their Proposition~7.1), under a second
hypothesis (U), the upper bound
$\operatorname{trdeg}_{\Qbar}\Qbar(P)\le\dim G$ for the transcendence
degree of the period matrix; this is not needed for $1/\pi\notin\Per$. These preprints, and that of
\citet{OAIMonodromy}, are recent and have not yet been refereed. The
argument for $1/\pi\notin\Per$ has four steps.
\begin{itemize}
\item[(a)] \emph{Reduction to relative cohomology.} Every element of
$\Per$ is a $\Qbar$-linear combination of entries of the period matrices
of relative cohomology groups $H^k(X,Y)$, where $X$ is a smooth
quasi-projective variety over a number field and $Y$ is a divisor with
simple (strict) normal crossings, that is, with normal crossings and
smooth components. For divisors with normal crossings this is the
equality of the Kontsevich--Zagier periods with the periods of pairs
\citep[Theorem 12.2.1, with Definition 11.1.1 and
Lemma 12.2.4]{HuberMullerStach2017}, which \citet[Section 3.1]{ZhangYang2026}
quote, citing Lemma 12.2.4 and Theorem 12.2.1 and stating the result
directly for strict normal crossings divisors.
The passage to simple normal crossings is a further resolution: by
embedded resolution of singularities there is a proper modification
$p\colon\tilde X\to X$, with $\tilde X$ smooth and quasi-projective,
which is an isomorphism outside $Y$ and such that $\tilde Y=p^{-1}(Y)$,
with its reduced structure, is a divisor with simple normal crossings;
by excision $p$ induces an isomorphism of $H^k(X,Y)$ with $H^k(\tilde
X,\tilde Y)$, compatibly with the comparison, and everything is defined
over a number field. \citet[Lemma 3.1]{Goel2026} states the reduction
directly for strict normal crossings, and its proof carries out the
resolution.
\item[(b)] \emph{Suspension.} The pairs $(X,Y)$ with $Y$ not smooth are
not among the systems of the orbit theorem. A suspension construction
replaces them by absolute cohomology. Let $\sigma_1,\dots,\sigma_b$ be
the canonical sections of the line bundles $\mathcal{O}_X(Y_i)$ of the
$b$ smooth components $Y_i$ of $Y$, and let $Z$ be the variety over $X$
given by the equations $u_iv_i=\sigma_i$, with $u_i$ a scalar and $v_i$
in $\mathcal{O}_X(Y_i)$. Then $Z$ is smooth and quasi-projective, the
maps $r_i$ which replace $(u_i,v_i)$ by $(1,\sigma_i)$ are commuting
algebraic retractions, and the projector $\epsilon=\prod_i(1-r_i^*)$ on $H^{k+b}(Z)$ has image
$H^k(X,Y)(-b)$. Since $\epsilon$ comes from maps of varieties, it acts
on all the realisations, compatibly with the comparison isomorphisms and
with the Galois action. This construction is given by
\citet[Section 8.1]{LongLeBlanc2026Schanuel} and
\citet[proof of Lemma 4.1]{LongLeBlanc2026GA}; a related one, for a
single smooth divisor, is in the proof of Lemma~8.1 of
\citet{OAIMonodromy}. Long and Le
Blanc's construction is used
by \citet[proof of Lemma 4]{Stander2026} and
\citet[proof of Lemma 3.1]{ZhangYang2026}, and
\citet[Proposition 2.1 and Appendix A]{Goel2026} gives another proof
that the image of $\epsilon$ is as stated. In bases adapted to the image of $\epsilon$, the entries
of the period matrix of $H^k(X,Y)$ are $\varpi^{-b}$ times the entries of
the corresponding block of the period matrix of $H^{k+b}(Z)$. Suppose
now that $1/\pi\in\Per$. Let $U$ be the direct sum of the finitely many
groups $H^{k+b}(Z)$ which arise from (a) and of $\Q(-1)$, and let
$\mathcal{R}$ be the $\Qbar$-algebra generated by the entries of the
period matrix $c_U^{-1}$. Then $\varpi\in\mathcal{R}$, and
\begin{equation}
\frac1\pi=\sum_\nu a_\nu\,\varpi^{-b_\nu}\,e_\nu ,
\label{eq:pi-expr}
\end{equation}
a finite sum in which $a_\nu\in\Qbar$ and $e_\nu\in\mathcal{R}$ is an
entry of the block of $c_U^{-1}$ which belongs to a summand $\epsilon
H^{k+b_\nu}(Z)=H^k(X,Y)(-b_\nu)$.
\item[(c)] \emph{The cocharacter.} The Galois representation on the
$2$-adic realisation of $U$ is de Rham at a place above $2$, and its
Hodge--Tate decomposition gives a cocharacter of the group $G$ over the
completion $\C_2$ of an algebraic closure of $\Q_2$; that it takes values
in $G$ follows from Chevalley's theorem and the compatibility of the
Hodge--Tate decomposition with tensor constructions. Transported by an
embedding of $\C_2$ into $\C$ over $\Qbar$, it becomes a cocharacter
$\mu$ of $G$ over $\C$, which acts by $t^q$ on the part of Hodge--Tate
index $q$, and in particular by $t$ on $\Q(-1)$ \citetext{\citealp[Lemma
3]{Stander2026}; \citealp[Lemma 3.2]{ZhangYang2026}; \citealp[Remark
2.3 and Section 3.2]{Goel2026}}. The decomposition is functorial, so $\mu$ commutes with
the projectors $\epsilon$. By the orbit theorem, every polynomial
relation over $\Qbar$ between the entries of $c_U^{-1}$ persists when
the matrix is multiplied by $\mu(t)$. This gives a homomorphism of
$\Qbar$-algebras $\psi\colon\mathcal{R}\to\C[t,t^{-1}]$ with
$\psi(x)|_{t=1}=x$ and $\psi(\varpi)=\varpi\,t$; since $\varpi\,t$ is
invertible, $\psi$ extends to $\mathcal{R}[\varpi^{-1}]$.
\item[(d)] \emph{Effectivity and the contradiction.} The Hodge--Tate
indices of $H^k(X,Y)$ are non-negative \citetext{\citealp[Lemma
4]{Stander2026}; \citealp[Lemma 3.2]{ZhangYang2026}; \citealp[Proposition
2.2]{Goel2026}, with the sharper interval $[0,\min(k,\dim X)]$}. So those
of the summand $H^k(X,Y)(-b)$ of $H^{k+b}(Z)$ are at least $b$, and
$\psi$ maps the entries of the corresponding block into $t^b\,\C[t]$. By
\eqref{eq:pi-expr},
$\psi(1/\pi)=\sum_\nu a_\nu(\varpi t)^{-b_\nu}\psi(e_\nu)$ is a polynomial
$p(t)$. But $\psi(\pi)=\pi\,t$, so $\pi\,t\,p(t)=1$, which is impossible
at $t=0$. This is where effectivity enters: the argument does not apply
to elements of $\Per[1/\varpi]$, and $1/\varpi$ has Hodge--Tate index $-1$.
\end{itemize}
The three preprints arrange the argument differently.
\citet{Stander2026} extends $\psi$ to an embedding of the field of
fractions of $\Per$ into $\C(t)$ (his Lemma~3), so that the order of
vanishing at $t=0$ is a valuation with value $1$ at $\pi$, and shows that
it maps $\Per$ into $\C[t]$ (his Lemma~4). \citet{ZhangYang2026} work
with the substitution on the period matrices and with a family of
cocharacters adapted to summands with complex multiplication, which they
need for their results on values of the Gamma function.
\citet{Goel2026} substitutes $g_UP_U$ for each comparison matrix $P_U$,
with $g$ in the joint monodromy group $J$, and descends the resulting
function on $J$ along the orbit map $g\mapsto\phi(g)x$ to a regular
function $f$ on a group $H$ generated by the modular and Tate parts, with
$z=f(x)$ (his Lemma~3.3, which uses the connectedness of $\ker\phi$, his
Lemma~3.2). For $r=0$ the group $H$ is $\mathbb{G}_m$, and the
Hodge--Tate indices force $f$ to be a polynomial (his Lemma~4.1 and
Theorem~4.3).

\section{The formalisation}
\label{app:lean}

A proof of \autoref{thm:main} has been formalised in the \textsc{Lean}~4
proof assistant (version 4.35.0-rc2), using the \textsc{Mathlib} library.
In the formal development \autoref{thm:oai} is a theorem, taken from the
library \citep{OAIrepo}, and not a hypothesis. The formal statement is
\begin{quote}\ttfamily\small
theorem Gasull26.problem26 :\\
\hspace*{2em}$\forall$ (n : $\N$) (f : MvPolynomial (Fin n) $\C$),\\
\hspace*{3em}($\forall$ m : $\N$, 1 $\le$ m $\to$\\
\hspace*{4em}$\int$ x in Set.Icc (0 : Fin n $\to$ $\R$) 1,\\
\hspace*{5em}(MvPolynomial.eval (fun i => (x i : $\C$)) f) \^{} m = 0) $\to$\\
\hspace*{3em}f = 0
\end{quote}
where the integral is \textsc{Mathlib}'s Bochner integral with respect to
Lebesgue measure on the closed cube. The statement includes the trivial
case $n=0$. It is stated in a file \lean{Challenge.lean}, which imports only
\textsc{Mathlib}, under the name \lean{Gasull26.problem26}. The file
\lean{Solution.lean} proves the statement of the same name by an appeal
to the theorem
\begin{center}
\lean{Problem26.problem26}\quad(module \lean{Problem26.Final}),
\end{center}
which is where the proof ends.
The proof depends on no axioms other than the three standard ones of
\textsc{Lean}'s logic (propositional extensionality, the axiom of choice
and quotient soundness), and it contains no \lean{sorry}. The agreement
of the proved statement with the stated one, and the axioms used, have
been checked with the \textsc{Comparator} tool, including a replay of the
proof in the independent checker \textsc{NanoDa}. The formalisation,
with instructions for checking it, is at
\url{https://github.com/johnrudge/cube_moments}.

Not everything in this paper is formalised. The statements whose formal
counterparts are weaker than, or different from, the statements proved
here are: \autoref{thm:z}, of which only the last assertion is
formalised; the Mellin weight of \autoref{sec:mellin}; and
\autoref{def:thimble}, which in the formal version includes the
conclusion of \autoref{lem:mass} as a hypothesis. The proof of
\autoref{thm:rect} in Appendix~\ref{app:rect} is a paper proof of a statement
whose formal proof is in the library. Details are given at the end of
this appendix.

\paragraph{The two parts.}
The development has two parts. The directory \lean{Problem26/} (73
files, about 13\,000 lines) was written for this theorem and contains
the formal counterparts of Sections \ref{sec:qbar}--\ref{sec:proof}. The directory
\lean{OAI/} is a trimmed copy (2788 modules) of part of the \textsc{Lean}
library of the OpenAI mathematics repository \citep{OAIrepo}, at the commit cited there, taken from
\lean{lean/OAI/NumberTheory/Transcendence} and its dependencies, and
adapted to the versions of \textsc{Lean} and \textsc{Mathlib} used here.
Declarations that the proof does not need were removed and some proofs
were rewritten; the statements used are unchanged. The modifications are
listed in a file \lean{VENDORED.md}. From this library the proof uses:
\begin{itemize}
\item the definition \lean{KZ.periodRing} of the ring of periods, and
the proposition \lean{KZ.UnitsResult}, with its proof
\lean{KZ.UnitsResult.assembled}, which states that the units of this ring are the
non-zero algebraic numbers, that $\pi$ belongs to it and that $\pi^{-1}$
does not; only the last clause is used (\autoref{thm:oai}). The
formal proof of this proposition is described in
Appendix~\ref{app:sources};
\item \lean{KZ.isRealPeriodIn\_integral}: the integral of an integrable
real-valued semialgebraic function is a period (\autoref{prop:sa-period});
\item \lean{Rect.complete}: the rectilinearisation theorem
(\autoref{thm:rect}), together with the notions \lean{Chart},
\lean{Cover}, \lean{Ready} and \lean{Gate} that express it;
\item \lean{Geo.SA.triangulation}: the triangulation theorem
(\autoref{thm:triang});
\item the general theory of semialgebraic sets and maps over $\emptyset$
(predicate \lean{Geo.SA}), including quantifier elimination and
measurability.
\end{itemize}

\paragraph{Correspondence.}
The following table lists, for the main statements of the paper, the
corresponding declarations in \lean{Problem26/}.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.6\textwidth}@{}}
\hline
Paper & \textsc{Lean}\\
\hline
\endhead
\autoref{thm:main} & \lean{Problem26.problem26} (\lean{Final})\\
\autoref{thm:A} & \lean{R\_KZ} (\lean{Claims}), for algebraic
coefficients, in the form $(2\pi\ii)^{-1}\in\Per$; combined with
\lean{QbarReduction} in \lean{Main}\\
\autoref{prop:qbar} & \lean{exists\_algebraic\_of\_moments\_vanish}
(\lean{QbarReduction})\\
Lemmas \ref{lem:Phi-loc}--\ref{lem:far} &
\lean{phiReal\_integrableOn}, \lean{integral\_phiReal\_mul\_dbar},
\lean{phiReal\_eq\_inv\_of\_far} (\lean{CauchyTransform})\\
Lemmas \ref{lem:logint}--\ref{lem:bulk} & \lean{lintegral\_Lg\_mv},
\lean{K\_bound}, \lean{lemmaA} (\lean{LemmaA})\\
\autoref{def:thimble} & \lean{ThimbleCurrent} (\lean{SectorClaims})\\
\autoref{lem:dbar-unique} & module \lean{DbarUnique}\\
\autoref{prop:sector} & \lean{sectorRep\_of\_thimbleCurrent}
(\lean{LayerC1})\\
Lemmas \ref{lem:a}, \ref{lem:B}, \ref{lem:weighted} &
\lean{integral\_kw\_inv}, \lean{analyticOnNhd\_Z},
\lean{weighted\_identity} (\lean{LayerA}), for a different weight\\
\autoref{prop:mellin} & \lean{thimbleMellin\_of\_sectorRep}
(\lean{LayerA}), \lean{R\_KZ\_of\_route} (\lean{Route})\\
\autoref{thm:z} & \lean{ThmZ.zGen\_mathlib}; \lean{ibp\_1d},
\lean{ibp\_box}, \lean{jint\_rep}, \lean{tameClaim},
\lean{logPeriodClaim}, \lean{mem\_of\_tendsto} (directory \lean{ThmZ})\\
\autoref{thm:kd} & \lean{kd\_finite\_poly} (directory \lean{S1})\\
\autoref{cor:kd-lower} & \lean{lowerBound\_of\_disjoint}
(\lean{Thimble.Assembly})\\
\autoref{prop:push} & \lean{s2Push}, \lean{planar} (\lean{Thimble.S2Push},
\lean{Thimble.S2Planar})\\
\autoref{prop:contract} & \lean{s3Contract}, \lean{contraction\_core}
(\lean{Thimble.S3}, \lean{Thimble.S3Core})\\
\autoref{thm:stokes} & \lean{stokesSA}, \lean{stokes\_core} (directory
\lean{S4})\\
\autoref{prop:stokes-P} & \lean{S4.s4Stokes} (\lean{S4.Bridge})\\
\autoref{lem:mass} & \lean{tameMass} (\lean{Thimble.E1})\\
\autoref{thm:thimble} & \lean{thimbleCurrent\_of\_S4}
(\lean{Thimble.Assembly}, \lean{Thimble.AllBridge})\\
\hline
\end{longtable}}

\paragraph{Relation to the formal proof.}
The paper follows the path of the formal proof: the chain of
implications, the intermediate statements and the constructions are the
same. In the following places the argument given here differs from the
formal one. In most cases the difference is one of presentation, or the
paper's argument is a shorter route to the same statement; where the
paper proves more than has been formalised, or something different, this
is said.

\begin{itemize}
\item \emph{The ring of periods and the final contradiction.} The formal
proof defines the ring of periods a second time, with \textsc{Mathlib}
alone (\lean{Problem26.KZ.periodRing}, with domains in disjunctive normal
form in conditions $p>0$ and $p\le0$), so that the intermediate
statements can be read without the OpenAI library, and proves that the
two definitions agree (\lean{periodRing\_eq}). It reaches the
intermediate statement in the form $(2\pi\ii)^{-1}\in\Per$ and concludes
with $(2\pi\ii)^{-1}\notin\Per$ (\lean{inv\_two\_pi\_I\_not\_mem}); the
paper states \autoref{thm:A} as $1/\pi\in\Per$, which is equivalent. \autoref{prop:sa-period} is taken from the library
in the formal proof; here it is proved in two lines.

\item \emph{The Mellin weight.} The formal proof uses the weight
$k_w(s)=|s|^{w}s/\bar s^{2}$ in place of the radial weight $|s|^{w-1}$ of
\autoref{sec:mellin}. Then the constant of \autoref{lem:a} is
$(\e^{2\ii\theta_2}-\e^{2\ii\theta_1})/(2\ii)$, which is again a non-zero
algebraic number, and the density in \autoref{prop:mellin} is
$(F/\bar F^{2})\,g$ instead of $g/|F|$. Nothing else changes; the two
weights have the same absolute value, so all the estimates are the same.
The radial weight is simpler.

\item \emph{Thimble currents.} In the formal definition
\lean{ThimbleCurrent} the integrability \eqref{eq:T4} for some $w_0$ is
part of the data, and it is supplied in the construction by the tame
mass lemma (\lean{tameMass}); in the paper the lemma is applied in
\autoref{sec:mellin} instead, which shows that only (T1)--(T3) are needed
from the geometry. The formal definition is also more general than
\autoref{def:thimble} in other respects: the
set $V$ is any connected open set avoiding $0$ which contains the sector
and a point beyond $R$; the sector has an arbitrary radius $\rho$; and the
pair $(F,g)$ is only required to be measurable, a second, semialgebraic
pair which agrees with it over the sector being part of the data. The
intermediate statement \lean{SectorRep} carries a sign
$\varepsilon=\pm1$. None of this generality is used, and the paper
states the special case that the construction provides, with
$\rho=1$ and $V$ a cone.

\item \emph{The Cauchy--Pompeiu formula.} The formal proof derives
\eqref{eq:pompeiu} by a computation in polar coordinates
(\lean{integral\_dbar\_mul\_inv\_sub}), because the formula is not in
\textsc{Mathlib}. The paper cites it.

\item \emph{Uniqueness for $\dbar$.} The formal proof of
\autoref{lem:dbar-unique} uses the same mollification, and likewise
avoids Weyl's lemma, but it is stated for a sum of two push-forward
functionals, and it propagates the vanishing along chains of discs. The
paper states the lemma for an abstract functional and uses the fact that
the largest open set on which the functional vanishes is closed.

\item \emph{Constants.} The constants in \autoref{lem:kernel} and
\autoref{lem:bulk} differ from those of the formal proof (\lean{K\_bound}
has $12\pi+4\pi|\log\rho|+4\pi\logp(1/|z|)$ for a disc of radius $\rho$,
obtained from a different splitting of the disc).

\item \emph{\autoref{thm:z}} (``Theorem Z'' in the formal development).
The formal statement \lean{ZGen} is the last assertion of the theorem
only: if $A$ is real-analytic on $(0,\infty)$, agrees with $I$ on
$[w_0,\infty)$, and $wA(w)$ has a limit, then the limit is a period. In
its proof the function $G$ is not shown to be holomorphic at $w=0$;
instead it is shown to have an asymptotic expansion to every order at
$0^+$ with coefficients in $\Per$ (\lean{PeriodJets},
\lean{PeriodExpansion}), which suffices (\lean{mem\_of\_tendsto}). The
paper proves holomorphy in a half-plane and the factorisation
\eqref{eq:Q}, which are no harder on paper and give the cleaner
statement; these are supported by the argument of \autoref{sec:z} alone.
The formal proof transports $\R^N$ to the cube by composing an affine map
of $(0,1)$ onto $(-1,1)$ with $s\mapsto s/\sqrt{1-s^2}$, rather than by
the rational map \eqref{eq:Theta}, and it treats the Jacobian of the
transport as a separate semialgebraic factor (module \lean{ThmZ.JacSA}).

\item \emph{Rectilinearisation.} The formal proof takes
\autoref{thm:rect} from the library; Appendix~\ref{app:rect} gives a proof on
paper, and describes at its end how it differs from the formal one.
\autoref{lem:period-ring} is likewise not part of the formal proof,
which works with \autoref{def:period} throughout.

\item \emph{Weighted asymptotic critical values.} The formal proof of
\autoref{thm:kd} is written for an abstract function with given partial
derivatives (\lean{HasPartials}) and is then specialised to polynomials.
The line argument (\autoref{lem:kd-line}) is \lean{line\_const} and
\lean{corner\_eq}; the formal proof first shrinks the segment into the
open cube and then passes to the limit, as here.

\item \emph{The push.} In the formal proof the angular cut-off is built
from finitely many discs with Gaussian rational centres covering the arc
$\Gamma$ (\lean{Thimble.S2Cut}), which makes its semialgebraicity
immediate; the paper uses the distance to $\Gamma$. The formal proof
keeps a separate parameter $\delta_0$ for the inner radius of the
cut-off; the paper takes it equal to $\delta$. The planar argument is
the same (\lean{planar}).

\item \emph{The contraction.} The triangulation theorem of the library
realises a compact semialgebraic set, with a finite family of subsets, as
a union of open simplices of the order complex of a finite partially
ordered set, in which the subcomplex carrying $Z$ is automatically full.
The paper cites the classical triangulation theorem and passes to a
barycentric subdivision. The formal proof separates a purely simplicial
statement (\lean{contraction\_core}) from its application.

\item \emph{Stokes' theorem.} The formal proof is organised around an
abstract class of maps which are tame and closed under facets and graphs
(\lean{GoodClass}), and is stated for the basis forms $a\,\dd w_c$ with
arbitrary index maps $c$; the induction is the one given here
(\lean{bdef\_dd} is Step 2, \lean{bdef\_vert\_zero} is Step 3,
\lean{bdef\_step} is Step 4). Stokes' theorem for smooth forms on a cube is
obtained from \textsc{Mathlib}'s divergence theorem. In the formal
version of \autoref{prop:stokes-P} the time $T$ is rational, and the
complex $n$-form is expanded into real basis forms by hand.

\item \emph{The thimble.} The formal proof chooses all angles on a grid
$\pi(j/L-1)$, and applies Stokes' theorem on $[0,q]\times[0,1]^n$ for a
rational $q<2$. The map $P$ is the same, written as
$\Xi(\max(t-1,0),(1-\min(t,1))x+\min(t,1)\Psi(x))$.

\item \emph{The case $n=0$.} The formal statement includes $n=0$, where a
polynomial is a constant $c$ and $M_1=c$.
\end{itemize}

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}